\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Components of Auslander--Reiten quivers},pdfauthor={Qiyue Tang},pdfsubject={Auslander--Reiten--Smalo Conjectures (2) and (3)},pdfkeywords={Artin algebra, Auslander--Reiten quiver, representation type, generic module}}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\Add}{Add}
\DeclareMathOperator{\Filt}{Filt}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\ann}{ann}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Mat}{Mat}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\modu}{mod}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\proj}{proj}
\DeclareMathOperator{\Irr}{Irr}

\DeclareMathOperator{\Conn}{Conn}
\DeclareMathOperator{\GL}{GL}
\newcommand{\op}{\mathrm{op}}
\newcommand{\NF}{\mathrm{(NF)}}
\newcommand{\Nprop}{\mathrm{(N)}}

\title{Components of Auslander--Reiten quivers}
\author{Qiyue Tang}
\date{December 3, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the ordinary Auslander--Reiten quiver of every representation-infinite Artin algebra has infinitely many connected components. This proves Conjectures~(2) and~(3) of Auslander, Reiten and Smal\o\ (1995).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\section{Introduction}\label{sec:introduction}

Let $A$ be an Artin algebra, that is, an algebra which is finitely generated as a module over a commutative Artin ring. Write $\modu A$ for the category of finitely generated left $A$-modules. The ordinary Auslander--Reiten quiver $\Gamma_A$ has one vertex for each isomorphism class of indecomposable objects of $\modu A$; two vertices are joined by an arrow when there is an irreducible morphism in the indicated direction. Connected components refer to the underlying unoriented graph. We prove the following theorem.

\begin{theorem}\label{thm:main}
If an Artin algebra $A$ has infinite representation type, then $\Gamma_A$ has infinitely many connected components.
\end{theorem}

Here finite representation type means that $\modu A$ contains only finitely many isomorphism classes of indecomposable modules. Thus Theorem~\ref{thm:main} also gives the following formulation.

\begin{corollary}\label{cor:components}
An Artin algebra has finite representation type if and only if its ordinary Auslander--Reiten quiver has finitely many connected components. In particular, an Artin algebra whose ordinary Auslander--Reiten quiver is connected has finite representation type.
\end{corollary}
\begin{proof}
Finite representation type makes the vertex set of $\Gamma_A$ finite, hence gives finitely many components. The converse is the contrapositive of Theorem~\ref{thm:main}; a connected quiver has one component.
\end{proof}

Auslander and Reiten introduced almost split sequences in their study of Artin algebras \cite{AuslanderReiten1975}. These sequences describe the irreducible morphisms entering and leaving an indecomposable module, and organize the indecomposables into the components of $\Gamma_A$. The passage from this local description to the number of components is the subject of Conjectures~(2) and~(3) in Auslander, Reiten and Smal\o's book \cite[p.~409]{ARS1995}, published in 1995. Conjecture~(2) asserts the last sentence of Corollary~\ref{cor:components}; Conjecture~(3) asserts Theorem~\ref{thm:main}.

The structure of hereditary algebras provided early instances of this phenomenon. Dlab and Ringel described the representations of tame hereditary algebras \cite{DlabRingel1978}, and Ringel studied finite-dimensional hereditary algebras of wild representation type \cite{Ringel1978}. Their descriptions distinguish the preprojective, regular and preinjective parts and exhibit infinitely many regular components in infinite type. For tame finite-dimensional algebras over an algebraically closed field, Crawley-Boevey's work on bocses \cite{CrawleyBoevey1988} established the almost split behavior of almost all members of a one-parameter family. In particular, the homogeneous tubes provide infinitely many components. Farnsteiner proved an infinite-component result for representation-infinite blocks of distribution algebras of infinitesimal group schemes over algebraically closed fields of positive characteristic \cite[Corollary~3.3]{Farnsteiner2000}.

The number of components is also related to the Brauer--Thrall questions. Roiter's first Brauer--Thrall theorem \cite{Roiter1968} gives indecomposable modules of arbitrarily large length in infinite representation type; its Artin-algebra formulation is treated in \cite[Chapter~VI]{ARS1995}. The second question concerns infinitely many indecomposables of a fixed length, and then infinitely many such lengths. Smal\o's inductive method \cite{Smalo1980} connects these families with almost split sequences. Bautista \cite{Bautista1985} and Bongartz \cite{Bongartz1985} established strong unboundedness results over algebraically closed fields. Since an ordinary Auslander--Reiten component is locally finite, each component has only countably many vertices. Over an uncountable algebraically closed field, the cardinality of parameter families therefore already forces infinitely many components. Countable fields require additional information about how the parameters meet a component.

Generic modules provide a way to keep track of these families. A generic module is an indecomposable module of infinite ordinary length and finite length over its endomorphism ring. Crawley-Boevey developed the relation between generic modules, rational families and representation type in \cite{CrawleyBoevey1991,CrawleyBoevey1992}; the equivalences in \cite[\S9.6]{CrawleyBoevey1992} apply to Artin algebras. His matrix reductions for Artinian rings \cite{CrawleyBoevey1993} also retain the coefficient rings that arise in this setting. Krause's treatment of generic modules \cite{Krause1997} supplies related structural tools for endofinite modules.

Chang and Tang \cite{ChangTang2026} proved Theorem~\ref{thm:main} for finite-dimensional algebras over perfect fields. Their preprint was submitted in July 2026 and revised in August 2026. Its proof uses polynomial representation embeddings, field automorphisms and a bound on orbit lengths along an Auslander--Reiten component. The representation embedding of Bautista, P\'erez and Salmer\'on \cite{BPS2025} is likewise formulated over perfect fields. Theorem~\ref{thm:main} treats arbitrary Artin algebras, including algebras with imperfect residue fields and algebras over bases of mixed characteristic.

We first pass from the original center to its strict henselization. Finite-component behavior ascends, and finite representation type descends. At this stage the residue field is separably closed. We prove that the existence of a generic module gives infinitely many ordinary components by working over embedded Cohen coefficient rings. The proof restricts almost split sequences along arbitrary coefficient extensions, including their infinite-length restrictions, and treats the new indecomposables which are not induced from finite old modules. A rational family is then captured over a coefficient ring with finitely generated residue field. Large prime automorphism orbits, together with a length bound on the neighbors of a vertex, yield infinitely many components.

The remaining finite-module argument is the following theorem. If $O$ is a commutative Artin ring and $M$ is a finite $O$-module, write $\ell_O(M)$ for its composition length.

\begin{theorem}\label{thm:N-finite}
Let $O$ be a commutative local Artin ring with separably closed residue field, and let $A$ be a finite $O$-algebra. Suppose that for every integer $n\geq 0$ there are only finitely many isomorphism classes of indecomposable $A$-modules $M$ with $\ell_O(M)\leq n$. Then $A$ has finite representation type.
\end{theorem}

The fixed-length hypothesis in this theorem will be denoted by $\Nprop$. By the Krull--Schmidt theorem it is equivalent to finiteness of all module isomorphism classes of each bounded $O$-length. In the proof of Theorem~\ref{thm:main}, it follows from the absence of generic modules and \cite[\S9.6]{CrawleyBoevey1992}.

The local ingredient of Theorem~\ref{thm:N-finite} is a finite-type theorem for complete subspace categories. Its objects are all linear maps $U\to V(X)$, where $X$ belongs to a finite additive category and $V(X)$ is a vector space over a finite purely inseparable extension of the residue field. Its morphisms are all commuting squares. Finiteness at each fixed source dimension and each fixed multiplicity vector of $X$ implies finite representation type. The proof derives the possible endomorphism actions on the fibres from dimension inequalities. In the case of equal residue fields, it extends the support analysis of Roiter and Sergeichuk \cite{RoiterSergeichuk1994}: synchronized paths give an integral normalization, and the remaining coefficients are described by derivations. The constant subspace category is realized by one support deletion in a Drozd ditalgebra, to which \cite[Corollary~4.2]{CDP2014} applies. An adjunction then recovers the objects over the original coefficient field. The quadratic and cubic field configurations are handled by explicit subspace projectors and rectangular operations. Their Schurian terminal categories satisfy the criterion of Klemp and Simson \cite[Theorem~A]{KlempSimson1990}. The subspace and torsion-class methods also occur in \cite{Tang2026}, in the study of uniform bounds on the Loewy lengths of endomorphism rings.

For the global argument, a representation-infinite quotient of minimal length has finitely many bricks. This follows from a quadratic estimate on the cone of canonical extensions with kernel $IM$, where $M$ is a module over this quotient and $I$ is its last nonzero radical power. The lattice of torsion classes is consequently finite. At its first infinite cover, the finite lower torsion class gives a finite injective cogenerator for the associated one-simple wide category. That category is equivalent to the module category of a local chain ring and is finite. Canonical torsion sequences now reduce the cover to subfunctors of a finite bifunctor. Successive trace and cotrace constructions apply the subspace theorem and remove the finite upper category one indecomposable at a time.

Section~\ref{sec:preliminaries} records the categorical and dimension arguments. Section~\ref{sec:generic} proves the generic-module and coefficient-extension statements. Sections~\ref{sec:connections}--\ref{sec:mixed} prove the subspace theorem. Section~\ref{sec:global} proves Theorem~\ref{thm:N-finite} and completes the proof of Theorem~\ref{thm:main}.

\section{Preliminaries}\label{sec:preliminaries}

Rings have an identity and modules are unital. For a ring $R$, its Jacobson radical is denoted by $J(R)$. For an object $X$ of an additive category, $\add X$ denotes the full subcategory of direct summands of finite direct sums of $X$; $\Add X$ allows arbitrary direct sums. An additive category is called finite if it equals $\add X$ for some object $X$. The finite categories used below are linear over a commutative Artin ring, have finite-length morphism modules and have split idempotents. Here Hom-finite means finite length of the morphism modules over the indicated commutative Artin base. They are Krull--Schmidt categories. Indeed, each endomorphism ring is Artinian, its identity is a sum of primitive orthogonal idempotents, and their images have local endomorphism rings. Comparing two decompositions and using that a sum of nonunits of a local ring is a nonunit proves uniqueness. A basic additive generator is a direct sum of one representative of each indecomposable isomorphism class.

The radical $\rad_{\mathcal C}(X,Y)$ of such a category consists of the maps $f:X\to Y$ for which $1_X-gf$ is invertible for every $g:Y\to X$. Between nonisomorphic indecomposables every map is radical; on an indecomposable $X$ it is $J(\End X)$. Put
\[
 \Irr_{\mathcal C}(X,Y)=
 \rad_{\mathcal C}(X,Y)/\rad_{\mathcal C}^{2}(X,Y),
\]
where the square is the subgroup of sums of twofold radical composites through objects of $\mathcal C$. For $\mathcal C=\modu A$, nonzero $\Irr(X,Y)$ is the arrow condition in $\Gamma_A$. The dimensions of this bimodule over the two residue division rings give the usual valuations. Almost split sequences and their projective and injective boundary morphisms imply that $\Gamma_A$ is locally finite; see \cite[Chapters~IV--V]{ARS1995}.

For an indecomposable nonprojective module $X$, the Auslander--Reiten translate $\tau_A X$ is the first term of its almost split sequence $0\to\tau_A X\to E\to X\to0$. Dually, $\tau_A^{-}Y$ is the last term of the almost split sequence starting at an indecomposable noninjective module $Y$. Extend these assignments to finite direct sums, setting $\tau_A P=0$ for projective $P$ and $\tau_A^{-}I=0$ for injective $I$.

An ideal $\mathcal I$ in an additive category is nilpotent if some integer $q\geq1$ makes every $q$-fold composite of its maps zero. For a full additive subcategory $\mathcal B$, write $[\mathcal B]$ for the ideal of maps factoring through objects of $\mathcal B$.

\begin{lemma}\label{lem:nilpotent-comparison}
Let $F:\mathcal C\to\mathcal D$ be a full, essentially surjective additive functor between Hom-finite categories with split idempotents. Suppose that $\ker F$ is nilpotent. Then $F$ reflects isomorphisms, induces a bijection on indecomposable isomorphism classes, and induces an isomorphism of the residue division rings of corresponding indecomposables.
\end{lemma}
\begin{proof}
If $F(f)$ has inverse $F(g)$, fullness supplies $g$ and gives $gf=1+a$, $fg=1+b$ with $a,b\in\ker F$. The sums $1-a+a^2-\cdots$ and $1-b+b^2-\cdots$ are finite inverses of $1+a$ and $1+b$. Thus $f$ has a left and a right inverse, which agree.

For every $X$, the map $\End_{\mathcal C}(X)\to\End_{\mathcal D}(FX)$ is surjective with nilpotent kernel $I_X$. Idempotents lift across such a kernel. Here is an explicit lifting procedure. If $e^2-e=\delta\in I_X$, then $(2e-1)^2=1+4\delta$ is invertible and all these elements commute. Replacing $e$ by
\[
 e-(2e-1)^{-1}\delta
\]
replaces its error by $\delta^2(1+4\delta)^{-1}$. Repeated correction ends because $I_X$ is nilpotent. Lift an orthogonal system successively in the complementary corners. Hence a direct-sum decomposition of $FX$ lifts to one of $X$, and nonzero summands remain nonzero because their identity cannot belong to a nilpotent ideal. This proves preservation and reflection of indecomposability. Essential surjectivity and reflection of isomorphisms give the asserted bijection. Finally $I_X\subseteq J(\End X)$, and the radical of an Artinian quotient by a nilpotent ideal is the image of the radical. Taking the semisimple quotients proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:finite-object-ideal}
Let $C$ be an object of a Hom-finite Krull--Schmidt category, and suppose $J(\End C)^q=0$ for an integer $q\geq1$. On the full subcategory of objects with no nonzero summand in $\add C$, the ideal $[\add C]$ has exponent at most $q+1$.
\end{lemma}
\begin{proof}
Replace $C$ by a basic additive generator. Its endomorphism ring is a corner of the original ring, and its radical still has $q$th power zero. A composite of $q+1$ maps through $\add C$ has a factorization
\[
 X_0\longrightarrow C^{n_1}\longrightarrow X_1
 \longrightarrow C^{n_2}\longrightarrow\cdots
 \longrightarrow X_q\longrightarrow C^{n_{q+1}}
 \longrightarrow X_{q+1}.
\]
Each of the $q$ internal matrices $C^{n_i}\to X_i\to C^{n_{i+1}}$ is a rectangular matrix over $J(\End C)$. To see this entrywise, entries between different indecomposable summands of $C$ are radical. If an entry $C_j\to X_i\to C_j$ were a unit in the local ring $\End C_j$, it would exhibit $C_j$ as a summand of $X_i$. This is excluded by the definition of the subcategory. The product of the $q$ matrices is zero, proving the statement for arbitrary multiplicities.
\end{proof}

In particular, if a full, essentially surjective comparison has kernel $[\add C]$, first split off the actual summands in $\add C$ and apply Lemmas~\ref{lem:finite-object-ideal} and~\ref{lem:nilpotent-comparison} to the remaining objects. A finite list of objects in the target then returns a finite list in the source, together with the finitely many indecomposable summands of $C$.

\begin{lemma}\label{lem:division-fields}
Let $O$ be commutative local Artin with separably closed residue field $k$. Every division algebra which is finite over $O$ is a finite purely inseparable field extension of $k$.
\end{lemma}
\begin{proof}
The image of the maximal ideal of $O$ is a nilpotent central ideal, hence zero in a division algebra $L$. Its center $Z$ is a finite field extension of $k$. Every finite algebraic extension of a separably closed field is purely inseparable, so $Z/k$ is purely inseparable and $Z$ is separably closed. A finite-dimensional central division algebra over $Z$ has a finite separable splitting field \cite[Tag~0752]{StacksProject}; such a field is $Z$ itself. Therefore $L=Z$.
\end{proof}

When $L/k$ and $D/k$ are finite purely inseparable fields, regard them as subfields of a fixed algebraic closure and write $F=LD$ for their compositum. The multiplication map $L\otimes_k D\to F$ is surjective with nilpotent kernel. In positive characteristic choose $p^N$ such that $L^{p^N}$ and $D^{p^N}$ are contained in $k$. For $z=\sum_i a_i\otimes b_i$ in the kernel, the Frobenius identity gives
\[
 z^{p^N}=\sum_i a_i^{p^N}\otimes b_i^{p^N}
        =\left(\sum_i a_ib_i\right)^{p^N}(1\otimes1)=0.
\]
The kernel is a finitely generated nil ideal of the finite-dimensional commutative algebra $L\otimes_kD$, hence is nilpotent: if its generators have nilpotence exponents $n_1,\ldots,n_r$, every product of more than $\sum_i(n_i-1)$ generators is zero. In characteristic zero both extensions are trivial. Thus $L\otimes_k D$ is local and its unique simple module is $F$. These statements also apply to $L\otimes_k L$, whose simple module has the standard left and right $L$-actions.

\begin{lemma}\label{lem:orbit-dimension}
Let $k$ be an infinite field, let an algebraic group $G$ act algebraically on a $k$-variety $Z$, and let $\Omega\subseteq Z$ be a locally closed subvariety isomorphic over $k$ to a nonempty open subset of a finite-dimensional $k$-space $W$. Suppose that $\Omega(k)$ is contained in finitely many $G(k)$-orbits and that the stabilizer of a representative of each of these orbits has dimension at least one. Then
\[
 \dim_k W\leq\dim G-1.
\]
The same conclusion holds when the actual equivalence relation has finitely many classes and equivalence implies membership in the displayed $G(k)$-orbit.
\end{lemma}
\begin{proof}
After extending to an algebraic closure, each orbit map has fibers of dimension at least one; its image closure in $Z$ has dimension at most $\dim G-1$. The $k$-points of a nonempty open subset of affine space are Zariski dense because $k$ is infinite: a polynomial vanishing on all of $k^n$ is zero, by induction on $n$. Consequently $\Omega(k)$ is dense in $\Omega$. If $\dim W>\dim G-1$, the intersections of the finitely many orbit closures with $\Omega$ are closed subsets of dimension smaller than $\dim\Omega=\dim_k W$. Their union cannot contain the dense set $\Omega(k)$, a contradiction. For the second statement, choose one point from each actual equivalence class. Their finitely many $G(k)$-orbits contain $\Omega(k)$, so the first statement applies.
\end{proof}

We use this lemma for unit groups of finite-dimensional algebras. Such a group is the open set on which the determinant of left multiplication is nonzero, so its dimension is the dimension of the algebra. For a finite extension $D/k$, the group $\GL_n(D)$, viewed over $k$ by restriction of scalars, has dimension $n^2[D:k]$. The common central subgroup $k^\times$ acts trivially on the matrix and subspace parameters considered below. Grassmannians and flag varieties are used through their affine cells, with dimensions multiplied by the degree of the coefficient field over $k$.

Let $O$ be a commutative local Artin ring and $A$ a finite central $O$-algebra. Finite $O$-modules admit the exact Matlis duality
\[
 D_O(-)=\Hom_O(-,E_O),
\]
where $E_O$ is the finite injective envelope of the residue field of the local Artin ring $O$. This is an exact duality on finite modules, and $M\to D_OD_OM$ is an isomorphism. Exactness follows from injectivity; biduality holds for the simple module and then for every finite module by induction through a composition series. The Nakayama functor on finite projective left $A$-modules is
\[
 \nu P=D_O\Hom_A(P,A).
\]
It gives finite injective left $A$-modules and, for every finite left $A$-module $Y$, natural isomorphisms
\begin{equation}\label{eq:nakayama-duality}
 \Hom_A(Y,\nu P)\simeq D_O\Hom_A(P,Y).
\end{equation}
These isomorphisms follow first for $P=A$, then for finite sums and their direct summands. In particular, $\nu A$ is an injective cogenerator of $\modu A$.

\section{Generic modules and scalar extension}\label{sec:generic}

All modules in an Auslander--Reiten quiver are finitely generated.
We write $\Mod A$ for the category of all left $A$-modules, which are
needed when restricting scalars.  For a finite module $M$, its ordinary
composition length is
$\ell_A(M)$; if $A$ is finite over a commutative artinian ring $O$, its
central length is $\ell_O(M)$.  The \emph{endolength}
$\operatorname{endol}_A(M)$ is its length under the evaluation action of
$\End_A(M)$.  A \emph{generic module} is an indecomposable module of
finite endolength and infinite ordinary length.

\subsection{Strictly separable changes of the centre}

We first record a summand argument which applies to extensions of
arbitrary rank.

\begin{lemma}\label{lem:generic-add}
Let $A$ be an Artin algebra and let $M$ be a finite $A$-module.
The functor $\Hom_A(M,-)$ identifies $\Add M$ with the category of
projective right $\End_A(M)$-modules.  Every object of $\Add M$ is
a direct sum of finite indecomposable summands of $M$.

Suppose that $A$ is a central $O$-algebra, that $O\subseteq S$ is
an extension of commutative rings, that $S$ is a nonzero free
$O$-module, and that $B=S\otimes_O A$ is an Artin algebra.
Put $F=S\otimes_O-$ and let $R$ denote restriction.  If a nonzero
indecomposable finite $B$-module $Y$ is a summand of $FX$, where $X$
is finite and indecomposable, then
\[
                         RY\simeq X^{(J)}
                         \qquad(J\ne\varnothing).
\]
Moreover, $X$ is uniquely determined by $Y$.
\end{lemma}

\begin{proof}
Set $E=\End_A(M)$.  Since $M$ is finitely generated, maps between
sums of copies of $M$ are column-finite matrices over $E$.
The same matrices describe maps between free right $E$-modules.
Passing to direct summands proves the asserted equivalence.
The ring $E$ is artinian.  Every projective $E$-module is a direct
sum of finite indecomposable projectives: take the projective cover
of its semisimple top, lift that cover to the module, and observe that
the lift is onto because $J(E)$ is nilpotent.  The lift splits.
Its kernel is both a summand and a submodule of the radical of the
cover, so projection onto that kernel gives $K=KJ(E)$ and hence
$K=0$.  The finite indecomposable projectives are summands of
finite free $E$-modules; their inverse images are summands of
finite sums of $M$.  Finite Krull--Schmidt identifies each with
an indecomposable summand of $M$, proving the first assertion.

Choose an $O$-basis $I$ of $S$.  Then $RFX\simeq X^{(I)}$, so
$RY\in\Add X$.  The ring $\End_A(X)$ is local artinian, and the
projective-module argument just given says that all its projectives
are free.  Thus $RY\simeq X^{(J)}$ with $J\ne\varnothing$.
If also $RY\simeq X'^{(J')}$ for a finite indecomposable $X'$, a
split inclusion of one copy of $X$ into $X'^{(J')}$ factors through
a finite subsum.  Finite Krull--Schmidt then gives $X\simeq X'$.
\end{proof}

\begin{proposition}\label{prop:separable-reduction}
Let $O$ be a commutative artinian local ring, let $A$ be a finite
central $O$-algebra, and let
\[
              S=O^{\mathrm{sh}},\qquad B=S\otimes_O A
\]
where $O^{\mathrm{sh}}$ is the strict henselization for a fixed
separable closure of $O/\rad O$.  Then $B$ is an Artin
algebra, and the following implications hold:
\[
\begin{split}
\Gamma_A\text{ has finitely many components}
   &\Longrightarrow
     \Gamma_B\text{ has finitely many components},\\
B\text{ has finite representation type}
   &\Longrightarrow
     A\text{ has finite representation type}.
\end{split}
\]
The second implication holds, more generally, for every nonzero
free central extension $O\subseteq S$ for which $S\otimes_O A$ is
an Artin algebra.
\end{proposition}

\begin{proof}
Write $\mathfrak m=\rad O$ and $k=O/\mathfrak m$.
Put $F=S\otimes_O-$.  In the finite-stage argument, $R$ denotes
restriction from $A'=O'\otimes_O A$ to $A$.
The strict henselization is faithfully flat, its maximal ideal is
$\mathfrak mS$, and its residue field is $k^{\mathrm{sep}}$.
It is the filtered union of the finite local \'etale extensions
corresponding to finite separable subextensions of
$k^{\mathrm{sep}}/k$
\cite[Tags 04GK and 07QM]{StacksProject}.
Since $\mathfrak m$ is nilpotent, the filtration by
$\mathfrak m^iS$ has finite-dimensional $k^{\mathrm{sep}}$-factors.
Thus $S$ is artinian and $B$ is an Artin algebra.

For later use, $S$ is free over $O$, even when
$[k^{\mathrm{sep}}:k]$ is infinite.  Lift a $k$-basis of
$S/\mathfrak mS$ to obtain a map $O^{(I)}\to S$.  Its cokernel
equals its product with $\mathfrak m$, so is zero by nilpotence.
If $K$ is the kernel, flatness of $S$ shows that
$K/\mathfrak mK=0$, because the chosen map becomes an isomorphism
modulo $\mathfrak m$.  Again nilpotence gives $K=0$.

Every finite $B$-module $Y$ descends to a finite local \'etale stage
$O'\subseteq S$: a finite presentation uses only finitely many
coefficients of $S$.  Write $Y=S\otimes_{O'}Y'$ and
$A'=O'\otimes_O A$.  At this finite stage choose a separability
idempotent
\[
 e=\sum_{i=1}^q x_i\otimes y_i\in O'\otimes_O O',
 \qquad
 \sum_i x_i y_i=1,\qquad (a\otimes1)e=e(1\otimes a)
 \quad(a\in O').
\]
The counit $O'\otimes_O RY'\to Y'$ has the $A'$-linear section
$y\mapsto\sum_i x_i\otimes y_i y$.  After extending to $S$,
$Y$ is therefore a summand of $FX$ for a finite $A$-module $X$.
If $Y$ is indecomposable, decomposition of $X$ and the local
endomorphism ring of $Y$ show that $Y$ is a summand of $FX_0$
for some indecomposable summand $X_0$ of $X$.
Lemma~\ref{lem:generic-add} gives a unique such old isomorphism
class, which we call the label of $Y$.

We compute irreducible morphisms after extension.
For finite $A$-modules $U,V$, finite presentation and flatness give
\begin{equation}\label{eq:generic-1}
S\otimes_O\Hom_A(U,V)
       \ \simeq\ \Hom_B(FU,FV).
\end{equation}
For a finite module $M$, put $E=\End_A(M)$.
The ideal $S\otimes_O J(E)$ is nilpotent.
Moreover,
\[
 (S\otimes_O E)/(S\otimes_O J(E))
       \simeq k^{\mathrm{sep}}\otimes_k(E/J(E))
\]
is semisimple.  To check the last assertion, each simple factor
of $E/J(E)$ is a matrix ring over a finite-dimensional division
$k$-algebra $\Delta$.  If $L$ is the centre of $\Delta$, then
$k^{\mathrm{sep}}\otimes_k L$ is a finite product of fields.
Indeed, the maximal separable subextension of $L/k$ splits into
copies of $k^{\mathrm{sep}}$, and its remaining purely inseparable
extension stays a field after a separable extension.
The central simple $L$-algebra $\Delta$ remains central simple
over each of these fields.  Consequently
\begin{equation}\label{eq:generic-2}
J(S\otimes_O E)=S\otimes_O J(E).
\end{equation}
Applying \eqref{eq:generic-2} to $M=U\oplus V$ identifies its off-diagonal corners:
\begin{equation}\label{eq:generic-3}
\rad_B(FU,FV)=S\otimes_O\rad_A(U,V).
\end{equation}
Here $\rad_A$ and $\rad_B$ are the categorical radicals in the
full finite-module categories.

Their squares also agree.  A term in
$\rad_B^2(FU,FV)$ factors as
$FU\xrightarrow{a}Z\xrightarrow{b}FV$, with both maps radical.
Choose a split inclusion $i:Z\to FT$ and a retraction
$p:FT\to Z$, where $T$ is finite over $A$.
Then $ba=(bp)(ia)$, and both $bp$ and $ia$ are radical because
the categorical radical is an ideal.  By \eqref{eq:generic-3} they are finite sums
of extended old radical maps.  Their composite is thus in
$S\otimes_O\rad_A^2(U,V)$.  Conversely, every extended old
radical-square factorization is a new one.  Flatness now gives
\begin{equation}\label{eq:generic-4}
\Irr_B(FU,FV)
   =\frac{\rad_B(FU,FV)}{\rad_B^2(FU,FV)}
   \ \simeq\
 S\otimes_O
       \frac{\rad_A(U,V)}{\rad_A^2(U,V)}.
\end{equation}

Suppose that $U,V$ are indecomposable and
$\Irr_A(U,V)\ne0$. Put
\[
 \Delta_U=\End_A(U)/J(\End_A(U)),\qquad
 \Delta_V=\End_A(V)/J(\End_A(V)).
\]
The space $\Irr_A(U,V)$ is free of positive finite rank as a right
$\Delta_U$-module and as a left $\Delta_V$-module.
Hence \eqref{eq:generic-4} is free of positive rank over the respective extended
semisimple rings.  If $e$ is the idempotent projecting onto any
chosen indecomposable summand of $FU$, its nonzero residue
$\bar e$ satisfies
\[
            \Irr_B(FU,FV)\bar e\ne0.
\]
Decomposing $FV$ shows that this chosen summand has an irreducible
map to some summand of $FV$.  The left-module version says that
every chosen summand of $FV$ has an incoming edge from a summand
of $FU$.  Thus an old edge can be lifted starting at every
constituent, in either direction.

If $\Gamma_A$ has finitely many components, choose one vertex
$X_i$ in each.  Starting at any vertex of $\Gamma_B$, take an old
path from its label to the appropriate $X_i$ and lift it edge by
edge as above.  The new vertex is connected to a summand of
$FX_i$.  There are only finitely many such summands, so
$\Gamma_B$ has finitely many components.

Finally, for any extension in the last assertion, each finite
old indecomposable $X$ has a nonzero finite extension $FX$ and
therefore an indecomposable constituent.  By
Lemma~\ref{lem:generic-add}, no constituent can belong to two
different old labels.  If only finitely many new indecomposable
types exist, only finitely many old types exist.
\end{proof}

\subsection{Cohen coefficients and arbitrary modules}

In this section a \emph{coefficient ring} $C$ means a field or a
truncated Cohen ring of characteristic $p^r$, where $p$ is prime
and $r\ge2$.
In the latter case its maximal ideal is $(p)$ and
\begin{equation}\label{eq:generic-5}
\ann_C(p^a)=p^{r-a}C\qquad(0\le a\le r).
\end{equation}
An extension of coefficient rings will always have the same
characteristic.

\begin{lemma}\label{lem:cohen-coefficients}
Let $O$ be a commutative artinian local ring with residue field
$k$.  There is an embedded coefficient ring $C\subseteq O$
with residue field $k$ and the same characteristic as $O$.
The rings $O$ and every finite central $O$-algebra are finite
$C$-modules.

If $C\subseteq D$ is an extension of coefficient rings, then
$D$ is nonzero free over $C$, with basis any lifts of a residue
field basis.  The functor
$M\mapsto M^\vee=\Hom_C(M,C)$ is an exact duality on finite
$C$-modules, and induces the usual finite-module duality for
every finite central $C$-algebra.
\end{lemma}

\begin{proof}
Cohen structure for the complete local ring $O$ gives a coefficient
field in equal characteristic, and a homomorphism from a complete
Cohen discrete valuation ring in mixed characteristic
\cite[Tags 0326 and 032A]{StacksProject}.
If $\operatorname{char}O=p^r$, the kernel of the latter map is
exactly $(p^r)$: ideals in that discrete valuation ring are
powers of $p$, and the characteristic determines the exponent.
Its image is the required embedded truncated ring.
Write $\mathfrak m=J(O)$.
Lift bases of the finitely many vector spaces
$\mathfrak m^i/\mathfrak m^{i+1}$ over $k=O/\mathfrak m$.
Successively subtracting $C$-linear combinations of these lifts
expresses every element of $O$ in their finite $C$-span.
Finiteness of a finite $O$-algebra over $C$ follows.

For the freeness assertion, the field case is immediate.
In characteristic $p^r$, let $(b_i)$ lift a residue field basis.
Reduction modulo $p$, followed by $r$ successive corrections,
expresses every element of $D$ as a finite sum $\sum c_i b_i$.
If a nonzero finite relation existed, let $a<r$ be the least
$p$-adic valuation of its coefficients and write $c_i=p^a c_i'$,
with at least one $c_i'$ a unit.  Equation \eqref{eq:generic-5} in $D$ gives
$\sum c_i'b_i\in p^{r-a}D\subseteq pD$, contradicting residue
linear independence.  This proves freeness for any cardinal rank.

The field duality is familiar.  In the truncated case, a map
$(p^a)\to C$ sends $p^a$ to an element annihilated by $p^{r-a}$,
hence to $p^a c$ for some $c\in C$.  It extends to multiplication
by $c$ on $C$.  Baer's criterion proves that $C$ is injective.
Its socle is simple and essential, so it is also a cogenerator.
Every finite $C$-module is a finite sum of cyclic modules
$C/(p^a)$, and
\[
           \Hom_C(C/(p^a),C)=p^{r-a}C.
\]
On these cyclic modules the evaluation map to the double dual is
an isomorphism.  It is therefore an isomorphism on every finite
$C$-module.  Exactness and the asserted algebra-module dualities
follow.
\end{proof}

Fix henceforth a finite central $C$-algebra $A$ and a coefficient
extension $C\subseteq D$.  Put
\begin{equation}\label{eq:generic-6}
B=D\otimes_C A,\qquad F=D\otimes_C-,
\end{equation}
and use $R$ for the corresponding restriction functors, from $B$
to $A$ and from $D$ to $C$.
Set
\[
 I_A=\Hom_C(A,C),\qquad
 \nu_A(P)=I_A\otimes_A P,
\]
and define $I_B,\nu_B$ using $D$.  These are bimodules and tensor
functors, so their definitions make sense on arbitrary modules.

\begin{lemma}\label{lem:all-module-translation}
The tensor functor $\nu_A$ gives an equivalence from all projective
$A$-modules to all injective $A$-modules.  It induces an equivalence
\begin{equation}\label{eq:generic-7}
T_A:\Mod A/[\operatorname{Proj}A]
       \longrightarrow
       \Mod A/[\operatorname{Inj}A].
\end{equation}
Here $\operatorname{Proj}A$ and $\operatorname{Inj}A$ are the full
subcategories of all projective and all injective $A$-modules.
The equivalence agrees with $\tau_A$ on finite modules without
projective summands.  Restriction in \eqref{eq:generic-6} preserves projectives and injectives,
and there are natural isomorphisms
\begin{equation}\label{eq:generic-8}
R\nu_B\simeq\nu_A R,\qquad RT_B\simeq T_A R,
\end{equation}
the second in the quotient categories in \eqref{eq:generic-7}.
\end{lemma}

\begin{proof}
Finite coefficient duality gives the Nakayama equivalence between
finite projectives and finite injectives.  Every projective is a
sum of finite indecomposable projectives, by the projective-cover
argument in Lemma~\ref{lem:generic-add}.
Every injective is a sum of finite indecomposable injectives as
well.  Indeed, every nonzero module over an artinian ring contains
a simple submodule, so its socle is essential.  The direct sum of
the injective envelopes of the simple summands of a socle is
injective: every left ideal is finitely generated, so a map from
it into such a sum factors through a finite subsum, to which
Baer's criterion applies.  Extend the prescribed socle embedding
into an injective module.  Essentiality makes this extension
injective; it splits, and its complement has zero socle and hence
is zero.  Since all maps between the sums in question are
column-finite matrices, the finite Nakayama equivalence extends
to all cardinalities by the displayed tensor functor.

To construct \eqref{eq:generic-7}, consider arrows
$P_1\xrightarrow{d}P_0$ between arbitrary
projectives.  Mod out their arrow category by the ideal generated
by
\begin{equation}\label{eq:generic-9}
P\to0,\qquad0\to P,\qquad P\xrightarrow{1}P.
\end{equation}
Cokernel gives an equivalence with
$\Mod A/[\operatorname{Proj}A]$.
Every module has a projective presentation, and every map between
cokernels lifts first in degree zero and then in degree one.
For a diagram $(f_1,f_0)$ from $d:P_1\to P_0$ to
$e:Q_1\to Q_0$, suppose that its cokernel map
factors through a projective $Q$.  Lift the map from $Q$ into the
target cokernel to its degree-zero projective and subtract the
resulting diagram through $0\to Q$.  The remaining $f_0$ has image
in $\im e$, so there is $h:P_0\to Q_1$ with $eh=f_0$.
Subtract the diagram $(hd,eh)$, which factors through the identity
arrow on $P_0$.  The remainder $(f_1-hd,0)$ factors through
$P_1\to0$.  This proves precisely the claimed kernel.

For arrows $d:P_1\to P_0$ and $e:Q_1\to Q_0$ between injectives,
kernel instead gives the quotient
$\Mod A/[\operatorname{Inj}A]$.  A map between kernels extends in
degree one by injectivity of the target and then in degree zero.
If its kernel map factors through an injective $Q$, subtract the
diagram through $Q\to0$.  The remaining degree-one map vanishes
on the source kernel, so it is $hd$ for a map $h$ from the source
degree-zero injective to the target degree-one injective.
Subtract $(hd,eh)$ through the identity arrow.
The remainder, with degree-one component zero, factors through
$0\to Q_0$.  Thus the same three types \eqref{eq:generic-9} give exactly the
kernel ideal.  Applying $\nu_A$ to arrows now proves \eqref{eq:generic-7}.
For a finite minimal projective presentation, this construction
is $\ker(\nu_A P_1\to\nu_A P_0)=\tau_A M$.
It is the tensor version of the all-module construction of
\cite[Lemmas 5.2--5.4 and Proposition 5.5]{Krause1997}.

Because $A$ is finitely presented over the noetherian ring $C$
and $D$ is flat,
\[
 I_B=\Hom_D(D\otimes_C A,D)
       \simeq D\otimes_C\Hom_C(A,C)=D\otimes_C I_A.
\]
For every $B$-module $Q$, the natural isomorphism in \eqref{eq:generic-8} is
\begin{equation}\label{eq:generic-10}
\begin{split}
 R\bigl((D\otimes_C I_A)\otimes_B Q\bigr)&\longrightarrow
                         I_A\otimes_A RQ,\\
             (d\otimes\varphi)\otimes q&\longmapsto
                         \varphi\otimes dq.
 \end{split}
\end{equation}
Its inverse is $\varphi\otimes q\mapsto(1\otimes\varphi)\otimes q$.
For $a\in A$ and $d'\in D$, the balancing relation on the left
sends $(dd'\otimes\varphi a)\otimes q$ and
$(d\otimes\varphi)\otimes d'aq$ to the same tensor on the right;
the $C$-balancing relation is checked in the same way.
Thus these are mutually inverse natural maps.
Restriction preserves projectives because $RB$ is free over $A$;
it preserves injectives because its left adjoint $F$ is exact.
Apply \eqref{eq:generic-10} to the arrow construction.  Cokernels, kernels, and
the three types \eqref{eq:generic-9} are preserved, which proves the second
isomorphism in \eqref{eq:generic-8}.
\end{proof}

\subsection{Components under arbitrary coefficient extension}

Let $\mathcal C_A$ be the set of ordinary components of $\Gamma_A$
containing neither a projective nor an injective vertex.
For an arbitrary $A$-module $M$ define
\begin{equation}\label{eq:generic-11}
\operatorname{Col}(M)=
 \{\,\mathcal U\in\mathcal C_A:
       M\text{ has a finite indecomposable direct summand in }
       \mathcal U\,\}.
\end{equation}

\begin{lemma}\label{lem:component-colours}
For arbitrary modules, the set in \eqref{eq:generic-11} takes direct sums to unions.
For a finite indecomposable nonprojective $B$-module $Y$,
\begin{equation}\label{eq:generic-12}
\operatorname{Col}(R\tau_B Y)
                   =\operatorname{Col}(RY),
\end{equation}
and the corresponding equality holds for $\tau_B^{-}$ at a
noninjective module.
\end{lemma}

\begin{proof}
If a finite indecomposable $W$ is a summand of a direct sum,
its inclusion factors through a finite subsum.
The resulting endomorphisms of $W$ sum to its identity.
At least one is invertible, since $\End_A(W)$ is local.
Thus $W$ is a summand of one of the original modules.
This proves the union assertion.

If a finite nonprojective indecomposable $W$ is a stable retract
of $M$, choose representatives $a:W\to M$ and $b:M\to W$.
Then $ba-1_W$ factors through a projective.  Such an endomorphism
of $W$ is a nonunit, since a unit would make $W$ a summand of a
projective.  Hence $ba$ is a unit, and $(ba)^{-1}b$ is an actual
retraction.  The same reasoning applies to a costable retract
of a finite noninjective indecomposable.

For $W$ in a component in $\mathcal C_A$, the translate $\tau_AW$
exists, is noninjective, and belongs to the same ordinary component:
an indecomposable summand of the middle term of its almost split
sequence supplies a path between $W$ and $\tau_AW$.
Apply \eqref{eq:generic-7}--\eqref{eq:generic-8} to a summand $W$ of $RY$, and correct the resulting
costable retraction to an actual retraction as above.
This gives a summand $\tau_AW$ of $R\tau_BY$ in the same component.
The inverse equivalence, followed by the stable retraction
argument, gives the reverse inclusion in \eqref{eq:generic-12}.
The assertion for $\tau_B^{-}$ follows by the same inverse
equivalence.
\end{proof}

Call a finite indecomposable $B$-module \emph{induced} if it is a
summand of $FX$ for some finite $A$-module $X$.
Lemma~\ref{lem:generic-add} gives it a unique indecomposable old
label $X$ and gives $RY\simeq X^{(J)}$.
All indecomposable projectives are induced, since $B=FA$.
All indecomposable injectives are induced, since $I_B=FI_A$.

\begin{lemma}\label{lem:noninduced-splitting}
At a noninduced finite indecomposable $B$-module, both the
almost split sequence ending there and the almost split
sequence starting there split on restriction to $A$.
\end{lemma}

\begin{proof}
First, the ending map $q:E\to Y$ of a finite almost split sequence
factors every nonretraction $f:M\to Y$, even when $M$ is arbitrary.
Every finite submodule $M_0\subseteq M$ gives a nonretraction
$f|_{M_0}$, so the pullback of the almost split sequence splits
over $M_0$.  Every map from a finitely presented module into $M$
has finite image.  Thus all such maps lift to the pullback, which
says that this pullback sequence is pure exact.
Its finite kernel $K$ is pure-injective.
Put $K^\vee=\Hom_D(K,D)$; finite duality gives
$K=\Hom_D(K^\vee,D)$.
For a pure inclusion $U\subseteq V$, tensoring with the right
$B$-module $K^\vee$ remains injective, and injectivity of $D$
makes
\[
 \Hom_B(V,K)
  \simeq\Hom_D(K^\vee\otimes_B V,D)
       \longrightarrow
       \Hom_D(K^\vee\otimes_B U,D)
  \simeq\Hom_B(U,K)
\]
surjective.  Applied to the inclusion of $K$ in the pullback,
this extends $1_K$ and splits it.

Now let $Y$ be noninduced.  The counit
$\epsilon:FRY\to Y$ is not a $B$-retraction.
Otherwise a section from the finitely presented module $Y$
would factor through $FX_0$ for a finite $A$-submodule
$X_0\subseteq RY$, making $Y$ induced.
The preceding paragraph factors $\epsilon$ through the right
almost split map.  But $R\epsilon$ has the $A$-linear section
$y\mapsto1\otimes y$.  Hence the restricted right almost split
sequence splits.

To prove the left assertion, put $D^*=\Hom_C(D,C)$.
Adjunction gives
$\Hom_D(-,D^*)=\Hom_C(R-,C)$, so $D^*$ is injective over $D$.
The decomposition of injectives used in
Lemma~\ref{lem:all-module-translation}, applied to the local
self-injective ring $D$, yields $D^*\simeq D^{(J)}$ with
$J\ne\varnothing$.  For every finite $D$-module $V$ there are
natural isomorphisms
\begin{equation}\label{eq:generic-13}
\begin{split}
 \Hom_C(R\Hom_D(V,D),C)
    &\simeq\Hom_D(\Hom_D(V,D),D^*)\\
    &\simeq (RV)^{(J)}. 
 \end{split}
\end{equation}
Here the second step uses finite generation before passing
$\Hom$ through the direct sum, and then finite $D$-biduality.

The finite $D$-dual $Y^\vee$ is noninduced over $B^\op$.
Indeed, if it were a summand of $FX'$ with $X'$ finite over
$A^\op$, dualizing and using
$(FX')^\vee\simeq F(X'^\vee)$ would make $Y$ induced.
Dualize the left almost split sequence at $Y$ over $D$.
The resulting right almost split sequence at $Y^\vee$ splits
after restriction, by the right assertion already proved.
Dualizing that restricted sequence over $C$ and applying \eqref{eq:generic-13}
splits a direct sum of copies of the original restricted left
sequence.  If $r$ splits its left map in that sum, the inclusion
of one coordinate, followed by $r$ and the projection to that
coordinate, splits the original left map.  This proves the claim.
\end{proof}

\begin{lemma}\label{lem:induced-palette}
Let $Y$ be an induced finite indecomposable $B$-module with old
label $X$.
Every ordinary neighbor $Z$ of $Y$ restricts to an object of
$\Add M$ for a finite $A$-module $M$ all of whose indecomposable
summands belong to the component of $X$.
In particular,
\begin{equation}\label{eq:generic-14}
\operatorname{Col}(RZ)
                       =\operatorname{Col}(RY).
\end{equation}
\end{lemma}

\begin{proof}
Minimal finite projective presentations stay minimal under $F$.
Indeed, $D\otimes_C J(A)$ is a nilpotent ideal of $B$ and is
contained in $J(B)$; the kernels in the extended covers are
therefore still contained in the radicals of their projectives.
The tensor formula for $\nu$ and exactness of $F$ give
\begin{equation}\label{eq:generic-15}
\tau_B(FX)\simeq F(\tau_A X)
\end{equation}
when $X$ has no projective summands.
No projective can be a summand of $FX$ in this case:
its restriction would be a projective in $\Add X$, forcing
$X$ itself to be projective by Lemma~\ref{lem:generic-add}.
The analogous assertions for injective copresentations and
$\tau^{-}$ follow from finite coefficient duality.

Suppose first that $X$ is nonprojective, and write $U=\tau_A X$.
Decompose $FX=Y\oplus Y'$ and, by \eqref{eq:generic-15},
$FU=\tau_B Y\oplus U'$.  Pad the new almost split extension
$\xi_Y\in\Ext_B^1(Y,\tau_B Y)$ by these split complements.
If $p:FX\to Y$ and $j:\tau_B Y\to FU$ are the corresponding
projection and inclusion, this gives
\begin{equation}\label{eq:generic-16}
\alpha=j_*p^*\xi_Y
       \in\Ext_B^1(FX,FU)
       \simeq D\otimes_C\Ext_A^1(X,U).
\end{equation}
The isomorphism uses a resolution by finite projective
$A$-modules and flatness of $D/C$.  The class $\alpha$ is nonzero because its $(Y,\tau_BY)$
corner is $\xi_Y$.

Let $E=\End_A(X)$ and $J=J(E)$.
For $\delta\in J$, the element $F\delta$ belongs to
$J(\End_B(FX))$, since $D\otimes_C J$ is nilpotent.
The map $pF\delta:FX\to Y$ is not a retraction: a right inverse
$s$ would give the nonzero idempotent $F\delta sp$ in that
nilpotent ideal.  Right almost splitness therefore gives
$\alpha F\delta=0$.
Put
\begin{equation}\label{eq:generic-17}
S_X=\{\eta\in\Ext_A^1(X,U):\eta J=0\}.
\end{equation}
Ordinary Auslander--Reiten duality identifies
$\Ext_A^1(X,\tau_A X)$ with the coefficient dual of
$\underline{\End}_A(X)$, with the natural endomorphism actions
\cite[Chapter IV]{ARS1995}.  Here $\underline{\End}_A(X)$ is the
quotient of $\End_A(X)$ by the ideal of maps factoring through
projective modules.  Consequently \eqref{eq:generic-17} is the dual of
$\Delta_X=E/J$.  This dual takes its values in the simple
socle of $C$, so its residue-field dimension equals that of
$\Delta_X$; as a right $\Delta_X$-space it therefore has
dimension one.  The old almost split class $\eta_X$ is a
nonzero element of this space.  Left almost splitness
annihilates it by $J(\End_A(U))$; the translation equivalence
identifies the two residue division rings.  Thus $S_X$ is also
one-dimensional on the left over
$\Delta_U=\End_A(U)/J(\End_A(U))$.  In particular, for a suitable
division-ring isomorphism $\theta:\Delta_U\to\Delta_X$,
\begin{equation}\label{eq:generic-18}
u\eta_X=\eta_X\theta(u)\qquad(u\in\Delta_U).
\end{equation}
Choose a finite $C$-generating set of $J$.
Then \eqref{eq:generic-17} is the kernel of the finite system
$\eta\mapsto(\eta\delta)_\delta$.
Flatness preserves that kernel, so \eqref{eq:generic-16} belongs to
$D\otimes_C S_X$.

For arbitrary sets $I,J'$,
\begin{equation}\label{eq:generic-19}
\Ext_A^1(X^{(I)},U^{(J')})
       \simeq
       \prod_{i\in I}\ \bigoplus_{j\in J'}
                         \Ext_A^1(X,U).
\end{equation}
In the first variable, take the direct sum of projective
resolutions; applying $\Hom$ gives a product of complexes,
whose cohomology is the product of their cohomologies.
In the second variable, the terms of a finite-module
projective resolution are finitely generated, so $\Hom$
and its cohomology commute with direct sums.
This proves \eqref{eq:generic-19}, including arbitrary cardinalities.

Choose a $C$-basis $(b_i)$ of $D$.
The restriction of a class $d\otimes\eta\in D\otimes_C S_X$
has entries $c_{ji}\eta$, where
$db_i=\sum_j c_{ji}b_j$ in this basis.
Each column is finite.  Therefore $R\alpha$ is a column-finite
matrix with entries in the entire bimodule $S_X$ of \eqref{eq:generic-17}.
Use \eqref{eq:generic-18} to view it as a linear map between free vector spaces
over one division ring.  Choose bases of its kernel and image,
and complements to both.  In the resulting bases it is an
identity block, whose entries are $\eta_X$, and a zero block.
Every basis map and its inverse is column-finite.

These basis changes lift to actual automorphisms of the sums
of $X$ and of $U$.  To see this, lift each matrix entry to the
appropriate finite endomorphism ring.
The ideal of column-finite matrices with radical entries is
nilpotent with the same exponent as that finite radical:
every entry of a product of $n$ such matrices is a finite sum
of products of $n$ radical elements.
Lifts of inverse matrices therefore have products $1+N$
with $N$ in this nilpotent ideal, and
$1-N+N^2-\cdots$ supplies inverse corrections.
Thus the restricted middle term of the padded extension is
\begin{equation}\label{eq:generic-20}
E_X^{(\rho)}\oplus
                 U^{(\gamma)}\oplus X^{(\beta)},
\end{equation}
where $\rho,\gamma,\beta$ are cardinals and $E_X$ is the middle
term of the old almost split sequence.
The class $R\alpha$ is itself nonzero: under derived
induction--restriction adjunction, its pullback along
$X\to RFX$, $x\mapsto1\otimes x$, corresponds to $\alpha$.
All indecomposable summands of the finite module
$E_X\oplus U\oplus X$ lie in the ordinary component of $X$.
Every predecessor $Z$ of $Y$ is a summand of the middle term
of the new almost split sequence, and hence $RZ$ belongs to
the $\Add$-category of this finite module by \eqref{eq:generic-20}.

Suppose that $Y$ is projective, with
projective old label $P$ and simple top $S_P$.
Since $D\otimes J(A)\subseteq J(B)$, the restricted top of $Y$
is semisimple of the form $S_P^{(\lambda)}$, whereas
$RY=P^{(\kappa)}$.
Lift the epimorphism $P^{(\kappa)}\to S_P^{(\lambda)}$
through its projective cover
$P^{(\lambda)}\to S_P^{(\lambda)}$.
The resulting map $P^{(\kappa)}\to P^{(\lambda)}$ is onto
modulo $J(A)$, hence onto by nilpotence, and splits.
Its kernel is a projective in $\Add P$, say $P^{(\mu)}$.
Taking the kernel of the top epimorphism gives
\begin{equation}\label{eq:generic-21}
R\rad_B Y\simeq
               (\rad_A P)^{(\lambda)}\oplus P^{(\mu)}.
\end{equation}
The predecessors of $Y$ are summands of $\rad_B Y$, so this
is the required finite palette at a projective boundary.

At an injective $Y$ with old label $I$, the restricted socle
is a sum $S_I^{(\lambda)}$ of the simple socle of $I$.
Indeed, $\soc_A I$ is essential, every simple submodule of
$I^{(\kappa)}$ is of this type, and $J(A)$ kills the restricted
$B$-socle.  Embed its injective envelope $I^{(\lambda)}$ into
$RY=I^{(\kappa)}$ by extending the socle inclusion.
Essentiality makes the extension a monomorphism.
It splits, and its complementary injective belongs to
$\Add I$, say $I^{(\mu)}$.
Taking the quotient by the original socle yields
\begin{equation}\label{eq:generic-22}
R(Y/\soc_B Y)\simeq
               (I/\soc_A I)^{(\lambda)}\oplus I^{(\mu)}.
\end{equation}
This treats the successors at the injective boundary.
The remaining successors of an induced noninjective module
are treated by its almost split sequence starting there,
using \eqref{eq:generic-15} for $\tau^{-}$ and then \eqref{eq:generic-16}--\eqref{eq:generic-20}.
The remaining predecessors of an injective module were
already treated by \eqref{eq:generic-16}--\eqref{eq:generic-20}.

In each case $RZ$ is a nonzero member of $\Add M$ for the
stated finite palette.  Lemma~\ref{lem:generic-add} therefore
decomposes it into nonzero finite old indecomposables in
that one component.
If this component is in $\mathcal C_A$, both sides of \eqref{eq:generic-14}
are its singleton; otherwise both are empty.
\end{proof}

\begin{proposition}\label{prop:cohen-components}
For every extension \eqref{eq:generic-6}, distinct components in $\mathcal C_A$
cannot become connected after extension.  In particular,
\[
       \Gamma_A\text{ has infinitely many components}
             \quad\Longrightarrow\quad
       \Gamma_B\text{ has infinitely many components}.
\]
\end{proposition}

\begin{proof}
Consider an ordinary edge $Z\to Y$ in $\Gamma_B$.
If one endpoint is induced,
Lemma~\ref{lem:induced-palette} gives equality of the two sets
in \eqref{eq:generic-11}.  If neither is induced, the right almost split sequence
ending at $Y$ splits after restriction.
Since $Z$ is a summand of its middle term,
Lemmas~\ref{lem:component-colours} and
\ref{lem:noninduced-splitting} give
\[
                 \operatorname{Col}(RZ)
                      \subseteq\operatorname{Col}(RY).
\]
The left almost split sequence starting at $Z$ splits after
restriction and contains $Y$ in its middle term.
Its translation equality gives the reverse inclusion.
Thus $\operatorname{Col}(R-)$ is constant on every ordinary
edge, including edges with two noninduced endpoints.

There are only finitely many old components containing a
projective or an injective, because there are only finitely
many such vertices.  If $\Gamma_A$ has infinitely many
components, infinitely many belong to $\mathcal C_A$.
For each choose a vertex $X$.  Every constituent of $FX$
has as its colour set the singleton consisting of the
component of $X$.  A finite path cannot join distinct
such singleton sets, by the edge equality just proved.
\end{proof}

\subsection{Rational families and all fibre homomorphisms}

For a coefficient ring $C$ with residue field $k$, let $C(t)$
be the localization of $C[t]$ at the polynomials with nonzero
residue in $k[t]$; define $C(t,s)$ in the same way.
These are coefficient rings of the same characteristic, with
residue fields $k(t)$ and $k(t,s)$.
A polynomial with nonzero residue will be called primitive.

We use the following part of Crawley-Boevey's theorem.
For an Artin algebra over a commutative artinian local ring $C$,
existence of a generic module is equivalent to existence of a
nonzero $A$--$C(t)$-bimodule which is indecomposable over $A$
and finite over $C(t)$; the central $C$-actions agree
\cite[\S9.6, statements (3)--(4)]{CrawleyBoevey1992}.
This implication does not require an infinite residue field.

\begin{lemma}\label{lem:generic-rational-family}
Suppose that a finite central $C$-algebra $A$ has a generic
module.  There are a primitive polynomial $f\in C[t]$ and a
family $V_t$ over $C[t]_f$, of fixed finite cyclic coefficient
type, whose two independent fibres satisfy
\begin{equation}\label{eq:generic-23}
V_t\not\simeq V_s
                   \quad\hbox{over }A_{C(t,s)}.
\end{equation}
Here $A_T=T\otimes_C A$ for a commutative $C$-algebra $T$.
The two modules in \eqref{eq:generic-23} are the pullbacks under
$t\mapsto t$ and $t\mapsto s$ to $C(t,s)$.
Fixed cyclic coefficient type means a fixed finite direct sum of
$C[t]_f/(p^a)$ in characteristic $p^r$, or a fixed-rank free module
when $C$ is a field.
\end{lemma}

\begin{proof}
Take the bimodule $G$ supplied by the quoted theorem.
In characteristic $p^r$ its coefficient module is
\begin{equation}\label{eq:generic-24}
G\simeq\bigoplus_{a=1}^r
                      (C(t)/(p^a))^{m_a};
\end{equation}
over a field it is $C(t)^m$.
Its underlying $A$-module has infinite length: a nonzero
successive $p$-layer in \eqref{eq:generic-24} is a nonzero finite-dimensional
$k(t)$-space, hence has infinite dimension over $k$, whereas
each simple $A$-module has finite central length.
Choose a finite cyclic presentation of $A$ over $C$.
Its multiplication table, the matrices giving the action on
\eqref{eq:generic-24}, and the witnesses for the required $p$-divisibilities
use finitely many rational functions.
Clear their primitive denominators, including those in the
finitely many module identities, by one $f$.
This defines $V_t$ over $C[t]_f$ with the cyclic module \eqref{eq:generic-24}
replaced by the same sum over $C[t]_f$.

Suppose that its independent fibres were isomorphic.
Write matrices for an isomorphism and its inverse over
$C(t,s)$, including the cyclic divisibility witnesses.
For each of their finitely many denominator polynomials,
choose a nonzero coefficient when its residue is viewed as a
polynomial in $t$.  Their product is a nonzero polynomial in
$s$.  A separable closure of $k$ is infinite, so it contains
an element $\lambda$ avoiding its roots and the fibre
denominators.  The field $k_0=k(\lambda)$ is finite separable
over $k$.  Let $C_0/C$ be its finite local \'etale lift and
choose a lift $u\in C_0$ of $\lambda$.
Specializing $s=u$ leaves all the denominators primitive
in $t$ and yields
\begin{equation}\label{eq:generic-25}
C_0(t)\otimes_{C(t)}G
             \simeq C_0(t)\otimes_{C_0}V_u.
\end{equation}
The coefficient extension satisfies
\[
 C_0(t)\cong C_0\otimes_C C(t).
\]
Indeed, the determinant of multiplication by a primitive polynomial
in $C_0[t]$ has nonzero residue norm in $k[t]$. The adjugate matrix
therefore makes that polynomial invertible after the displayed base
change. This identifies the two localizations. Their free rank is
$[k_0:k]$. Thus the left side of \eqref{eq:generic-25}, restricted
to $A$, is a positive finite sum of copies of $G$.
The module $V_u$ is finite over $A$, and $C_0(t)$ is free over
$C_0$ by Lemma~\ref{lem:cohen-coefficients}.
The right side of \eqref{eq:generic-25} therefore belongs to $\Add V_u$.
Its summand $G$ belongs to $\Add V_u$ as well.
Lemma~\ref{lem:generic-add} says that an indecomposable object
of that category is finite, a contradiction.
\end{proof}

\begin{lemma}\label{lem:whole-hom-specialization}
Let $V_t$ be the family in Lemma~\ref{lem:generic-rational-family}.
Bars in the fibre calculations denote reduction to the residue field.
There are primitive polynomials $h\in C[t,s]$ and
$c\in C[t]$, and an integer $b\ge1$, with the following property.
For every coefficient extension $C\subseteq D$ and every
$u\in D$ with
\begin{equation}\label{eq:generic-26}
\bar f(\bar u)\bar c(\bar u)\ne0,
\end{equation}
the fibres isomorphic to $V_u$ among all fibres satisfying
\eqref{eq:generic-26} have at most $b$ distinct residue parameters.
The modules in these fibres are not required to be indecomposable.

After inverting $h$ as well as the two fibre denominators, the
entire ordinary Hom space commutes with every such evaluation.
\end{lemma}

\begin{proof}
We give the coefficient calculation in characteristic $p^r$;
for a field, all cyclic modules below are free and the
arguments about $p$-torsion are omitted.
Put
\[
 R_0=C[t,s]_{f(t)f(s)}.
\]
For the two fixed underlying cyclic modules, the entire
coefficient-linear Hom module is a finite direct sum $E_0$
of modules $R_0/(p^a)$.
Indeed,
\begin{equation}\label{eq:generic-27}
\Hom_{R_0}(R_0/(p^a),R_0/(p^b))
       \simeq R_0/(p^{\min(a,b)}),
\end{equation}
where a representative $z$ acts by multiplication by
$p^{\max(b-a,0)}z$ in $R_0/(p^b)$.
Choose finite $C$-generators $a_1,\ldots,a_q$ of $A$.
Write $\rho_t$ and $\rho_s$ for their action matrices on the two
underlying cyclic modules.
The complete intertwining equations are the map
\[
 \begin{split}
 \Delta:E_0&\longrightarrow F_0=E_0^{\,q},\\
 z&\longmapsto
   \bigl(z\rho_t(a_i)-\rho_s(a_i)z\bigr)_{i=1}^q .
 \end{split}
\]
Set
\[
                H=\ker\Delta,\qquad I=\im\Delta,\qquad
                K=\coker\Delta .
\]
All three are finite $R_0$-modules.

After passage to $C(t,s)$, each of $H,I,K$ is a finite direct
sum of cyclic coefficient modules.
For each of these three modules, choose such a decomposition
and its inverse.  Since the modules are finitely presented,
the maps and the equations saying that their composites are
identities spread after inverting one more primitive
polynomial $h$.  Thus $H_h,I_h,K_h$ each have a finite cyclic
decomposition over $R= (R_0)_h$.

Consider an evaluation $R\to D$, $t\mapsto u$, $s\mapsto v$.
For $0<a<r$ the free periodic resolution of $R/(p^a)$ is
\begin{equation}\label{eq:generic-28}
\cdots\xrightarrow{p^a}R\xrightarrow{p^{r-a}}R
        \xrightarrow{p^a}R\longrightarrow R/(p^a)
        \longrightarrow0.
\end{equation}
It remains exact after tensoring with $D$, because
$\ann_D(p^a)=p^{r-a}D$ and
$\ann_D(p^{r-a})=p^aD$.
The summand $R/(p^r)=R$ is free.
The cyclic decompositions therefore imply
\begin{equation}\label{eq:generic-29}
\Tor_1^R(I_h,D)=0,\qquad
                 \Tor_1^R(K_h,D)=0.
\end{equation}
Apply these two vanishings separately to
\begin{equation}\label{eq:generic-30}
\begin{split}
 0&\longrightarrow H_h\longrightarrow (E_0)_h
                         \longrightarrow I_h\longrightarrow0,\\
 0&\longrightarrow I_h\longrightarrow (F_0)_h
                         \longrightarrow K_h\longrightarrow0.
 \end{split}
\end{equation}
The first makes $H_h\otimes_R D$ the kernel of the map onto
$I_h\otimes_R D$.  The second embeds that image in
$(F_0)_h\otimes_R D$.
Formula \eqref{eq:generic-27} remains valid after evaluation, so the
specialized $\Delta$ is precisely the full ordinary
intertwining map.  Consequently
\begin{equation}\label{eq:generic-31}
H_h\otimes_R D
                   \simeq \Hom_{A_D}(V_u,V_v).
\end{equation}
Both image and cokernel in \eqref{eq:generic-30} are necessary for this kernel
identification.

It remains to turn \eqref{eq:generic-31} into a uniform bound.
Order the cyclic summands by their exponents $a$.
Modulo $p$, a map from an exponent-$a$ summand to an
exponent-$b$ summand with $a<b$ is zero, by \eqref{eq:generic-27}.
Thus its matrix on the top is block triangular; write $z_{aa}$ for
its diagonal block on the exponent-$a$ summands.
A map between two modules of this same cyclic type is
invertible exactly when
\begin{equation}\label{eq:generic-32}
\prod_{a=1}^r\det(z_{aa})\ne0
\end{equation}
in the residue field; empty blocks contribute $1$.
In fact, this condition makes the map onto modulo $p$,
then onto by nilpotence, and finally an isomorphism because
its source and target have equal finite coefficient length.

Choose finite generators $h_1,\ldots,h_N$ of $H_h$.
Insert $\sum_i z_i h_i$ into \eqref{eq:generic-32}, and reduce modulo $p$.
The result is a polynomial
\begin{equation}\label{eq:generic-33}
Q(z_1,\ldots,z_N)\in
 k[t,s]_{\bar f(t)\bar f(s)\bar h}
                           [z_1,\ldots,z_N].
\end{equation}
It is zero over $k(t,s)$.
Otherwise, since that field is infinite, coefficients
$z_i\in k(t,s)$ could be chosen with $Q(z)\ne0$:
one successively avoids the finitely many roots of a nonzero
coefficient polynomial in the last variable.
Lift these coefficients to $C(t,s)$.
Condition \eqref{eq:generic-32} would give an isomorphism forbidden by \eqref{eq:generic-23}.
Since the coefficient ring in \eqref{eq:generic-33} embeds in $k(t,s)$,
$Q$ is identically zero already in that ring.
Equation \eqref{eq:generic-31} therefore excludes every isomorphism when
$\bar h(\bar u,\bar v)\ne0$ and the fibre denominators are
nonzero.  Thus
\begin{equation}\label{eq:generic-34}
V_u\simeq V_v
                     \quad\Longrightarrow\quad
                 \bar h(\bar u,\bar v)=0.
\end{equation}
Choose a nonzero coefficient $\bar c(t)$ of $\bar h(t,s)$
as a polynomial in $s$, and lift it to $c(t)\in C[t]$.
For a residue parameter $\bar u$ satisfying \eqref{eq:generic-26},
$\bar h(\bar u,s)$ is a nonzero polynomial of degree at most
$b=\max\{1,\deg_s\bar h\}$.
It has at most $b$ distinct roots in any field.
This and \eqref{eq:generic-34} prove the claimed bound on residue parameters.
\end{proof}

\subsection{Finite coefficient capture}

\begin{lemma}\label{lem:finite-cohen-capture}
Every finite subset of a coefficient ring $D$ is contained
in a coefficient subring $C_0\subseteq D$ of the same
characteristic whose residue field is finitely generated
over its prime field.
\end{lemma}

\begin{proof}
For fields, take the subfield generated by the finite subset
over the prime field.
Suppose that $D$ has characteristic $p^r$, and put $n=r-1$.
For its residue field $k$, choose a $p$-basis $\beta$.
This means that the monomials in finitely many elements of
$\beta$, with exponents less than $p$, form a basis of $k$
over $k^p$.
Their analogues with exponents less than $p^n$ form a basis
over $k^{p^n}$, by iteration.
The Cohen--Witt construction and the Cohen structure
isomorphism identify $D$, after choosing representatives of
$\beta$, with
\begin{equation}\label{eq:generic-35}
C_r(k;\beta)
     =W_r(k^{p^n})\bigl[[b]:b\in\beta\bigr]
                 \ \subseteq\ W_r(k).
\end{equation}
Here $W_r$ denotes length-$r$ Witt vectors, $[b]$ is the
Teichm\"uller representative, and the brackets in \eqref{eq:generic-35}
mean the generated subring
\cite[Corollaries 6.5--6.6 and \S7]{AnscombeJahnke2022}.

Let $S$ be the given finite subset.
Expressions for its elements in \eqref{eq:generic-35} use finitely many
$[b]$ and finitely many Witt vectors in $W_r(k^{p^n})$.
Take the unique $p^n$-th roots in $k$ of all the coordinates
of these Witt vectors.
Expand these finitely many roots in the $p^n$-monomial
basis just described.
Let $\beta_1\subseteq\beta$ contain both the basis elements
in these expansions and the basis elements appearing
originally in the expressions for $S$.
Let $H\subseteq k^{p^n}$ be the finite set of coefficients
in the expansions, and set
\[
                         E=\mathbb F_p(\beta_1,H).
\]
Every chosen root belongs to $E$, so every original Witt
coordinate belongs to $E^{p^n}$.
The set $\beta_1$ is $p$-independent in $E$: a relation over
$E^p$ would be a relation over $k^p$.
Since $E=E^p(\beta_1,H)$, extend $\beta_1$ to a $p$-basis
$\gamma$ of $E$ by choosing a maximal suitable subset of $H$.
For every added element $h\in\gamma\setminus\beta_1$, its
representative $[h]$ already lies in $W_r(k^{p^n})$.
The inclusion of Witt rings thus restricts to
\begin{equation}\label{eq:generic-36}
C_r(E;\gamma)\ \subseteq\ C_r(k;\beta).
\end{equation}
It contains the original Witt vectors and all the
representatives needed for $S$, hence contains $S$.
Transport \eqref{eq:generic-36} to $D$ using \eqref{eq:generic-35}.
Its residue field $E$ is finitely generated, as required.
\end{proof}

We specify how this lemma applies simultaneously to an algebra
and a family.  A finite central $D$-algebra has a finite cyclic
$D$-module presentation.  Its multiplication and unit are
specified by finitely many coefficients and divisibility
equations.  Include them in the finite set in
Lemma~\ref{lem:finite-cohen-capture}.
For the family of Lemma~\ref{lem:generic-rational-family},
also include its action matrices, their divisibility witnesses,
and the coefficients of $f,h,c$.
For Lemma~\ref{lem:whole-hom-specialization}, include finite
presentations of $H,I,K$, their maps in \eqref{eq:generic-30}, their cyclic
decompositions after localization, and the inverse maps.
Every listed matrix is finite.
All rational entries use finitely many polynomial
denominators, whose coefficients are included as well.

The resulting algebra $A_0$ and family over $C_0$ extend to the
given algebra and family over $D$.
All displayed equalities and divisibility conditions descend:
$D$ is faithfully flat over $C_0$ by
Lemma~\ref{lem:cohen-coefficients}.
For example, membership in $(p^a)$ is detected after
tensoring $C_0/(p^a)$ with $D$.
The finitely presented versions of $H,I,K$ extend to the
original modules; exactness of their two sequences \eqref{eq:generic-30}
therefore descends by faithful flatness.
The cyclic decomposition maps remain mutually inverse.
Their two Tor calculations, and the polynomial identity
\eqref{eq:generic-33}, hold after every coefficient extension of $C_0$.
The same integer $b$ consequently gives the residue-parameter bound of
Lemma~\ref{lem:whole-hom-specialization} for parameters satisfying
\eqref{eq:generic-26} over every such extension.

If the residue field $k$ of $D$ is separably closed, fix an
embedding $E^{\mathrm{sep}}\subseteq k$ over the residue
field $E$ of $C_0$.
The strict henselization $C_s=C_0^{\mathrm{sh}}$ embeds in
$D$ with this residue embedding.
To verify this directly, each finite local \'etale
extension of $C_0$ becomes, after tensoring with $D$, a
finite \'etale $D$-algebra.
Its specified residue embedding selects one factor with
residue field $k$; that factor is $D$ by the equivalence
of finite \'etale algebras and their residue algebras.
Projection onto it gives the desired map to $D$.
These maps are compatible, since the residue embeddings
uniquely specify them.
They are injective: a nonzero ideal in a truncated Cohen
ring contains $p^{r-1}$, whereas the target has the same
characteristic.  For fields injectivity is automatic.
Their union is the asserted embedding $C_s\subseteq D$.
In particular,
\begin{equation}\label{eq:generic-37}
A_s=C_s\otimes_{C_0}A_0,\qquad
          D\otimes_{C_s}A_s\simeq A_D
\end{equation}
when $A_D$ denotes the original captured algebra over $D$.

\subsection{Arithmetic orbits of ordinary components}

\begin{lemma}\label{lem:ordinary-edge-bound}
For an Artin algebra $A$, let $P$ and $Q$ be the largest
ordinary composition lengths of its indecomposable
projectives and injectives, respectively, and put $\kappa=1+PQ$.
For every vertex $Y$ of $\Gamma_A$,
\begin{equation}\label{eq:generic-38}
\begin{split}
 \sum_{\substack{X\ \mathrm{distinct}\\X\to Y}}\ell_A(X)
       &\le \kappa\,\ell_A(Y),\\
 \sum_{\substack{Z\ \mathrm{distinct}\\Y\to Z}}\ell_A(Z)
       &\le \kappa\,\ell_A(Y).
 \end{split}
\end{equation}
Let $\sigma$ be a length-preserving automorphism of this
quiver induced by an exact equivalence of finite-module
categories.  If adjacent vertices have finite orbit lengths
$m,n$, and $g=\gcd(m,n)$, then
\begin{equation}\label{eq:generic-39}
\frac{m}{g}\frac{n}{g}\le \kappa^2.
\end{equation}
For every prime $\ell>\kappa^2$, their orbit lengths have the
same $\ell$-adic valuation.
\end{lemma}

\begin{proof}
A projective cover $P_0\to Y$ has at most $\ell_A(Y)$
indecomposable summands, since its top is the top of $Y$.
Thus $\ell_A(P_0)\le P\ell_A(Y)$.
Its kernel has at most that length; its projective cover
$P_1$ consequently has at most $P\ell_A(Y)$
indecomposable summands.
The Nakayama functor takes each such summand to an
indecomposable injective of length at most $Q$.
Since $\tau_A Y$ is a submodule of $\nu_A P_1$,
\[
                         \ell_A(\tau_A Y)\le PQ\ell_A(Y).
\]
For a nonprojective $Y$, every distinct predecessor is
a summand of the middle term of its almost split sequence.
Its length is
$\ell_A(Y)+\ell_A(\tau_A Y)\le \kappa\ell_A(Y)$.
For a projective $Y$, the predecessors are summands of
$\rad Y$, whose length is at most $\ell_A(Y)$.
This proves the first inequality of \eqref{eq:generic-38}.

Dually, an injective envelope of $Y$ has at most
$\ell_A(Y)$ indecomposable summands and length at most
$Q\ell_A(Y)$.
The next term in a minimal injective copresentation has
at most $Q\ell_A(Y)$ indecomposable summands.
Applying the inverse Nakayama functor shows
$\ell_A(\tau_A^{-}Y)\le PQ\ell_A(Y)$.
The left almost split sequence proves the successor
inequality; at an injective boundary use $Y/\soc Y$.

Suppose, for example, that $X\to Y$, with orbit lengths
$m,n$.  Powers of $\sigma^n$ fix $Y$ and give exactly
$m/g$ distinct predecessors of it, all of length
$\ell_A(X)$.
Powers of $\sigma^m$ give $n/g$ distinct successors of $X$,
all of length $\ell_A(Y)$.
Hence \eqref{eq:generic-38} gives
\[
          \frac{m}{g}\ell_A(X)\le \kappa\ell_A(Y),\qquad
          \frac{n}{g}\ell_A(Y)\le \kappa\ell_A(X),
\]
and multiplication gives \eqref{eq:generic-39}.
If the two $\ell$-adic valuations differed, one of
$m/g,n/g$ would be divisible by $\ell$.
Their product would be at least $\ell>\kappa^2$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:arithmetic-family-components}
Let $C_0$ be a coefficient ring whose residue field is
finitely generated over its prime field, and put
$C_s=C_0^{\mathrm{sh}}$.
Let $A_0$ be a finite central $C_0$-algebra.
Suppose that $f\in C_0[t]$ is primitive, that a family of finite
$A_0$-modules over $(C_0)[t]_f$ has fixed cyclic coefficient type,
and that
there are a nonzero residue polynomial
$\bar c\in(C_0/J(C_0))[t]$ and an integer $b\ge1$ giving the
residue-parameter bound of Lemma~\ref{lem:whole-hom-specialization}
for parameters satisfying \eqref{eq:generic-26} over $C_s$.
Then $\Gamma_{A_s}$ has infinitely many components, where
$A_s=C_s\otimes_{C_0}A_0$.
\end{lemma}

\begin{proof}
Assume that the quiver has finitely many components, and
choose an indecomposable vertex in each.
All these finite modules descend to one finite local
\'etale extension $C_1/C_0$ inside $C_s$, because their
presentations use finitely many coefficients.
Let $E$ and $L$ be the residue fields of $C_0$ and $C_1$.
Then $L$ is a finite separable extension of $E$, hence is
finitely generated over the prime field.
Every automorphism of $E^{\mathrm{sep}}$ fixing $L$ lifts
uniquely to an automorphism of $C_s$ fixing $C_1$, by finite
\'etale residue-field equivalence.
Its scalar twist on $A_s$-modules fixes all the chosen
isomorphism classes, preserves ordinary composition length,
and preserves all ordinary irreducible maps.

The constants $P,Q,\kappa$ of Lemma~\ref{lem:ordinary-edge-bound}
are now fixed for this one algebra $A_s$.
We construct a scalar automorphism $\sigma$ and an allowed
parameter $u$ with an orbit of a sufficiently large prime
length $\ell$.

Suppose first that $L$ has characteristic $p>0$.
The algebraic closure of $\mathbb F_p$ in $L$ is a finite
field $\mathbb F_q$.
To see finiteness, choose a transcendence basis $T$ with
$L$ finite over $\mathbb F_p(T)$.
Every finite subextension of its constant field has degree
at most $[L:\mathbb F_p(T)]$, since adjoining $T$ preserves
that degree.  Choose one of maximal degree; adjoining any
further constant cannot increase the degree, so all
constants already lie in it.
Choose a prime $\ell\ne p$ and an element
$\lambda\in\mathbb F_{q^\ell}$ of degree $\ell$ over
$\mathbb F_q$.
The intersection of $L$ with $\mathbb F_{q^\ell}$ is
$\mathbb F_q$.  Since the latter constant extension is
Galois, restriction identifies
\[
 \operatorname{Gal}(L\mathbb F_{q^\ell}/L)
       \simeq
 \operatorname{Gal}(\mathbb F_{q^\ell}/\mathbb F_q).
\]
For justification, the fixed field in $\mathbb F_{q^\ell}$
of the image of the restriction map is exactly its
intersection with $L$; Galois correspondence then makes
the image the whole group.
Choose a generator and extend it to an automorphism
$\sigma$ of $E^{\mathrm{sep}}$ fixing $L$.
It has a $\lambda$-orbit of length $\ell$ and
$[L(\lambda):L]=\ell$.
If $C_s$ is a field, put $u=\lambda$.
In characteristic $p^r$, take the unique lift $u$ of
$\lambda$ satisfying $u^{q^\ell-1}=1$.
It exists uniquely by Hensel lifting, since
$q^\ell-1$ is a unit; more explicitly, a correction to a
root modulo $p^a$ is determined modulo $p$ by its invertible
derivative, and $r$ corrections give the root.
The lifts of $\sigma$ have an orbit of exactly $\ell$
on $u$, by uniqueness and the residue orbit.

Suppose next that $L$ has characteristic zero.
Its algebraic constants form a number field $F$, by the
same bounded-degree argument over $\mathbb Q(T)$.
Choose an odd prime $\ell$ not dividing $[F:\mathbb Q]$
and put $\lambda=\zeta_{\ell^2}$, a primitive
$\ell^2$-th root of unity.
The cyclotomic Galois group has its order-$\ell$ subgroup
generated by
\[
                         \lambda\longmapsto\lambda^{1+\ell}.
\]
This subgroup fixes $F\cap\mathbb Q(\lambda)$:
the degree of that intersection over $\mathbb Q$ divides
$[F:\mathbb Q]$ and is prime to $\ell$.
It therefore acts on $F(\lambda)$ fixing $F$.
The constant field $F$ is algebraically closed in $L$, so
$F(\lambda)\cap L=F$.
The same Galois restriction argument extends this action
to $L(\lambda)$ fixing $L$, and then to
$E^{\mathrm{sep}}$ fixing $L$.
Its orbit on $\lambda$ has length $\ell$, and
\begin{equation}\label{eq:generic-40}
[L(\lambda):L]
   =[F(\lambda):F]
   =[\mathbb Q(\lambda):F\cap\mathbb Q(\lambda)]
                         \ge\ell.
\end{equation}
Here $C_s$ is a field, and we put $u=\lambda$.

In both cases, choose $\ell$ also larger than
$b$, $\kappa^2$, and $\deg(\bar f\bar c)$.
There are arbitrarily large primes avoiding the finitely
many arithmetic exclusions above.
The minimal polynomial of $\lambda$ over $L$ has degree
at least $\ell$, so no nonzero polynomial of degree
$\deg(\bar f\bar c)<\ell$ over $L$ vanishes at $\lambda$
or at any conjugate in its orbit.
All the $\ell$ residue parameters are therefore allowed.
The action of $\sigma$ on the family satisfies
\begin{equation}\label{eq:generic-41}
\sigma^i V_u\simeq V_{\sigma^i u},
                       \qquad \sigma^\ell V_u\simeq V_u.
\end{equation}
Since $\ell$ is prime, the orbit of the finite module $V_u$
has length $1$ or $\ell$.
Length $1$ would give $\ell>b$ distinct allowed residue
parameters in one isomorphism class.
Thus its orbit has exactly length $\ell$.

Take the finite union of the indecomposable isomorphism
classes occurring in
$V_u,\sigma V_u,\ldots,\sigma^{\ell-1}V_u$.
It is permuted by $\sigma$.
Some constituent has orbit length divisible by $\ell$.
Indeed, otherwise the least common multiple $N$ of all
constituent orbit lengths would be prime to $\ell$.
The functor $\sigma^N$ would fix every constituent class,
including its multiplicity in $V_u$, so finite
Krull--Schmidt would give $\sigma^N V_u\simeq V_u$,
contrary to the period $\ell$.

Finally, the ordinary quiver is locally finite.
Since every component has a $\sigma$-fixed chosen vertex, every
finite graph-distance ball about such a vertex is a finite
$\sigma$-invariant set.  Thus every vertex has a finite
$\sigma$-orbit.
Along each edge, Lemma~\ref{lem:ordinary-edge-bound} makes
the $\ell$-adic valuation of that orbit length constant.
It is zero at the chosen vertex, whereas it is positive at the
constituent just found.  A path between them is impossible.
This contradicts the choice of one vertex in every component.
\end{proof}

\begin{theorem}\label{thm:generic-components}
Let $A$ be finite over a commutative artinian local ring
$O$ with separably closed residue field.
If $A$ has a generic module, then its ordinary
Auslander--Reiten quiver has infinitely many connected
components.
\end{theorem}

\begin{proof}
Choose the coefficient subring $C\subseteq O$ of
Lemma~\ref{lem:cohen-coefficients}.
It has the same separably closed residue field, and $A$
is finite over it.
Lemmas~\ref{lem:generic-rational-family} and
\ref{lem:whole-hom-specialization} give a rational family
and a uniform bound on the number of residue parameters in each
fibre isomorphism class.
Apply Lemma~\ref{lem:finite-cohen-capture} to all of the
finite algebra, family, and Hom data described after that
lemma, with target $C$.
It gives a coefficient subring $C_0\subseteq C$ of
finitely generated residue field, an algebra $A_0$,
and the captured family.
Embed $C_s=C_0^{\mathrm{sh}}$ into $C$ as above and put
$A_s=C_s\otimes_{C_0}A_0$.
The full Hom calculation and the residue-parameter bound
hold over $C_s$.
Lemma~\ref{lem:arithmetic-family-components} therefore
gives infinitely many components of $\Gamma_{A_s}$.
The coefficient extension $C_s\subseteq C$ has the same
characteristic and is nonzero free, and
$C\otimes_{C_s}A_s\simeq A$.
Proposition~\ref{prop:cohen-components} transfers these
infinitely many components to $\Gamma_A$.
\end{proof}

\subsection{Ordinary lengths in the absence of generic modules}

\begin{lemma}\label{lem:cb-length}
Let $O$ be a commutative artinian local ring and let $A$ be a finite
central $O$-algebra. If $A$ has no generic module, then for every
integer $d\ge0$ there are only finitely many isomorphism classes of
indecomposable $A$-modules $M$ with $\ell_O(M)\le d$.
\end{lemma}

\begin{proof}
Crawley-Boevey's theorem
\cite[\S9.6, conditions (2) and (4), pp.~180--181]{CrawleyBoevey1992}
identifies existence of a generic module with existence of infinitely
many finite indecomposable modules of one fixed endolength.
The central action of $O$ is contained in $\End_A(M)$, so every
chain of submodules for the latter action is a chain of $O$-submodules.
Consequently
\[
                 \operatorname{endol}_A(M)\leq\ell_O(M).
\]
If infinitely many indecomposable classes had $\ell_O(M)\leq d$,
one of the integers $1,\ldots,d$ would occur as their endolength
infinitely often. The quoted theorem would give a generic module,
contrary to the hypothesis.
\end{proof}

\section{Constant and twisted connections}\label{sec:connections}

\subsection{Projective connections and the local finiteness condition}

Let $K$ be a field, $R$ a finite-dimensional $K$-algebra, $M$ a
finite $K$-central $R$--$R$-bimodule, and $d:R\to M$ a
$K$-linear derivation. A right $d$-connection is a finite projective
right $R$-module $P$ with a $K$-linear map
\[
 \nabla:P\longrightarrow P\otimes_R M,
 \qquad \nabla(pr)=\nabla(p)r+p\otimes d(r).
\]
Its morphisms are all $R$-linear maps $F:P\to P'$ for which
$\nabla'F=(F\otimes1)\nabla$. Write $\Conn(R,M,d)$ for this
category. On a free column module write $\nabla=d^{(n)}-T$, with
$T\in\Mat_n(M)$, where $d^{(n)}$ acts entrywise. The condition on
$F\in\Mat_{m\times n}(R)$ is
\begin{equation}\label{conn:horizontal}
 d(F)+FT-T'F=0.
\end{equation}
We say that this category satisfies $\NF$ if each fixed underlying
projective module supports only finitely many isomorphism classes of
connections. Thus $\NF$ is a condition on objects and their full
horizontal isomorphisms.

Every projective admits a connection: on $P=eR^n$ use
$p\mapsto e\,d^{(n)}(p)$. Differences of connections are
$R$-linear maps to $P\otimes_RM$. Giving a projective complement
any connection makes $P$ a horizontal summand of a free
connection. Conversely a horizontal idempotent splits its
connection. These facts identify $\Conn(R,M,d)$ with the
idempotent completion of its free matrix category.

For a complete orthogonal set of idempotents $e_1,\ldots,e_s$ in
$R$, put
\[
 a=\sum_jd(e_j)e_j,\qquad d'(r)=d(r)+ra-ar.
\]
Differentiating $e_ie_j=0$ and $e_i^2=e_i$ gives
$ae_i-e_ia=d(e_i)$; hence $d'(e_i)=0$. The change
\begin{equation}\label{conn:origin}
 (d,T)\longmapsto(d',T-aI)
\end{equation}
leaves \eqref{conn:horizontal} unchanged. When $d(e_i)=0$, all
connections on $\bigoplus_i(e_iR)^{n_i}$ and all maps between
two such modules are exactly the corresponding corner matrices.

\begin{lemma}[The local necessary condition]\label{conn:local-NF}
Let $K$ be infinite, let $A$ be a finite-dimensional local
$K$-algebra, and suppose that $F=A/J(A)$ is a finite purely
inseparable field extension of $K$. For any finite $K$-central
$A$-bimodule $M$ and derivation $d:A\to M$, finiteness of the
rank-one connections implies
\[
 d(J(A))=M.
\]
\end{lemma}
\begin{proof}
Induct on $\dim_KM$. The case $M=0$ is immediate.
Choose a simple bimodule quotient
$L=M/M_1$. Put $J=J(A)$. The subbimodule $JL$ is either zero or
$L$; the latter contradicts the nilpotence of $J$. Thus
$JL=LJ=0$. The multiplication map $F\otimes_KF\to F$ has
nilpotent kernel: in characteristic $p$, its kernel is generated
by finitely many commuting elements $a\otimes1-1\otimes a$, each
killed by a sufficiently large $p$-power. Its quotient is a field.
Consequently the only simple $F$--$F$-bimodule central over $K$
is the standard $F$, and we identify $L$ with it. In characteristic
zero the assertion is immediate because $F=K$.

For $j\in J$ and $a\in A$, the projected derivation satisfies
\[
 d_L(aj)=a\,d_L(j),\qquad d_L(ja)=d_L(j)a.
\]
Hence $d_L(J)$ is either zero or $L$. If it is zero, $d_L$
descends to a $K$-linear derivation $\eta:F\to F$. Choose
$u\in M$ mapping to $1\in F$ and use the rank-one frames
$T_b=bu$, $b\in K$. An isomorphism $T_b\to T_c$ is a unit $f$
such that
\[
 d(f)+fT_b-T_cf=0,\qquad
 \eta(\bar f)=(c-b)\bar f,\qquad \bar f\ne0.
\]
The fixed finite-dimensional $K$-linear operator $\eta$ has only
finitely many eigenvalues in $K$. Thus each isomorphism class
contains only finitely many labels $b$, contrary to the infinitude
of $K$ and rank-one finiteness. Therefore $d_L(J)=L$.

Set $A_1=\ker d_L$. For any $a\in A$ subtract $j\in J$ with
$d_L(j)=d_L(a)$; thus $A_1\to F$ is onto. Its kernel is the
nilpotent ideal $A_1\cap J$. An element with nonzero residue has
an inverse in $A$, and
$d_L(a^{-1})=-a^{-1}d_L(a)a^{-1}=0$. Hence $A_1$ is local and
\begin{equation}\label{conn:smaller-radical}
 J(A_1)=A_1\cap J.
\end{equation}
For $T\in\Mat_n(M)$, choose
$H\in\Mat_n(J)$ with $d_L(H)=-\bar T$. Then $F_T=1+H$ is a
unit and
\begin{equation}\label{conn:quotient-gauge}
 T_1=(d(F_T)+F_TT)F_T^{-1}\in\Mat_n(M_1),
\end{equation}
because $J$ kills $L$ on both sides. Between two $M_1$-frames,
the projection of \eqref{conn:horizontal} to $L$ says exactly
that each entry of $F$ belongs to $A_1$. The category of these
frames is therefore the full free connection category for
$(A_1,M_1,d|_{A_1})$, with the same free ranks. In particular
its rank-one finiteness is inherited. Induction gives
$d(J(A_1))=M_1$. To lift $m\in M$, first lift its image in $L$
using $J$, and then lift the difference using $J(A_1)\subseteq J$.
This proves $d(J)=M$.
\end{proof}

\begin{lemma}[Matrix absorption]\label{conn:absorption}
For a finite-dimensional algebra $R$, a finite bimodule $M$, and a
derivation $d:R\to M$ satisfying $d(J(R))=M$, every
$T\in\Mat_n(M)$ admits
\begin{equation}\label{conn:absorbing-gauge}
 g\in1+\Mat_n(J(R)),\qquad d(g)=Tg.
\end{equation}
Consequently $\Conn(R,M,d)$ is equivalent to $\proj(\ker d)$.
Here $\proj R$ denotes the category of finite projective right
$R$-modules.
\end{lemma}
\begin{proof}
Induct on $\dim_KM$. The case $M=0$ is immediate.
For a simple quotient $L=M/M_1$, again
$JL=LJ=0$, where $J=J(R)$. Since $d_L(J)=L$, the algebra
$R_1=\ker d_L$ maps onto $R/J$, has
$J(R_1)=R_1\cap J$, and satisfies $d(J(R_1))=M_1$.
The last equality follows by choosing, for $m\in M_1$,
$j\in J$ with $d(j)=m$: then $d_L(j)=0$.
Choose $F=1+H$ as in \eqref{conn:quotient-gauge}; put
$T_1=(d(F)+FT)F^{-1}\in\Mat_n(M_1)$. Induction supplies
$g_1\in1+\Mat_n(J(R_1))$ with $d(g_1)=T_1g_1$. For
$g=F^{-1}g_1$, multiplication in the indicated order gives
\[
 \begin{aligned}
 d(g)&=-F^{-1}d(F)F^{-1}g_1+F^{-1}d(g_1)\\
 &=-F^{-1}d(F)F^{-1}g_1+
   F^{-1}(d(F)+FT)F^{-1}g_1=Tg.
 \end{aligned}
\]
This proves \eqref{conn:absorbing-gauge}. It identifies every free
connection with a zero frame. All rectangular maps between zero
frames are exactly matrices over $\ker d$. Splitting the
horizontal idempotents proves the assertion for all projectives.
\end{proof}

\begin{lemma}[A faithful central target]\label{conn:faithful-target}
Let $A$ be a finite-dimensional local algebra over $K$ whose residue
division ring is commutative. Suppose that a nonzero finite bimodule
$W=\sum_i\omega_iA$ is generated by elements satisfying
$a\omega_i=\omega_i a$ for all $a\in A$, and is faithful on the
left. No derivation $d:A\to W$ satisfies $d(J(A))=W$.
\end{lemma}
\begin{proof}
Suppose otherwise, and choose a counterexample with
$\dim_KA$ minimal. Central generation gives $IW=WI$ for every
two-sided ideal $I$. Suppose that
$0\ne I\subseteq J(A)$ and $d(I)\subseteq IW$. Set
\[
 B=\{a\in A:Ia=0\},\qquad K_1=\{w\in W:Iw=0\}.
\]
The ideal $B$ is nonzero, since $I$ is nilpotent, and proper,
since $I\ne0$; hence $B\subseteq J(A)$. Since
$(IW)B=I(WB)=I(BW)=0$, differentiating $ib=0$ gives
$d(B)\subseteq K_1$. Also $BW+WB\subseteq K_1$. Thus $d$
induces a derivation $A/B\to W/K_1$. If $aW\subseteq K_1$,
then $IaW=0$, so faithfulness gives $Ia=0$, or $a\in B$.
The quotient target is consequently faithful; it is nonzero,
since $W=K_1$ would imply $IW=0$ and then $I=0$.
Its central generators are the images of the $\omega_i$, and
the quotient derivation maps the radical onto it. This is a
smaller counterexample. There is therefore no such nonzero $I$.

Let $Q$ be the commutator ideal of $A$. The residue ring is
commutative, so $Q\subseteq J(A)$. Writing elements of $W$ as
sums $\omega_i a_i$ gives
$d([a,b])=[d(a),b]+[a,d(b)]\in QW$. Applying Leibniz to
$x[a,b]y$ then gives $d(Q)\subseteq QW$. Thus $Q=0$ by the
preceding paragraph. The ring $A$ is commutative and $W$ is
symmetric.

Choose $0\ne w_0$ in the $J(A)$-socle of $W$ and choose
$b_0\in J(A)$ with $d(b_0)=w_0$. If $b_r\ne0$ and
$d(b_r)=w_r$ is a nonzero socle element, then
\[
 d(b_rJ(A))=b_r d(J(A))=b_rW.
\]
Faithfulness makes $b_rW$ nonzero. As a nonzero finite module it
contains a nonzero socle element $w_{r+1}$, which lifts to
$b_{r+1}\in b_rJ(A)$. This constructs nonzero elements in
$b_0J(A)^r$ for all $r$, contradicting radical nilpotence.
\end{proof}

\subsection{Constant central targets and complete stable categories}

Fix fields
\begin{equation}\label{conn:twisted-data}
 k_0\subseteq k\subseteq D,
 \qquad k_0\text{ algebraically closed},\qquad
 [D:k]<\infty,\quad D/k\text{ purely inseparable}.
\end{equation}
For a field extension $K/k_0$ and a $k_0$-space $H_0$, write
$H_K=H_0\otimes_{k_0}K$.
Let $B_0$ be a finite-dimensional $k_0$-algebra, $M_0$ a finite
$k_0$-central bimodule, $\beta:B_0\to M_0$ a $k_0$-linear derivation, and
$\omega_1,\ldots,\omega_t\in M_0$ central bimodule elements.
Given arbitrary $k$-derivations $\delta_i:D\to D$, put
\[
 \theta=\beta_D+\sum_i\omega_i\delta_i,
 \qquad\mathcal C_K=\Conn(B_K,M_K,\beta_K),
 \qquad\mathcal T_D=\Conn(B_D,M_D,\theta).
\]
The coefficient derivations act in a constant basis. Centrality of
$\omega_i$ makes $\theta$ a derivation. The twisted connection
category $\mathcal T_D$ is $k$-linear; its connections are
$k$-linear maps with the displayed Leibniz rule.

We denote scalar extension from $k_0$ or $k$ to $D$ by $G$,
using the connection
\begin{equation}\label{conn:scalar-extension}
 \nabla_G(y\otimes a)=\nabla_Y(y)\otimes a+
       \sum_i(y\otimes\omega_i)\otimes\delta_i(a).
\end{equation}
The Leibniz rule follows by expanding both derivations on
$(yb)\otimes ac$. 

\begin{proposition}[The central-target criterion]\label{conn:central-NF}
Let $R_0$ be a finite-dimensional $k_0$-algebra,
$N_0=\sum_i\Omega_iR_0$ a finite centrally generated bimodule,
and $d:R_0\to N_0$ a $k_0$-linear derivation. If
\[
 \Conn(R_D,N_D,d_D+\sum_i\Omega_i\delta_i)
\]
satisfies $\NF$, then $d(J(R_0))=N_0$.
\end{proposition}
\begin{proof}
Induct on $\dim_{k_0}R_0$. The case $N_0=0$ is immediate.
Write $\theta=d_D+\sum_i\Omega_i\delta_i$.
Let $I=\ann_{R_0}N_0$; the left and right annihilators agree,
because $N_0$ is centrally generated.

First suppose $I=0$. Faithfulness is preserved by extension of
fields. Normalize $d$ on a complete set of primitive idempotents
using \eqref{conn:origin}. These constant idempotents remain
primitive over $D$, since $R_0/J(R_0)$ is split semisimple.
The change of origin also transports the twisted derivation and
does not change projective shapes. For a primitive $e$, the
algebra $eR_De$ is local with residue field $D$. Its target
$eN_De$ is centrally generated and faithful: if $x\in eR_De$
kills it, then $x\Omega_i=x(e\Omega_i e)=0$ for all $i$, hence
$xN_D=0$ and $x=0$. The target is nonzero by the same argument.
All rank-one connections on this corner are connections on the
fixed original projective $eR_D$, and their full corner maps
are the original horizontal maps. Lemma~\ref{conn:local-NF},
applied over $k$, makes the corner derivation surjective
on its radical. Lemma~\ref{conn:faithful-target} excludes this.
The case $I=0$ is impossible.

Suppose next that $0\ne I\subseteq J(R_0)$. Differentiating
$ri$ and $ir$ shows that $d(I)$ is a subbimodule. The quotient
data are
\begin{equation}\label{conn:annihilator-data}
 \bar R_0=R_0/I,\qquad \bar N_0=N_0/d(I).
\end{equation}
Let $\bar d$ be the derivation induced by $d$.
For $h\in I_D$, coefficient derivations preserve $I_D$ and
$\Omega_iI_D=0$; therefore
\[
 \theta(h)=d_D(h),\qquad hT=T'h=0.
\]
Any lift $F$ of a quotient horizontal rectangle has error in
$d(I)_D$. Choose an $I_D$-valued rectangle $h$ whose derivative
is the negative error. Then $F+h$ is horizontal. The kernel
consists of $I_D$-valued horizontal maps, and a fixed power of
this ideal is zero at all rectangular multiplicities.

For a fixed quotient projective $\bar P$, choose one projective
lift $P$. Every connection on $\bar P$ lifts to this same $P$:
choose one connection on $P$ and lift its difference from the
prescribed quotient connection through the surjection of target
bimodules, using projectivity. The rectangle correction also
works in projective corners, since
\[
 d(e'he)=e'd(h)e\qquad(h\in I_D);
\]
the two other Leibniz terms contain $IN_0=N_0I=0$.
Thus each fixed quotient shape is the image of one fixed lift
shape and inherits $\NF$. Induction yields
$\bar d(J(R_0)/I)=N_0/d(I)$. As $d(I)\subseteq d(J(R_0))$,
we obtain $d(J(R_0))=N_0$.

Finally suppose $I\not\subseteq J(R_0)$. An ideal of an Artinian
ring not contained in its radical contains a nonzero idempotent;
choose $e\in I$ and set $f=1-e$. Since $eN_0=N_0e=0$,
$d(e)=d(e)e+ed(e)=0$, and
\[
 N_0=fN_0f,\qquad d(frf)=fd(r)f.
\]
Every projective $fR_0f$-module $Q$ maps to the projective
$R_0$-module $Q\otimes_{fR_0f}fR_0$. Its connection targets
and all horizontal maps are precisely the corresponding corners.
The underlying image module is fixed when $Q$ is fixed, so $\NF$
passes to this corner. Induction on its smaller dimension gives
\[
 N_0=d(J(fR_0f))=d(fJ(R_0)f)\subseteq d(J(R_0)).
\]
These three cases prove the assertion.
\end{proof}

\begin{lemma}[A full stable central category]\label{conn:stable}
Assume that $\mathcal T_D$ satisfies $\NF$. For every finite
constant object $C=(P,\nabla_C)\in\mathcal C_{k_0}$ there are
a finite-dimensional $k_0$-algebra $R$, a centrally generated
$R$-bimodule $N=\sum_i\Omega_iR$, and a derivation
$d_C:R\to N$ such that
\[
 \ker d_C=\End_{\mathcal C_{k_0}}(C),\qquad d_C(J(R))=N.
\]
The induced twisted connection category embeds fully into
$\mathcal T_D$ on all projectives and all rectangular maps,
and satisfies $\NF$.
\end{lemma}
\begin{proof}
Start with the complete underlying endomorphism algebra and
target bimodule
\[
 A=\End_{B_0}(P),\qquad
 W=\Hom_{B_0}(P,P\otimes_{B_0}M_0),\qquad
 d_C(F)=\nabla_CF-(F\otimes1)\nabla_C.
\]
Here $W$ has its usual composition actions of $A$; Leibniz for
$\nabla_C$ shows that $d_C(F)$ is $B_0$-linear and that $d_C$
is a derivation. Its kernel is the full constant endomorphism
ring $S_0$. Define
$\Omega_i(p)=p\otimes\omega_i$. Centrality gives the naturality
identity
\[
 (F\otimes1)\Omega_i=\Omega_iF\qquad(F\in A).
\]

Define decreasing finite-dimensional algebras by
\begin{equation}\label{conn:stable-sequence}
 R^{(0)}=A,\qquad N^{(a)}=\sum_i\Omega_iR^{(a)},\qquad
 R^{(a+1)}=\{r\in R^{(a)}:d_C(r)\in N^{(a)}\}.
\end{equation}
Leibniz and naturality show that every $R^{(a+1)}$ is a unital
subalgebra containing $S_0$, and that $N^{(a)}$ is a centrally
generated $R^{(a)}$-bimodule. Let $R$ be the stable term and
$N=\sum_i\Omega_iR$. Then $d_C(R)\subseteq N$ and
$\ker(d_C|_R)=S_0$.

Send a free stable frame $T$ to the frame on $GC^n$ obtained by
subtracting $T$ from its connection. For any original horizontal
rectangle between two such objects, the full equation is
\begin{equation}\label{conn:stable-rectangles}
 d_C(F)+\sum_i\Omega_i\delta_i(F)+FT-T'F=0.
\end{equation}
Initially its entries lie in $A_D$. If they lie in $R^{(a)}_D$,
coefficient derivations preserve this constant space and all the
last three terms lie in $N^{(a)}_D$. Hence
$d_C(F)\in N^{(a)}_D$. Preimages of subspaces under a finite
linear map commute with field extension, so every entry lies in
$R^{(a+1)}_D$. Iteration proves that all original rectangular
maps are exactly the horizontal maps of the stable data.

For projectives this embedding has a direct tensor description.
The module $P_D$ is an $R_D$--$B_D$-bimodule. Send a projective
$Q$ to $Q\otimes_{R_D}P_D$; combine its connection with the
connection of $GC$ and evaluate each element of
$N_D\subseteq\Hom_{B_D}(P_D,P_D\otimes M_D)$ on $P_D$.
The balancing equality is precisely
\[
 \nabla_{GC}(rp)=(r\otimes1)\nabla_{GC}(p)
       +\bigl(d_C+\sum_i\Omega_i\delta_i\bigr)(r)(p).
\]
Adding a projective complement with a connection realizes every
such object as a horizontal summand of a free stable connection.
The fullness just proved for free rectangles restricts to the
horizontal idempotent corners, so it proves fullness for
all projectives. For fixed $Q$, the underlying image
$Q\otimes_{R_D}P_D$ is fixed, independently of its connection.
Full faithfulness therefore transfers $\NF$. The
central-target criterion gives $d_C(J(R))=N$.
\end{proof}

\begin{proposition}[Twisted endomorphism rings]
\label{conn:reflection}\label{conn:generator-algebra}
Assume $\mathcal T_D$ satisfies $\NF$, and choose any finite
$C\in\mathcal C_{k_0}$. Put
\[
 S_0=\End_{\mathcal C_{k_0}}(C),\qquad
 S=S_0\otimes_{k_0}k,\qquad
 E=\End_{\mathcal T_D}(GC),\qquad n=[D:k].
\]
The scalar-extension functor identifies $S$ with a subalgebra of $E$.
There is a right $S$-module isomorphism $E_S\cong S^n$, and
the quotient map induces
\begin{equation}\label{conn:entire-radical}
 J(E)=EJ(S),\qquad
 E/J(E)\cong(S_0/J(S_0))\otimes_{k_0}D.
\end{equation}
In particular scalar extension preserves each constant
indecomposable, reflects their isomorphism classes, and gives
each of them residue field exactly $D$.
\end{proposition}
\begin{proof}
Use the stable $(R,N,d_C)$ of Lemma~\ref{conn:stable}, and put
$J=J(R)$. Since $d_C(J)=N$, subtracting an element of $J$
with the same derivative as $r\in R$ gives
\begin{equation}\label{conn:constant-stable-radical}
 S_0\twoheadrightarrow R/J,
 \qquad J(S_0)=S_0\cap J,
 \qquad S_0/J(S_0)\cong R/J.
\end{equation}
The kernel is nilpotent and the quotient is semisimple, proving
the radical equality. These finite $k_0$-algebras have split
semisimple quotients, so their radicals commute with every field
extension occurring here.

Choose a $k$-basis of $D$ and let $\Xi_i$ be the matrix of
$\delta_i$. The full rectangular assertion in
Lemma~\ref{conn:stable} identifies the entire endomorphism ring as
\[
 E=\ker\bigl(d_C+\sum_i\Omega_i\delta_i:R_D\to N_D\bigr).
\]
Identify $R_D$ with coefficient columns $R_k^n$ and put
$U=\sum_i\Omega_i\Xi_i\in\Mat_n(N_k)$.
Lemma~\ref{conn:absorption} gives
\begin{equation}\label{conn:coefficient-gauge}
 g\in1+\Mat_n(J_k),\qquad d_C(g)=-Ug.
\end{equation}
For every coefficient column $x$,
\[
 (d_C^{(n)}+U)(gx)
 =d_C(g)x+g\,d_C^{(n)}(x)+Ugx
 =g\,d_C^{(n)}(x).
\]
Hence $T_g:x\mapsto gx$ is a bijection $S^n\to E$. Right
multiplication by $s\in S$ is coefficientwise, whence
\begin{equation}\label{conn:right-s-gauge}
 T_g(xs)=T_g(x)s.
\end{equation}
Both $g$ and $g^{-1}$ preserve $J_k^n$ and induce the
identity modulo it. By \eqref{conn:constant-stable-radical},
the map $E\to(R/J)_D$ is onto, with kernel
\[
 E\cap J_D=T_g(J(S)^n)=EJ(S).
\]
This kernel is nilpotent, being contained in $J_D$, and its
quotient is a split semisimple $D$-algebra. It is therefore
$J(E)$, proving \eqref{conn:entire-radical}.

If $C=C_1\oplus\cdots\oplus C_r$ is a sum of pairwise
nonisomorphic indecomposables, its constant semisimple quotient
is $k_0^r$. The quotient just constructed is $D^r$, and the
original summand projections map to its coordinate idempotents.
Each extended summand has local endomorphism ring with residue
$D$, and different summands cannot become isomorphic: an
isomorphism would make their idempotents equivalent in $D^r$.
Apply this argument to each singleton and each pair to obtain
the assertion for an arbitrary collection of constant objects.
\end{proof}

\subsection{The first family for a constant raw-map category}

\begin{lemma}\label{conn:ordinary-dichotomy}\label{conn:raw-first-family}
Let $k_0$ be algebraically closed, let $\mathcal P$ be an
idempotent-complete additive $k_0$-category with an additive
generator and finite-dimensional morphism spaces, and let
$F:\mathcal P\to\modu k_0$ be additive and $k_0$-linear.
Consider all maps $u:U\to F(P)$, with $P\in\mathcal P$ and $U$ a
finite-dimensional $k_0$-space, and all pairs
$(s:U\to U',f:P\to P')$ satisfying $F(f)u=u's$.
If this raw-map category has infinitely many indecomposables,
then some fixed source dimension and fixed isomorphism class of the
lower object $P$ support infinitely many of them.
\end{lemma}
\begin{proof}
Choose a basic generator $G$ of $\mathcal P$ and put
$A=\End_{\mathcal P}(G)^{\op}$, $N=F(G)$, with the right
$A$-action induced by $F$. The functor
$\Hom_{\mathcal P}(G,-)$ identifies $\mathcal P$ with finite left
projective $A$-modules, and evaluation gives the natural isomorphism
$F(P)\cong N\otimes_AP$. It is an isomorphism for $P=G$,
then for finite sums and their idempotent summands, and it
intertwines every lower map. Define the finite-dimensional basic algebra
\[
 B=\begin{pmatrix}A&0\\N&k_0\end{pmatrix}.
\]
A left $B$-module is a triple $(P,V,\varphi)$ with
$\varphi:N\otimes_AP\to V$. Its projectives include
\[
 Q(P)=(P,N\otimes_AP,1),\qquad S=(0,k_0,0).
\]
A map $(f,h)$ between triples satisfies
$h\varphi=\varphi'(1_N\otimes f)$. Applying this equation to
the four source--target choices gives the complete Hom spaces
\[
 \begin{aligned}
 \Hom_B(Q(P),Q(P'))&=\Hom_A(P,P'),\\
 \Hom_B(S\otimes U,Q(P))&=\Hom_{k_0}(U,N\otimes_AP),\\
 \Hom_B(S\otimes U,S\otimes U')&=\Hom_{k_0}(U,U'),\\
 \Hom_B(Q(P),S\otimes U')&=0.
 \end{aligned}
\]
In the first equality $h=1_N\otimes f$ is forced; in the
second the top map is zero and the bottom map is arbitrary;
in the third only the bottom map remains; in the fourth the
condition is $h1=0$. Moreover
\[
 J(B)=\begin{pmatrix}J(A)&0\\N&0\end{pmatrix}.
\]
Thus every map $S\otimes U\to Q(P)$ is a radical morphism
between projectives, and all its ordinary commuting squares
are exactly the original raw-map morphisms.

We use the full Drozd equivalence between the module category
of the Drozd ditalgebra of a finite-dimensional basic algebra
and its category of radical arrows between projectives
\cite[Section~5, proof of Lemma~5.3]{BPS2011}.
Keep the source copy of $S$ and the target copies of all
$Q(P_i)$, where the $P_i$ are the primitive $A$-projectives,
and delete the other vertices in one idempotent deletion.
Explicitly, if $e_s$ is the new source idempotent and $e_1,\ldots,e_r$
are the old target idempotents, retain
\[
 e=e_s^{(1)}+\sum_{i=1}^r e_i^{(2)},
\]
where the first copy records the domain of a radical arrow and the
second copy records its codomain.
The retained full category is precisely the raw-map category
above. This is one of the constructible ditalgebras of
\cite[Definition~4.1]{CDP2014}; the base field is algebraically
closed and hence satisfies its perfect-field hypothesis.
Corollary~4.2 of that paper says that infinite representation
type implies strong unboundedness of central endolength.

For a retained finite-dimensional indecomposable $Z$, its
ordinary endomorphism algebra is local and its residue field
is $k_0$. Every simple module over that endomorphism algebra
therefore has $k_0$-dimension one. Its action on the retained
vertex space $eZ$, through the degree-zero
part of a morphism, has length equal to its total dimension. The central factor
in the definition of central endolength is one, since the
residue division algebra is $k_0$. Consequently
\[
 c\text{-}\operatorname{endol}(Z)
   =\dim_{k_0}U+\sum_i m_i,
 \qquad P=\bigoplus_iP_i^{m_i}.
\]
The published conclusion supplies infinitely many
indecomposables at some common value of this integer. There
are finitely many tuples of nonnegative integers with that
sum, so one exact raw shape contains infinitely many.
The retained vertices include pure sources, pure targets, and
all zero values of $F$. An idempotent square splits its source
and its target and is still supported on these vertices;
therefore the argument includes every projective summand.
\end{proof}

\subsection{Restriction and additive generators}

\begin{lemma}\label{conn:generator-base-change}
If $\mathcal C_{k_0}=\add C_0$ for a finite object $C_0$, then
$\mathcal C_k=\add C_k$, where
$C_k=C_0\otimes_{k_0}k$.
\end{lemma}
\begin{proof}
For each fixed constant projective shape, connection matrices
form an affine space and the underlying projective
automorphisms form the open unit group of a finite-dimensional
endomorphism algebra. Because $C_0$ has finitely many
indecomposable summands and every nonzero summand consumes a
positive total projective multiplicity, only finitely many
direct sums of those summands have the specified shape.
Their orbits are constructible and cover all $k_0$-points of
the affine space. A nonempty constructible complement over
the algebraically closed field $k_0$ would have a $k_0$-point.
Thus the complement is empty, and these orbits cover after
extension to any algebraically closed overfield.

Take $Y\in\mathcal C_k$ and an algebraic closure
$\Omega$ of $k$. Every underlying projective shape over
$k$ comes from $k_0$, because the semisimple quotient of
$B_0$ is split. The preceding paragraph gives
$Y_\Omega\in\add(C_k)_\Omega$. Horizontal Hom spaces
are kernels of finite linear maps and commute with field
extension. Consider the composition map
\[
 \Hom_{\mathcal C_k}(C_k,Y)\otimes_k\Hom_{\mathcal C_k}(Y,C_k)
       \longrightarrow\End_{\mathcal C_k}(Y),\qquad
       h\otimes g\longmapsto hg.
\]
After extension to $\Omega$, its image contains $1_Y$.
Faithful flatness therefore puts $1_Y$ in its original image.
Writing $1_Y=\sum_jh_jg_j$ gives a split inclusion of $Y$
into a finite sum of $C_k$, as required.
\end{proof}

Restriction of scalars defines
$\Psi:\mathcal T_D\to\mathcal C_k$: the underlying
$B_k$-module is projective, since $B_D$ is finite free
over $B_k$, and the targets identify by
\[
 \operatorname{Res}(P\otimes_{B_D}M_D)
  \longrightarrow\operatorname{Res}(P)\otimes_{B_k}M_k,
 \qquad p\otimes(m\otimes a)\longmapsto pa\otimes m.
\]
The restriction of $\theta$ to $B_k$ is $\beta_k$.

\begin{lemma}[The full restriction adjunction]\label{conn:adjunction}
The functors above satisfy $G\dashv\Psi$, with natural
bijections on the complete horizontal Hom spaces
\begin{equation}\label{conn:full-adjunction}
 \Hom_{\mathcal T_D}(GY,X)
     \cong\Hom_{\mathcal C_k}(Y,\Psi X).
\end{equation}
Moreover $\Psi$ reflects isomorphisms. If $L_a$ denotes regular
multiplication by $a\in D$ in a $k$-basis and $\Xi_i$
is the matrix of $\delta_i$, extend this notation coefficientwise
to $B_D$- and $M_D$-valued matrices in constant bases; $\beta$ acts
entrywise. The restriction frame is
\begin{equation}\label{conn:psi-sign}
 \Psi(T)=L_T-\sum_i\omega_i\Xi_i.
\end{equation}
\end{lemma}
\begin{proof}
For a $B_k$-linear $h:Y\to\Psi X$, its unique
$B_D$-linear extension is $h_D(y\otimes a)=h(y)a$.
Applying the Leibniz rule for $\nabla_X$ to $h(y)a$ and using
\eqref{conn:scalar-extension} shows that $h_D$ is horizontal
if and only if $h$ is horizontal. This proves the natural
bijections, for arbitrary projective sources and targets.

In coefficient matrices the elementary identity
\begin{equation}\label{conn:coefficient-commutator}
 [\Xi_i,L_a]=L_{\delta_i(a)}
\end{equation}
is the Leibniz rule on an arbitrary element of $D$.
The underlying restricted connection is
$\beta+\sum_i\omega_i\Xi_i-L_T$, which proves
\eqref{conn:psi-sign}. For every rectangular $F$, expansion in
the displayed order gives
\[
 \begin{aligned}
 &\beta(L_F)+L_F\Psi(T)-\Psi(T')L_F\\
 &\quad=L_{\beta(F)+FT-T'F}
       +\sum_i\omega_i(\Xi_iL_F-L_F\Xi_i)\\
 &\quad=L_{\theta(F)+FT-T'F}.
 \end{aligned}
\]
Thus the formula verifies the full horizontal equation, with
the same sign as the intrinsic adjunction. If $\Psi F$ is an
isomorphism, its underlying inverse is automatically
$D$-linear because $F$ is. Differentiating $F^{-1}F=1$ in
the horizontal equation shows that this inverse is horizontal.
Hence $\Psi$ reflects isomorphisms.
\end{proof}

\begin{lemma}[Relative projectivity]\label{conn:relative-projectivity}
Let $S\subseteq E$ be finite-dimensional algebras with
$J(E)=EJ(S)$. A finite right $E$-module which is projective
over $S$ is projective over $E$.
\end{lemma}
\begin{proof}
Take a finite projective cover $P\twoheadrightarrow V$ over
$E$, with kernel $K\subseteq PJ(E)=PJ(S)$. The surjection
splits over $S$ because $V_S$ is projective. For an $S$-linear
retraction $\rho:P\to K$ one has
\[
 K=\rho(K)\subseteq\rho(PJ(S))=KJ(S).
\]
The reverse inclusion is automatic. Iteration and nilpotence
give $K=0$, proving that $V$ is projective over $E$.
\end{proof}

\begin{theorem}[Return from constants]\label{thm:twisted-connections}
For the data \eqref{conn:twisted-data}, assume that
$\mathcal T_D$ satisfies $\NF$. Suppose, in addition, that
if $\mathcal C_{k_0}$ has infinitely many indecomposables,
then some one underlying projective shape contains infinitely
many of them. This additional property holds in particular
when $\mathcal C_{k_0}$ is equivalent to a category in
Lemma~\ref{conn:raw-first-family} by an equivalence preserving
the specified shapes.
Then $\mathcal C_{k_0}$ has a finite basic generator $C_0$. Put
$C_k=C_0\otimes_{k_0}k$. We have
\begin{equation}\label{conn:complete-generator}
 \mathcal C_k=\add C_k,
 \qquad\mathcal T_D=\add(GC_k).
\end{equation}
The extended indecomposable summands of $C_0$ are pairwise
nonisomorphic and are all the indecomposables of
$\mathcal T_D$. Each has ordinary endomorphism residue field
$D$, with its given central $k$-structure.
\end{theorem}
\begin{proof}
If $\mathcal C_{k_0}$ were infinite, the additional property
would give infinitely many nonisomorphic indecomposables of a
single projective shape. Proposition~\ref{conn:reflection},
applied separately to singletons and pairs, extends them to
distinct indecomposables of the same $B_D$-projective shape.
This contradicts $\NF$. Choose its finite basic generator
$C_0$. Lemma~\ref{conn:generator-base-change} proves the
first equality in \eqref{conn:complete-generator}.

Put $A=GC_k$, $S=\End_{\mathcal C_k}(C_k)$, and
$E=\End_{\mathcal T_D}(A)$. For $X\in\mathcal T_D$, let
$V=\Hom_{\mathcal T_D}(A,X)$, a right $E$-module by precomposition.
The full adjunction identifies its restriction to $S$ with
\[
 V_S\cong\Hom_{\mathcal C_k}(C_k,\Psi X).
\]
The right side is projective, since
$\Psi X\in\add C_k$. Proposition~\ref{conn:reflection}
gives $J(E)=EJ(S)$, so Lemma~\ref{conn:relative-projectivity}
makes $V_E$ projective.

Choose an idempotent representing $V$ as a summand of $E^m$.
It is a horizontal idempotent on $A^m$ and splits
to an object $Q\in\add A$ with
$\Hom_{\mathcal T_D}(A,Q)\cong V$. Evaluating this module isomorphism on
the standard maps into $A^m$, then restricting to its
idempotent summand, constructs $q:Q\to X$ such
that $\Hom_{\mathcal T_D}(A,q)$ is the prescribed isomorphism. The
adjunction makes $\Hom_{\mathcal C_k}(C_k,\Psi q)$ an isomorphism.
Both objects of $\Psi q$ lie in $\add C_k$, where the
representable functor is fully faithful; hence $\Psi q$ is
invertible. Conservativity of $\Psi$ makes $q$ invertible.
This proves the second equality of
\eqref{conn:complete-generator} for every twisted object.
Finally Proposition~\ref{conn:reflection} gives the asserted
indecomposability, distinctness, and residue fields.
\end{proof}

\section{Subspaces and matched residue fields}\label{sec:subspaces}

Throughout this section, $O$ is a commutative Artin local ring with
separably closed residue field $k$, and $D/k$ is a finite purely
inseparable field extension. Write $d=[D:k]$.
A finite $O$-linear coefficient category
means an idempotent-complete additive category $\mathcal C$ with an
additive generator and with all morphism modules of finite $O$-length.
Choose representatives $X_1,\ldots,X_s$ of its indecomposable objects.
Let
\[
 V:\mathcal C\longrightarrow\modu D
\]
be an additive $O$-linear functor, where the values are finite right
$D$-spaces and the central $O$-action on them factors through $k$.

\begin{definition}\label{def:match:categories}
The subspace category $\mathcal S(\mathcal C,V)$ has objects $(X,L)$,
where $X\in\mathcal C$ and $L\subseteq V(X)$ is a right $D$-subspace.  Its
morphisms $(X,L)\to(X',L')$ are all $f\in\Hom_{\mathcal C}(X,X')$ such
that $V(f)L\subseteq L'$; composition is composition in $\mathcal C$.
The raw-frame category $\mathcal F(\mathcal C,V)$ has objects
\[
 (U,u,X),\qquad u:U\longrightarrow V(X),
\]
with $U$ a finite right $D$-space and $u$ any $D$-linear map.  A morphism
$(U,u,X)\to(U',u',X')$ is a pair $(s,f)$ satisfying
\begin{equation}\label{eq:match:frame-square}
 V(f)u=u's,
 \qquad s\in\Hom_D(U,U'),\quad f\in\Hom_{\mathcal C}(X,X').
\end{equation}
Its composition is $(s',f')(s,f)=(s's,f'f)$.
The shape of a frame is $(c;n_1,\ldots,n_s)$, where
$c=\dim_DU$ and $X\cong\bigoplus_iX_i^{n_i}$.  For a subspace use
$c=\dim_DL$.  Finiteness at a fixed shape always concerns isomorphisms
over the given fields.
\end{definition}

The monic frames form a category equivalent to
$\mathcal S(\mathcal C,V)$: a morphism on their sources is uniquely
determined by its lower map.  For an arbitrary frame, a $D$-linear
complement to $\ker u$ gives an actual decomposition
\begin{equation}\label{eq:match:source-splitting}
 (U,u,X)\cong(\ker u,0,0)\oplus(U/\ker u,\overline u,X).
\end{equation}
The displayed isomorphism uses the chosen complement. Thus
the only additional indecomposable in the raw-frame convention is
$(D,0,0)$, whose endomorphism ring is $D$.  Both categories are
idempotent complete: an idempotent pair splits $U$ and $X$, and
\eqref{eq:match:frame-square} makes $u$ respect the two splittings.

\begin{theorem}[The subspace theorem]\label{thm:subspaces}
Let $\mathcal C,V,D$ be as above. Suppose that, for every tuple
$(c;n_1,\ldots,n_s)$ of nonnegative integers, the
raw-frame category $\mathcal F(\mathcal C,V)$ has only finitely
many isomorphism classes of that shape. Then both
$\mathcal F(\mathcal C,V)$ and $\mathcal S(\mathcal C,V)$ have
only finitely many indecomposable isomorphism classes.
\end{theorem}

We call the hypothesis of this theorem $\NF$. Its proof is
completed in Section~\ref{sec:mixed}. This section proves the
capacity bounds and the case of matched residue fields.

\begin{lemma}\label{lem:match:fixed-shape}
The condition $\NF$ is equivalent to finiteness of the subspace
isomorphism classes for every fixed lower object and subspace
dimension.
\end{lemma}
\begin{proof}
The monic full subcategory is equivalent to the subspace category.
For a raw frame of source dimension $c$, the decomposition
\eqref{eq:match:source-splitting} has kernel dimension between
zero and $c$, and its remaining subspace has dimension
$c-\dim_D\ker u$. At a fixed lower multiplicity vector there
are finitely many such dimensions. The pure source is a direct
sum of copies of $(D,0,0)$. Thus finiteness in the monic category
implies finiteness of all raw isomorphism classes of the specified
shape, and the reverse implication follows by restriction.
\end{proof}

\subsection{Action quotients and capacity}

Call $X_i$ live if $V(X_i)\ne0$.  If $Z$ is a direct sum of the other
coefficient objects, then every frame with target $X\oplus Z$ has the
actual direct summand $(0,0,Z)$.  There are only finitely many such
indecomposable pure targets; their endomorphism rings and residue
fields remain their original ones.  We may therefore first work on
the full additive subcategory of live coefficient objects.

For its basic generator $G$, let
\[
 E=\End_{\mathcal C}(G),\qquad
 I=\ker\bigl(E\longrightarrow\End_DV(G)\bigr),\qquad
 \Gamma=E/I.
\]
The image $\Gamma$ is a finite-dimensional $k$-algebra, even
when $O$ has no coefficient-field section.  Indeed the central
maximal ideal of $O$ acts by zero on the fibre.  In a live primitive
corner, an element of $I$ cannot be a unit.  Its diagonal component
therefore belongs to the local radical; all components between
different indecomposable types already belong to $J(E)$.  Hence
$I\subseteq J(E)$, and $I^q=0$ for a fixed $q$.

Replace each lower Hom by its complete image on the fibre.  The
functor on raw frames is full: an arbitrary lift of an effective
lower map still satisfies \eqref{eq:match:frame-square}.  On each
endomorphism ring its kernel $\mathcal I(U,u,X)$ consists precisely
of the pairs $(0,f)$ with entries of $f$ in $I$.  The same exponent $q$ kills this
kernel at every multiplicity, since each entry of a $q$-fold matrix
product is a sum of $q$-fold products in $I$.  The full ordinary endomorphism maps are surjective, with
\begin{equation}\label{eq:match:nilpotent-comparison}
 \End_{\rm eff}(U,u,X)
   \cong\End_{\rm original}(U,u,X)/\mathcal I(U,u,X),
 \qquad \mathcal I(U,u,X)^q=0.
\end{equation}
Units lift, so the functor reflects isomorphisms and
indecomposability, and preserves primitive residue division rings.
The effective additive category includes all idempotent summands:
idempotents lift through the same nilpotent ideal.

Assume $\NF$ for the rest of this section. The action quotient
preserves this condition at each original shape.

For the matrix groups used below, the orbit-dimension argument
takes the following form.  Suppose all $k$-points of an affine cell of dimension
$N$ define objects of one shape, and actual isomorphism implies an
orbit relation under a group of dimension $g$.  Suppose also that
the common scalar $k^\times$ acts trivially on the parameters.
Then fixed-shape finiteness forces $N<g$.  To see the one-dimensional
loss without a smoothness assumption, cover the group by the finitely
many open sets where one chosen $k$-coordinate is nonzero, and
multiply the entire group tuple by its reciprocal.  This leaves its
action unchanged and sets that coordinate to one.  Each orbit is
therefore contained in a finite union of rational images of dimension
at most $g-1$.  Finitely many such orbit closures cannot contain all
points of an affine $N$-cell when $N\geq g$, since $k$ is
infinite. This is the conclusion of
Lemma~\ref{lem:orbit-dimension}.

\begin{lemma}[Layer and repeated-grade capacity]\label{lem:match:capacity}
Let $X$ be a live indecomposable coefficient object, put
$W=V(X)$ and
$R=\im(\End_{\mathcal C}(X)\to\End_DW)$,
and let $L=R/J(R)$. Embed $L,D$ in a common algebraic
closure of $k$. Put
\[
 F=LD,\qquad l=[L:k],\quad
 f=[F:k],\qquad
 v=\frac{f^2}{ld}=[F:L][F:D].
\]
If a nonzero layer $J(R)^iW/J(R)^{i+1}W$, with $i\geq0$, has composition length $m$
as an $L$--$D$ bimodule, then $m^2v<4$.  If $W$ has $t$ composition
factors as an $R$--$D$ bimodule, then $tv<4$.
Consequently every nonzero $R$-radical layer is the simple bimodule
$F$.  If $L\ne D$, then $W=F$, $R=L$, and $v$ is either $2$ or $3$.
If $L=D$, then $W$ is uniserial as a left $R$-module and
$\dim_DW\leq3$.
\end{lemma}
\begin{proof}
The fields $L,D$ are finite purely inseparable extensions of
$k$ by Lemma~\ref{lem:division-fields}.  The multiplication map
$L\otimes_k D\to F$ has nilpotent kernel: in positive
characteristic choose a common $p$-power carrying both fields into
$k$, and apply that power to an element of the kernel.  Its
quotient is the field $F$, so the tensor algebra is local with unique
simple module $F$.  In characteristic zero the fields equal
$k$.  Thus the layer
$W_i=J(R)^iW/J(R)^{i+1}W$ has $k$-dimension $mf$.

At lower multiplicity $n$, fix a $D$-linear section of $W_i$ into
$J(R)^iW$ and lift every raw map $A:D^c\to W_i^n$.  An actual
isomorphism preserves the $R$-radical filtration and gives the
necessary equation
\[
 P_{W_i}A=A'Q,
 \qquad P\in\operatorname{GL}_n(L),\quad
 Q\in\operatorname{GL}_c(D),
\]
where $P_{W_i}$ is the actual $L$-action, including any initially
nonsplit bimodule structure.  The parameter dimension is $mfnc$;
the group dimension is $ln^2+dc^2$.  Common $k$-scalars act
trivially.  Hence
\begin{equation}\label{eq:match:layer-capacity}
 ln^2+dc^2-mfnc\geq1.
\end{equation}
Take $c=mfn/(2d)$ after multiplying $n$ to clear denominators.  The
left side becomes $ln^2(1-m^2v/4)$, proving $m^2v<4$.  Since
$v\geq1$, the positive integer $m$ is one.

For the second assertion choose an $R$--$D$ composition flag of $W$.
Such a flag exists because $R\otimes_k D$ is Artinian.  Its
simple factors are $F$; on every copied grade of $W^n$ an actual
lower map induces the same matrix $P\in\Mat_n(L)$.  The action on a
simple grade is unique because the field extensions are purely
inseparable.  In each of $t$ selected grades choose independently a
$D$-subspace of dimension $c=fn/(2d)$, and lift their direct sum by
fixed $D$-linear sections of the flag.  Intersecting this subspace
with the flag recovers the chosen associated-graded subspaces:
the last nonzero grade of a vector cannot be cancelled by vectors
from earlier sections.  Thus actual isomorphism forces the tuple
of subspaces to be carried to the other tuple by the single head
$P\in\operatorname{GL}_n(L)$.
Each Grassmannian cell has dimension $dc(fn/d-c)$ over $k$.
The necessary dimension inequality is therefore
\begin{equation}\label{eq:match:grade-capacity}
 \frac{tf^2n^2}{4d}<ln^2,
 \qquad\text{or equivalently}\qquad tv<4.
\end{equation}
These are rational choices of dimensions made integral by scaling;
no extension of the field of isomorphism is being made.

If $L\ne D$, then $v\geq2$, so $t=1$.  The radical of $R$ kills
this simple bimodule, and faithfulness gives $J(R)=0$.  Hence
$R=L$ and $W=F$.  The integer $v$ is a power of the characteristic,
and $1<v<4$ leaves only $2$ and $3$; one of $L,D$ is then contained
in the other.

If $L=D$, each $R$-radical layer has right $D$-dimension one.  Its
left residue action is a $k$-embedding $D\to D$, hence is the
identity.  It is thus simple even as a left $R$-module.  For any
nonzero left $R$-submodule $H\subseteq W$, whether or not it is
$D$-stable, choose $i$ with $H\subseteq J(R)^iW$ but
$H\nsubseteq J(R)^{i+1}W$.  Simplicity gives
$J(R)^iW=H+J(R)^{i+1}W$.  The quotient by $H$ equals its product
with $J(R)$ and is zero by nilpotence.  Thus $H=J(R)^iW$.
Finally \eqref{eq:match:grade-capacity}, with $v=1$, gives $t\leq3$.
\end{proof}

\begin{lemma}[Zero-cross capacity]\label{lem:match:zero-cross}
Suppose two selected fibre coordinates belonging to different
coefficient types have own residue fields $L_1,L_2$, dimensions
$f_i$ over $k$, and all actual
coefficients between them vanish in both directions.  Each may be
a grade of an invariant flag, provided the diagonal action on that
grade is the indicated residue action.  Set
$l_i=[L_i:k]$ and $v_i=f_i^2/(l_i d)$.  Then
\begin{equation}\label{eq:match:zero-cross}
 v_1+v_2<4.
\end{equation}
\end{lemma}
\begin{proof}
Write $W_i$ for the selected right $D$-space or flag quotient, so that
$\dim_k W_i=f_i$, with its indicated $L_i$-action.
Choose right $D$-linear sections for the flag quotients.
Take every raw map from $D^c$ to $W_1^a\oplus W_2^b$, setting all
other input coordinates to zero. On these two rows an actual
isomorphism supplies heads in
$\operatorname{GL}_a(L_1)$ and $\operatorname{GL}_b(L_2)$ and a
source matrix in $\operatorname{GL}_c(D)$.  The selected cross terms
are zero; exterior rows can only impose further conditions.  The
parameter and group dimensions are respectively
$c(f_1a+f_2b)$ and $l_1a^2+l_2b^2+dc^2$.  Hence
\[
 l_1a^2+l_2b^2+dc^2-c(f_1a+f_2b)\geq1.
\]
At $a=f_1c/(2l_1)$ and $b=f_2c/(2l_2)$, with denominators cleared,
the left side is $dc^2(1-(v_1+v_2)/4)$, which proves the claim.
\end{proof}

\subsection{Matched endomorphism actions and rectangular images}

For the remainder of this section every live coefficient object has
residue field $D$, identified as a $k$-field.  This identification
has no choice: a purely inseparable field admits at most one
$k$-embedding into another field.  Give each fibre an ordered
right $D$-basis adapted to its uniserial radical flag, with the top
first.  A basis position will be called a grade.  A coefficient
object with one, two, or three grades will be called a singleton,
double, or triple, respectively.
For a live indecomposable $X$, put $r_X=\dim_DV(X)$ and
$R_X=\im(\End_{\mathcal C}(X)\to\End_DV(X))$.
For a fixed $X$, write $W=V(X)$, $R=R_X$, and $r=r_X$.
We write $I_r$ for the identity matrix and $E_{ij}$ for the matrix units.

\begin{lemma}\label{lem:match:own}
The radical contains an actual regular nilpotent operator on each
fibre of dimension greater than one. In a cyclic basis for that
operator, the complete own action rings are exactly
\begin{align*}
 r=1:&\quad D,\\
 r=2:&\quad DI_2\oplus DE_{21},\\
 r=3:&\quad DI_3\oplus DE_{21}\oplus DE_{32}\oplus DE_{31},
\end{align*}
or, in the remaining length-three case,
\begin{equation}\label{eq:match:derivative-corner}
 \left\{aI_3+b(E_{21}+E_{32})+cE_{31}
                    -\delta(a)E_{32}:a,b,c\in D\right\},
\end{equation}
where $\delta:D\to D$ is a $k$-derivation.  In the last case
every amplified rectangular own map is exactly
\begin{equation}\label{eq:match:rectangular-own}
 R(A,B,C)=
 \begin{pmatrix}A&0&0\\ B&A&0\\ C&B-\delta(A)&A\end{pmatrix},
\end{equation}
where $A,B,C$ are arbitrary $D$-matrices of the same rectangular
size and $\delta$ acts entrywise.
A triple whose action has the form
\eqref{eq:match:derivative-corner} will be called tied.
\end{lemma}
\begin{proof}
Every matrix is lower triangular with a common diagonal entry
$a\in D$, and the radical is strictly lower triangular.
In length two the adjacent coefficient on the radical is nonzero.
In length three, $J(R)^2W\ne0$: a product of two strict lower
triangular matrices has $(3,1)$ entry equal to the first factor's
$(3,2)$ entry times the second factor's $(2,1)$ entry. Hence both
adjacent coefficient maps $J(R)\to D$ are nonzero. Their kernels
are proper $k$-linear subspaces and cannot cover $J(R)$. Choose
an actual $N\in J(R)$ outside them. Then $N^2\ne0$, $N^3=0$,
and a cyclic right $D$-basis $(v,Nv,N^2v)$ puts $N$ in the form
$E_{21}+E_{32}$. The analogous cyclic basis in dimension two
puts its chosen nonzero radical operator in the form $E_{21}$.

In length two its nonzero $(2,1)$ coordinate is multiplied by $a$ when we
multiply by any actual lift of $a$.  Hence the radical is $DE_{21}$.
Subtracting this actual radical part from a lift gives $aI_2$.

In length three, $J(R)^2W\ne0$, so $J(R)^2\ne0$.  It is supported
at $(3,1)$, and multiplication by arbitrary actual residue lifts
gives $J(R)^2=DE_{31}$.  The image of $J(R)$ in its two adjacent
coordinates $(2,1),(3,2)$ is a $D$-subspace: for an actual lift $r_a$
and $j\in J(R)$,
\[
 (r_aj)_{21}=a j_{21},\qquad (r_aj)_{32}=a j_{32}.
\]
Both coordinate projections are nonzero.  If this image has
dimension two, the radical is the entire strict lower triangle,
and subtraction gives all scalar diagonals.

In the remaining case the actual $N$ constructed above spans the
adjacent image. The radical is then
$DN\oplus DE_{31}$.  For an arbitrary lift
$aI_3+uE_{21}+vE_{32}+wE_{31}$, subtract the actual element
$uN+wE_{31}$.  The result
\[
 \sigma(a)=aI_3+\eta(a)E_{32}
\]
is the unique lift with zero strict first column.  Uniqueness proves
additivity.  Since $E_{32}^2=0$, multiplication proves
$\eta(ab)=a\eta(b)+\eta(a)b$.  For $a\in k$, the scalar matrix
already lies in $R$, so $\eta(a)=0$.  Taking $\delta=-\eta$ gives
\eqref{eq:match:derivative-corner}. This gives a coefficient-field
section $\sigma:D\to R$. It need not be central, since
$[\sigma(a),N]=-\delta(a)E_{31}$.

The full rectangular Hom is obtained by putting arbitrary elements
of the own ring in each multiplicity entry, which gives
\eqref{eq:match:rectangular-own}.  Its complete multiplication is
\begin{equation}\label{eq:match:own-product}
 R(A,B,C)R(X,Y,Z)
 =R\bigl(AX,BX+AY,CX+(B-\delta(A))Y+AZ\bigr).
\end{equation}
Indeed the $(3,2)$ block of the left side is
$(B-\delta(A))X+A(Y-\delta(X))$; the prescribed block on the
right is $BX+AY-\delta(AX)$.  These are equal by
$\delta(AX)=\delta(A)X+A\delta(X)$.  The $(2,1)$ and $(3,1)$
blocks are respectively $BX+AY$ and
$CX+(B-\delta(A))Y+AZ$, and the diagonal is $AX$.
\end{proof}

For distinct coefficient objects $X,Y$, write
$B_{YX}=\im\Hom_{\mathcal C}(X,Y)\subseteq\Mat_{r_Y\times r_X}(D)$.
A position $(i,j)$ is supported if $b_{ij}\ne0$ for some
$b\in B_{YX}$. A supported position $(i,j)$
dominates $(u,v)$ if $i\leq u$ and $j\geq v$.  A step is a supported
position not strictly dominated by another supported position.  Let
$S(B_{YX})$ be the sum of the individual $D$-coordinate lines
strictly dominated by a step.

\begin{lemma}[Two separating families]\label{lem:match:separating-families}
Let $X,Y$ be distinct triples. Either of the following configurations
contradicts $\NF$:
\begin{enumerate}
\item $B_{XY}=0$ and every element of $B_{YX}$ has zero $(1,3)$
entry;
\item $B_{YX}$ is lower triangular with diagonal image
$D(\alpha_1,\alpha_2,\alpha_3)$, where every $\alpha_i\ne0$,
and $B_{XY}$ is strictly lower triangular.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first case take lower object $X^2\oplus Y^2$ and source
$D^6$, partitioned into blocks of dimensions $1,1,2,1,1$.
Let $e_1,e_2$ be the standard columns of $D^2$.
Write $v=(1,1)^t$ and $w_\lambda=(1,\lambda)^t$ for $\lambda\in D$,
and use the frame
\begin{equation}\label{eq:match:paired-family}
 \begin{array}{c|ccccc}
 x_1&e_1&0&0&0&0\\
 x_2&0&e_2&0&0&0\\
 x_3&0&0&I_2&0&0\\
 y_1&0&0&I_2&0&0\\
 y_2&0&0&0&v&0\\
 y_3&0&0&0&0&w_\lambda
 \end{array}.
\end{equation}
Every frame is injective. Denote its six displayed row matrices
by $X_1,X_2,X_3,Y_1,Y_2,Y_3(\lambda)$. For $\lambda,\mu\in D$,
a lower isomorphism from the $\lambda$-frame to the $\mu$-frame
has own heads $P,Q\in\GL_2(D)$, own lower blocks
$A_{21},A_{31},A_{32}$ and $C_{21},C_{31},C_{32}$, and
forward cross blocks $K_{ij}$ with $K_{13}=0$. If an own corner
is tied, its actual condition remains
$A_{32}=A_{21}-\delta_X(P)$ or
$C_{32}=C_{21}-\delta_Y(Q)$, where $\delta_X,\delta_Y$ are
the derivations in \eqref{eq:match:derivative-corner}. With the entire source matrix
$H=(H_{ij})$ in the indicated block sizes, all six row equations
are
\[
 \begin{aligned}
 PX_1&=X_1H,\\
 A_{21}X_1+PX_2&=X_2H,\\
 A_{31}X_1+A_{32}X_2+PX_3&=X_3H,\\
 K_{11}X_1+K_{12}X_2+QY_1&=Y_1H,\\
 K_{21}X_1+K_{22}X_2+K_{23}X_3+C_{21}Y_1+QY_2&=Y_2H,\\
 K_{31}X_1+K_{32}X_2+K_{33}X_3+C_{31}Y_1+C_{32}Y_2
          +QY_3(\lambda)&=Y_3(\mu)H.
 \end{aligned}
\]
The first row in source column $1$ gives
$Pe_1=e_1H_{11}$; the second row in column $2$ gives
$Pe_2=e_2H_{22}$. Thus $P$ is diagonal. Rows $x_3,y_1$ in
the middle column give $P=H_{33}=Q$. Row $y_2$ in column $4$
gives $Qv=vH_{44}$, so $P=Q=aI_2$ with $a\ne0$. Row $y_3$
in column $5$ gives $a(1,\lambda)^t=(1,\mu)^tH_{55}$,
hence $H_{55}=a$ and $\lambda=\mu$. The remaining terms in the
displayed equations vanish in these columns.
The infinite labels $\lambda\in D$ contradict $\NF$.

For the second case use lower object $X\oplus Y$, source $D^3$,
and
\[
 L_\lambda=\operatorname{diag}(0,1,\lambda),\qquad
 f_\lambda=\binom{I_3}{L_\lambda}.
\]
Write an arbitrary full lower isomorphism and source matrix as
$\left(\begin{smallmatrix}A&G\\B&C\end{smallmatrix}\right)$
and $H$. The complete equations are
\[
 A+GL_\lambda=H,\qquad B+CL_\lambda=L_\mu H.
\]
The diagonal entries of $A,C$ are constant scalars $a,c$;
those of $B$ are $t\alpha_1,t\alpha_2,t\alpha_3$; and $G$
has zero diagonal. Comparing the three diagonal entries gives
\[
 t\alpha_1=0,\qquad t\alpha_2+c=a,\qquad
 t\alpha_3+c\lambda=\mu a.
\]
Thus $t=0$, $c=a$, and $\lambda=\mu$, since $a\ne0$ for
an actual lower isomorphism. This is again a fixed-shape
infinite family.
\end{proof}

\begin{lemma}[Linearity of the complete cross images]
\label{lem:match:cross-linearity}
Every $B_{YX}$ with $X\ne Y$ is a $D$-linear subspace.
\end{lemma}
\begin{proof}
If either own ring contains all scalar matrices $aI$, actual
multiplication at that end proves the assertion. It remains
to treat two tied triples with nonzero derivations $\delta$
at the source and $\eta$ at the target. Put $B=B_{YX}$ and
\[
 S=\{b\in B:Db\subseteq B\},\qquad
 \sigma_\eta(a)=aI-\eta(a)E_{32}.
\]
The space $S$ is $D$-linear and stable under the actual own
actions. For $s\in S$,
$\sigma_\eta(a)s-as=-\eta(a)E_{32}s\in S$.
Choose $a$ with $\eta(a)\ne0$; thus $E_{32}S\subseteq S$,
and $E_{21}S\subseteq S$ follows from stability under
$N=E_{21}+E_{32}$. The corresponding right identities give
$SE_{21},SE_{32}\subseteq S$; products also give the operations
by $E_{31}$.

If $b\in B$ has first row zero, then
$(\sigma_\eta(a)+\eta(a)N)b=ab$ for every $a$, so $b\in S$.
If its third column is zero, then $b\sigma_\delta(a)=ab$ and
again $b\in S$. Consequently
\begin{equation}\label{eq:match:scalar-closed-shifts}
 NB\subseteq S,\qquad BN\subseteq S.
\end{equation}

Suppose first that $p=b_{13}\ne0$ for some $b\in B$.
Set $s=Nb$ and $t=bN$. The following extractions all take
place in $S$:
\[
 \begin{aligned}
 E_{31}&=p^{-1}E_{32}sE_{31},&
 E_{32}&=p^{-1}E_{32}sE_{32},\\
 E_{33}&=p^{-1}(E_{32}s-b_{11}E_{31}-b_{12}E_{32}),\\
 E_{21}&=p^{-1}(sE_{31}-b_{23}E_{31}),&
 E_{22}&=p^{-1}(sE_{32}-b_{23}E_{32}),\\
 E_{23}&=p^{-1}(s-b_{11}E_{21}-b_{12}E_{22}
                -b_{21}E_{31}-b_{22}E_{32}-b_{23}E_{33}).
 \end{aligned}
\]
Set $z=t-b_{22}E_{21}-b_{23}E_{22}-b_{32}E_{31}-b_{33}E_{32}$.
Then
$E_{11}=p^{-1}zE_{21}$ and
$E_{12}=p^{-1}(z-b_{12}E_{11})$ also belong to $S$.
In particular $E_{32}b\in S$, so
$ab=\sigma_\eta(a)b+\eta(a)E_{32}b\in B$ for all $a$.
Hence $b\in S$. Subtract its other eight coordinates to obtain
$E_{13}\in S$. In this case $B=S=\Mat_3(D)$.

We may therefore assume $b_{13}=0$ for all $b\in B$.
If $b_{12}=p\ne0$ and $b_{23}=0$, the matrices $s=Nb,t=bN$
give
\[
 \begin{aligned}
 E_{31}&=p^{-1}E_{32}sE_{21},\\
 E_{32}&=p^{-1}(E_{32}s-b_{11}E_{31}),\\
 E_{21}&=p^{-1}(sE_{21}-b_{22}E_{31}),\\
 E_{22}&=p^{-1}(s-b_{11}E_{21}-b_{21}E_{31}-b_{22}E_{32}),\\
 E_{11}&=p^{-1}(t-b_{22}E_{21}-b_{32}E_{31}-b_{33}E_{32}).
 \end{aligned}
\]
If every $g\in B$ has $g_{23}=0$, then $E_{32}g$ uses only
$E_{31},E_{32}$ and belongs to $S$. If some $g_{23}\ne0$,
expanding $Ng$ and subtracting the already obtained terms
gives $E_{33}\in S$; again $E_{32}g\in S$ for every $g$.
In either case $ag=\sigma_\eta(a)g+\eta(a)E_{32}g$ proves
$B=S$. If instead $b_{12}=0,b_{23}=p\ne0$, the explicit
extractions are
\[
 \begin{aligned}
 E_{31}&=p^{-1}E_{32}tE_{21},&
 E_{21}&=p^{-1}(tE_{21}-b_{33}E_{31}),\\
 E_{32}&=p^{-1}(E_{32}t-b_{22}E_{31}),\\
 E_{22}&=p^{-1}(t-b_{22}E_{21}-b_{32}E_{31}-b_{33}E_{32}),\\
 E_{33}&=p^{-1}(s-b_{11}E_{21}-b_{21}E_{31}-b_{22}E_{32}).
 \end{aligned}
\]
The full bottom row is now available in $S$, giving $B=S$
by the same displayed scalar identity.

The image $W$ of $B$ in coordinates $(12),(23)$ is a
$D$-subspace, since actual multiplication by $\sigma_\eta(a)$
multiplies both coordinates by $a$. If $B\ne S$ and $W\ne0$,
the preceding two cases show that neither coordinate projection
has a nonzero kernel. Thus
$W=D(\alpha,\beta)$ with $\alpha\beta\ne0$.
Take $\phi\in B$ with those two entries. Choose
$c\in k^\times$ with $\beta+c\alpha\ne0$. The actual map
\[
 \psi=\phi N+cN\phi
\]
is lower triangular with diagonal
$(\alpha,\beta+c\alpha,c\beta)$ and is invertible as a
$D$-matrix. For any reverse map $g\in B_{XY}$,
$g\psi\in J(R_X)$ is strictly lower triangular, so $g$ is
strictly lower triangular. The diagonal entries of $g\phi$
then force $g_{21}=g_{32}=0$. Therefore $B_{XY}\subseteq DE_{31}$.
If nonzero, this cross image contains $DE_{31}$ by actual residue
multiplication. But
\[
 E_{31}\phi=\phi_{11}E_{31}+\alpha E_{32}
\]
would put $E_{32}$ into the tied source radical
$DN+DE_{31}$. Thus $B_{XY}=0$, and the first family of
Lemma~\ref{lem:match:separating-families} contradicts $\NF$.

It remains that $W=0$, so every $b\in B$ is lower triangular.
Its diagonal image $H\subseteq D^3$ is $D$-linear by actual
residue multiplication. Every $b$ with a zero diagonal
coordinate belongs to $S$. Here are the required extractions.
If $b_{22}\ne0$ and either $b_{11}=0$ or $b_{33}=0$, put
\[
 \Delta=b_{11}b_{33}-b_{22}^2\ne0,
 \qquad E_{31}=b_{22}^{-1}(Nb)E_{21},
\]
and $s_0=Nb-b_{21}E_{31}$, $t_0=bN-b_{32}E_{31}$. Then
\[
 E_{21}=\Delta^{-1}(b_{33}s_0-b_{22}t_0),\qquad
 E_{32}=\Delta^{-1}(-b_{22}s_0+b_{11}t_0)
\]
belong to $S$. They give $E_{32}b\in S$ and then $b\in S$.
If $b_{22}=0$, one has $E_{32}b=b_{21}E_{31}$.
When $b_{11}\ne0$ or $b_{33}\ne0$, extract $E_{31}$ from,
respectively, $E_{32}Nb=b_{11}E_{31}$ or
$(bN)E_{21}=b_{33}E_{31}$. When all diagonal entries are zero,
the first row is zero and \eqref{eq:match:scalar-closed-shifts}
already supplies scalar closure.

If $\dim_DH\ge2$, choose two independent coordinate
functionals on $H$. Their kernels sum to $H$, and every
actual lift of an element of either kernel has a zero
diagonal coordinate and belongs to $S$. Thus $S$ has full
diagonal image $H$. Subtracting such a lift from any $b\in B$
leaves a strictly lower triangular matrix, again in $S$.
The cases $H=0$ and a one-dimensional $H$ with a zero
coordinate give the same conclusion. The sole remaining
possibility is $H=D(\alpha_1,\alpha_2,\alpha_3)$ with every
$\alpha_i\ne0$. A lift $\phi$ of this diagonal is invertible
as a lower triangular matrix. Since $g\phi$ is an own radical
map for every reverse $g$, all reverse maps are strictly
lower triangular. The second separating family contradicts
$\NF$. This exhausts the possibilities and proves $B=S$.
\end{proof}

Call a matrix unit belonging to a coefficient image a prime.
A two-coordinate direction is nonprime when neither of its two
individual coordinate lines belongs to that image.

\begin{lemma}[Strict saturation and the thin list]
\label{lem:match:saturation}
For distinct $X,Y$, every coordinate line strictly dominated
by a support step belongs to $B_{YX}$. The whole cross image
has a $D$-basis of individual matrix units and matrices with
two nonzero entries in distinct, increasing rows and columns.
Let $S_{YX}$ be the span of the matrix units strictly dominated
by support steps, and let $H_{YX}$ be the intersection of $B_{YX}$
with the span of its support-step matrix units. Then
$B_{YX}=S_{YX}\oplus H_{YX}$. If $B_{YX}$ has more than one nonprime
two-coordinate direction, the objects are distinct triples and
\[
 B_{YX}=DE_{21}\oplus DE_{31}\oplus DE_{32}\oplus H_{YX},
\]
where $H_{YX}$ is a full-support plane in the three diagonal
coordinates containing no coordinate axis. The plane $H_{YX}$
has exactly three nonprime two-coordinate directions, any two
of which span it. All three strict matrix units are
retained in a basis of the whole image.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:match:cross-linearity} the cross image is already
$D$-linear. For $m=r_Y,n=r_X\le3$, identify its coordinates by
\[
 E_{ij}\longleftrightarrow x^{i-1}y^{n-j},\qquad
 A_{m,n}=D[x,y]/(x^m,y^n).
\]
Actual left and right multiplication by the regular shifts
is multiplication by $x,y$. Thus the cross image corresponds to
an ideal $I$ of $A_{m,n}$. Let $K$ be the monomial ideal
generated by the monomials occurring in elements of $I$. Its minimal monomial generators are the support steps.
We prove $(x,y)K\subseteq I$. There are at most three steps;
over the infinite field $D$, some element of $I$ has all its
step coefficients nonzero.

For one step $g=x^ay^b$, write such an element as $gu$, with $u$
a unit in $A_{m-a,n-b}$. Its finite
geometric-series inverse gives $g=u^{-1}gu\in I$, so $I=K$.

For two steps $x^ay^b,x^cy^d$ with $a<c,b>d$, factor out
$g=x^ay^d$ and work in $A_{H,L}$, where $H=m-a$, $L=n-d$.
The ideal $I'=\{q:gq\in I\}$ lies in $(x^h,y^\ell)$,
where $h=c-a$, $\ell=b-d$ belong to $\{1,2\}$. Choose
$f\in I'$ with both head coefficients nonzero. The four
possibilities are as follows.
\begin{enumerate}
\item If $(h,\ell)=(1,2)$, write $f=xU+\beta y^2$ with
$U$ a unit. Modulo $I'$,
$x=-\beta y^2U^{-1}$, so $xy=x^2=0$. This gives the strict
cone. For $(2,1)$ write $f=\alpha x^2+yV$, with $V$ a unit;
then $y=-\alpha x^2V^{-1}$ in the quotient gives $xy=y^2=0$.
\item If $(h,\ell)=(2,2)$, then $H=L=3$, and
\[
 f=\alpha x^2+\beta y^2+\gamma x^2y+\delta xy^2+
        \varepsilon x^2y^2,\qquad\alpha\beta\ne0.
\]
Here $xf=xy^2(\beta+\delta x)$ and
$yf=x^2y(\alpha+\gamma y)$. The factors in parentheses
are units, so $xy^2,x^2y$ and their multiples belong to $I'$.
\item If $(h,\ell)=(1,1)$, write $f=xU+yV$ with $U,V$
units. In the quotient, $x=yu$ for a unit $u$.
If either side length is two, this forces
$x^2=xy=y^2=0$, giving the required strict cone.
\end{enumerate}
Only $H=L=3$, $h=\ell=1$ remains. Here $g=1$, so $I'=I$.
Its steps are the
matrix coordinates $(12),(23)$. The same relation gives
$(x,y)^3\subseteq I$, so the actual cross image contains
\[
 DE_{21}+DE_{31}+DE_{32}.
\]
Choose $\phi$ with $\phi_{12}=\alpha\ne0$,
$\phi_{23}=\beta\ne0$. The triangular invertible combination
$\psi=\phi N+cN\phi$ used above shows that the reverse
cross image is contained in $DE_{31}$. If it were zero, the first
separating family would contradict $\NF$. It is therefore
$DE_{31}$. The actual return products
\[
 E_{31}\phi=\phi_{11}E_{31}+\alpha E_{32},\qquad
 \phi E_{31}=\beta E_{21}+\phi_{33}E_{31}
\]
put the individual adjacent units in the source and target
own radicals, respectively. Their regular shifts put the
other adjacent unit in each own radical. These corners
therefore have full triangular radicals. Now the actual
products
\[
 \begin{aligned}
 E_{21}\phi&=\phi_{11}E_{21}+\alpha E_{22},\\
 E_{32}\phi&=\phi_{21}E_{31}+\phi_{22}E_{32}+\beta E_{33},\\
 \phi E_{21}&=\alpha E_{11}+\phi_{22}E_{21}+\phi_{32}E_{31}
 \end{aligned}
\]
give $E_{22},E_{33},E_{11}$ after subtracting already present
strict lower terms. This completes the exceptional strict cone.

With three steps the rectangle is $3\times3$ and
$K=(x^2,xy,y^2)$. Let $H_2$ be the image of $I$ in the
quadratic head space. Every coordinate functional is nonzero
on $H_2$. If its dimension were one, the diagonal image
would be a line with three nonzero coordinates; its
triangular invertible lift makes every reverse map strictly
lower triangular, and the second separating family excludes
it. Thus $\dim_DH_2\ge2$.
The images $xH_2+yH_2$ span both cubic coordinates. Otherwise
some $(r,s)\ne(0,0)$ would give, for every $(a,b,c)\in H_2$,
\[
 rb+sc=0,\qquad ra+sb=0.
\]
The two coefficient rows have a nonzero minor $r^2$ or
$s^2$, so their common kernel has dimension one, a
contradiction. There are consequently elements
$x^2y+\alpha x^2y^2$ and $xy^2+\beta x^2y^2$ in $I$.
Multiplication by $y$ of the first gives $x^2y^2$; subtracting
the tails gives both cubic monomials. Thus
$(x,y)K\subseteq I$ in this last case as well.

The inclusion $(x,y)K\subseteq I$ shows that all strictly
dominated coordinate lines belong to the cross image. Subtracting
these independent strict-cone entries from each matrix leaves an
actual matrix supported on the steps. The two supports are disjoint,
so this gives the direct sum $B_{YX}=S_{YX}\oplus H_{YX}$, where the
step head $H_{YX}$ has full support on its at most three step
coordinates. One step gives a prime line. Two steps give
either two prime lines or one full-support tied line.
For three steps the dimension is at least two. Dimension
three gives three primes. A plane containing an axis is
that prime plus a tied line on the other coordinates.
A plane containing no axis has equation
\[
 \alpha z_1+\beta z_2+\gamma z_3=0,
 \qquad\alpha\beta\gamma\ne0.
\]
Its three intersections with the coordinate planes are its
three two-coordinate directions, any two spanning it. In this
case the step positions are the three diagonal coordinates and
the strict cone is spanned by $E_{21},E_{31},E_{32}$. A basis
of the whole image consists of these three units and one nonzero vector from each of two
distinct nonprime directions in the step head. In every case the
step positions form an increasing partial injection in row
and column order. This proves the asserted complete list.
\end{proof}

A matrix spanning one of the nonprime two-coordinate directions
will be called a thin double.
Normalize the coefficient at its first, smaller row and column to
one.  The own tied direction $E_{21}+E_{32}$ is included in this
terminology.  All own radicals and cross images are now $D$-linear,
although a ring in \eqref{eq:match:derivative-corner} need not be.
Let $J$ be their sum.  It is the actual radical of $\Gamma$, with
$J^{q_J}=0$ for a fixed exponent $q_J$.

At arbitrary multiplicities the complete cross Hom is
$\Mat_{m\times n}(B_{YX})$.  If $b_1,\ldots,b_t$ is the basis just
constructed, every element is uniquely
\begin{equation}\label{eq:match:full-cross-rectangle}
 \sum_{a=1}^t C_a\otimes b_a,
 \qquad C_a\in\Mat_{m\times n}(D),
\end{equation}
with the $C_a$ independent.  The own rectangles are exactly
\eqref{eq:match:rectangular-own} or their explicitly listed scalar
forms.  All products are ordinary block-matrix products.

\subsection{Support restrictions obtained from actual subspaces}

Put $p<q$ if an element of $J$ has a nonzero coefficient from grade
$p$ to grade $q$.  This is a strict partial order.  Indeed each prime
or thin double is an order-preserving partial injection on the
ordered grade bases.  A prescribed composable coordinate path in
such matrices has exactly one surviving contribution in the
product, so it is nonzero.  This proves transitivity.  A support
cycle would similarly produce an actual radical product with a
nonzero own diagonal entry, which is impossible.  The own shifts
give the chain of grades within each coefficient object.  Write
$p\parallel q$ for incomparable grades; this means that both actual
coefficient directions are zero.

Write $\operatorname{Gr}_D(c,n)$ for the Grassmannian of
$c$-dimensional $D$-subspaces of $D^n$.

\begin{lemma}[Necessary head equations]\label{lem:match:head-markers}
Give coefficient object $X_i$ multiplicity $n_i$.  For each source
block choose a subspace of a sum of grade spaces, using at most one
grade of each coefficient object and pairwise incomparable grades
within that block.  Suppose different source blocks use disjoint
grades.  Then every actual isomorphism of the resulting frames
carries all these subspaces to their counterparts by the tuple of
residue heads $P_i\in\operatorname{GL}_{n_i}(D)$.
Consequently all triple grades are mutually comparable, and there
is no two- or three-cycle of incomparabilities in which each
coefficient object has distinct grades at its two incidences.
\end{lemma}
\begin{proof}
Let $f_a$ be an injective matrix presenting the subspace in source
block $a$, and write $H$ for an arbitrary full source isomorphism.
Read \eqref{eq:match:frame-square} on input block $a$ and its
support rows.  The cross terms from this input vanish by
incomparability; no other source block occupies those rows.  Hence
\begin{equation}\label{eq:match:marker-equation}
 \left(\bigoplus_iP_i\right)f_a=f'_aH_{aa}.
\end{equation}
The left side is injective, so $H_{aa}$ is invertible.  Thus the
assertion is a necessary consequence of every actual isomorphism,
including one that mixes the source summands.

If a grade of one triple were incomparable with a grade of another,
give both triples multiplicity $2n$.  Use a
$\operatorname{Gr}_D(2n,4n)$ cell on this pair and four independent
$\operatorname{Gr}_D(n,2n)$ cells on their other grades.  The
parameter dimension is
\[
 (4+1+1+1+1)dn^2=8dn^2,
\]
equal to the head-group dimension $d((2n)^2+(2n)^2)$.  The common
scalar stabilizer contradicts fixed-shape finiteness.  The own
chains were already ordered, so all triple grades form a total
order.

For an incomparability cycle of length $h=2$ or $3$, give every
coefficient object on it multiplicity $n$, and put a
$\operatorname{Gr}_D(n,2n)$ cell on each edge.  At the two incidences
of each object the grades are distinct, so the source supports are
disjoint.  Both parameter and group dimensions are $hdn^2$.
Equation~\eqref{eq:match:marker-equation} and the scalar stabilizer
again contradict fixed-shape finiteness.
\end{proof}

\begin{lemma}[The global double restriction]
\label{lem:match:global-double}
For every triple $A$,
\begin{equation}\label{eq:match:H4}
 \#\{a\text{ a grade of }A:
       \text{some grade of some double is incomparable with }a\}
 \leq1.
\end{equation}
\end{lemma}
\begin{proof}
Suppose distinct grades of $A$ have the two forbidden incidences.
First let the doubles be distinct, say $B,C$.  Take multiplicities
$A^{4n},B^{2n},C^{2n}$.  The following five independent cells have
disjoint grade supports:
\begin{center}
\begin{tabular}{lc}
\toprule
Cell&Dimension over $k$, divided by $dn^2$\\
\midrule
$\operatorname{Gr}_D(2n,4n)$ at the unused $A$ grade&4\\
$\operatorname{Gr}_D(3n,6n)$ at the first incomparable pair&9\\
$\operatorname{Gr}_D(3n,6n)$ at the second incomparable pair&9\\
$\operatorname{Gr}_D(n,2n)$ at the unused $B$ grade&1\\
$\operatorname{Gr}_D(n,2n)$ at the unused $C$ grade&1\\
\bottomrule
\end{tabular}
\end{center}
On each paired cell require that the projection to $D^{4n}$ be
injective and the projection to $D^{2n}$ be surjective.  These
conditions define a nonempty open set: take a $3n$-dimensional
subspace of $D^{4n}$ and the graph of a surjection from it to
$D^{2n}$.  They do not change its dimension.  The total parameter
dimension is $24dn^2$, equal to
$d((4n)^2+(2n)^2+(2n)^2)$.  Lemma~\ref{lem:match:head-markers} and
the scalar stabilizer exclude this case.

If the two incidences use the two different grades of a single
double, they are the forbidden two-cycle.  It remains to treat a
single double $B$ and the same grade $b$ used twice.  Order the
incomparable $A$ grades as $a_i<a_j$; let $a_k$ be the remaining
grade and $c$ the other grade of $B$.  Give $A$ multiplicity $4n$,
and give $B$ multiplicity $4n$ with a fixed vector-space
decomposition $D^{4n}=B^{(1)}\oplus B^{(2)}$, each summand of
dimension $2n$. Its full residue head is
\[
 P_B=\begin{pmatrix}U&V\\ W&Z\end{pmatrix}
       \in\operatorname{GL}_{4n}(D).
\]
Choose the following source blocks; $A_0,E_1,E_2$ are inclusion
matrices, $A_2,A_3$ are injective, and $B_1,C_1$ are surjective.
Write $\iota_1,\iota_2$ for the chosen summand inclusions.
\begin{center}
\begin{tabular}{cccl}
\toprule
Block&Source dimension&$A$ entries&$B$ entries\\
\midrule
1&$2n$&$a_k:A_0$&zero\\
2&$3n$&$a_i:A_2$&$b:\iota_1B_1$\\
3&$3n$&$a_j:A_3$&$b:\iota_2C_1$\\
4&$n$&zero&$c:\iota_1E_1$\\
5&$n$&zero&$c:\iota_2E_2$\\
\bottomrule
\end{tabular}
\end{center}
The two paired cells and the three marks again have dimensions
$(9,9,4,1,1)dn^2$.  The combined frame is monic: the first three
blocks have injective projections to distinct $A$ grades, and the
last two use complementary summands at $c$.

The only zero coefficients used below are
\[
 a_j\longrightarrow a_i=0,
 \qquad a_i\leftrightarrow b=0,
 \qquad a_j\leftrightarrow b=0.
\]
The three possible pairs of grades satisfy these conditions:
\begin{center}
\begin{tabular}{ccc}
\toprule
$(i,j)$&Repeated grade&Reason for the first zero coefficient\\
\midrule
$(1,2)$&either grade of $B$&the own lower-triangular flag\\
$(1,3)$&either grade of $B$&the own lower-triangular flag\\
$(2,3)$&either grade of $B$&the own lower-triangular flag\\
\bottomrule
\end{tabular}
\end{center}
Let $P_A\in\GL_{4n}(D)$ be the head at $A$, and use primes
for the matrices of the target frame. For an arbitrary isomorphism,
let $H=(H_{rs})$ be its entire
source matrix.  The indicated input columns and output rows of
the full equation give
\begin{align}
 0&=A'_2H_{23},& VC_1&=B'_1H_{23},\label{eq:match:repeat-zero}\\
 P_AA_2&=A'_2H_{22},& UB_1&=B'_1H_{22},\label{eq:match:repeat-pair1}\\
 P_AA_3&=A'_3H_{33},& ZC_1&=C'_1H_{33},\label{eq:match:repeat-pair2}\\
 P_AA_0&=A'_0H_{11}.&&\label{eq:match:repeat-mark}
\end{align}
The first equation uses source 3 at $a_i$; the second uses source 3
at the first projection of $b$.  Injectivity of $A'_2$ gives
$H_{23}=0$, and surjectivity of $C_1$ then gives $V=0$.  Since
$P_B$ is invertible, $U$ and $Z$ are invertible.  The lower block
$W$ remains: for example source 2 at the second projection of $b$
gives $WB_1=C'_1H_{32}$.  Other own tails and cross rectangles give
further equations, none of which change
\eqref{eq:match:repeat-pair1}--\eqref{eq:match:repeat-mark}.

Put $U_r=\im E_r$.  Reading sources 4 and 5 at $c$ gives the whole
subspace equality
\[
 P_B(U_1\oplus U_2)=U'_1\oplus U'_2.
\]
Because $V=0$, first projection gives $UU_1=U'_1$. Since $U$
is invertible, intersection with the second chosen summand gives
\[
 P_B(U_1\oplus U_2)\cap(0\oplus D^{2n})
       =P_B(0\oplus U_2)=0\oplus ZU_2
       =0\oplus U'_2.
\]
Thus $ZU_2=U'_2$. The retained block also satisfies
$WU_1\subseteq U'_2$.
Equations \eqref{eq:match:repeat-pair1} and
\eqref{eq:match:repeat-pair2} also make $H_{22},H_{33}$ invertible.
Thus every actual isomorphism implies an orbit relation for the
five independent cells under the diagonal tuple
\[
 (P_A,U,Z)\in
 \operatorname{GL}_{4n}(D)\times
 \operatorname{GL}_{2n}(D)\times
 \operatorname{GL}_{2n}(D).
\]
This group has dimension $24dn^2$ and the common scalar acts
trivially. This necessary orbit relation gives the same capacity
contradiction. The three cases exhaust any two
incidences, proving \eqref{eq:match:H4}.
\end{proof}

\subsection{Products and synchronized paths}

For coefficient objects $A,B$, write $J(A,B)$ for the radical
morphisms from $A$ to $B$: this is the entire cross image when
$A\ne B$, and the own radical when $A=B$.  A thin direction
$h\in J(A,B)$ is called long if, for at least one fixed coefficient
object $C$, it belongs to the linear product space
\begin{equation}\label{eq:match:fixed-middle}
 J(C,B)J(A,C)
 =\operatorname{span}_D\{gf:f\in J(A,C),\ g\in J(C,B)\}.
\end{equation}
It is short otherwise. The intermediate object $C$ is fixed in
each product space, and both factors are radical. A thin direction is
strong when it is the unique nonprime thin direction in its whole
coefficient space, and weak when it belongs to the three-direction
step head of Lemma~\ref{lem:match:saturation}. In what follows, a
three-direction plane means this step head; the strict matrix units
of the whole coefficient space are always retained.

\begin{lemma}[Pure products through a fixed object]
\label{lem:match:thin-products}
If a thin direction belongs to \eqref{eq:match:fixed-middle}, it is,
up to a nonzero scalar, a single product of two thin doubles.  Both
factor coefficient spaces have a unique thin direction, and both
coordinate paths survive.  Recursively, every long thin direction
is an actual product of strong short thin doubles, with two
surviving coordinate paths of equal length.
\end{lemma}
\begin{proof}
A coordinate of a thin double is nonprime: if its individual unit
were available, subtraction would make the other unit available as
well.  Expand both factors in prime/thin bases.  A term contributing
to a nonprime output coordinate cannot have a prime factor or only
one surviving path; either would produce the forbidden individual
unit.  Its factors are therefore thin doubles with both paths
surviving.

Their two middle support sets coincide.  If the first factor space
had three thin directions, replace the chosen direction by the one
retaining one participating coordinate and using the third
coordinate.  The second factor kills that third middle coordinate,
so the product has precisely the forbidden individual output
coordinate.  This is impossible.  Replacing the second factor in
the corresponding way proves that its space also has a unique thin
direction.

Let $F\in J(A,C)$ and $G\in J(C,B)$ span these two unique
directions. For the fixed $C$, all terms that contribute to any nonprime
coordinate are now proportional to the product of these two unique
directions.  The remaining terms lie on available prime lines.
The pure two-coordinate product cannot have one prime coordinate,
because subtracting that coordinate would isolate its nonprime
one.  It therefore has no prime-coordinate component.  The desired
thin double also has no such component, so equality modulo the
prime-coordinate space is the actual equality
\[
 h=cGF,\qquad c\in D^\times.
\]
Normalizing the first coordinate gives an actual two-factor product.

When a factor is long, apply this assertion to that factor and
replace it by two radical factors.  Both of its paths are
subdivided simultaneously.  Each replacement increases the number
of factors in the same nonzero radical product; $J^{q_J}=0$
prevents $q_J$ factors.  The process terminates at short factors.
Every factor space produced in this process has its unique thin
direction, so all terminal factors are strong.  The simultaneous
subdivisions keep the two paths equal in length.
\end{proof}

An occurrence means one labelled coordinate of one selected short
thin double.  Different selected pairs retain different occurrence
labels even when two endpoints happen to coincide.  Each occurrence
has exactly the one designated mate in its selected pair.  In
particular the unselected third direction of a plane supplies no
additional pairing equation.

\begin{lemma}[Reduced choice and synchronized replacement]
\label{lem:match:synchronous}
Choose a thin basis of each three-direction step head so that every
long direction is retained, keeping all strict prime units in the
basis of the corresponding whole coefficient image.  Such a choice exists.  Suppose an
occurrence $u\to w$ of a selected short thin double has
$u<v<w$.  Let its designated mate be $\overline u\to\overline w$.
Then the endpoint coefficient objects are distinct triples $A,B$,
the coefficient object containing $v$ differs from both, and the
selected pair is weak.  It is the only selected short pair from
$A$ to $B$.  If $u^*,w^*$ are the remaining third grades of these
triples, there are paths
\begin{equation}\label{eq:match:H3-paths}
 \begin{split}
 P&=(x_0=u,x_1,\ldots,x_m=w),\\
 P^*&=(y_0=u^*,y_1,\ldots,y_m=w^*)
 \end{split}
\end{equation}
such that for every $0\leq i<m$ the two occurrences
$x_i\to x_{i+1}$ and $y_i\to y_{i+1}$ are the designated mates of
one selected strong short pair.  Some $0<j<m$ has $x_j=v$.
\end{lemma}
\begin{proof}
First, without making any choices, take thin or prime matrices with
nonzero coefficients at $u\to v$ and $v\to w$.  Their product is
nonzero at $u\to w$, a nonprime coordinate.  The proof of
Lemma~\ref{lem:match:thin-products} makes both factors thin and
their whole factor spaces unique-direction spaces.  Their product
is a long thin direction.  It cannot be the direct short direction.
The endpoint coefficient space consequently has at least two
different thin directions, so its step head is the three-direction
diagonal plane between distinct triples.  The long direction uses $u\to w$ and the
remaining third coordinate $u^*\to w^*$; the direct mate uses the
other coordinate.  The middle object cannot be either endpoint,
since one factor space would then equal the endpoint space and
have both a unique thin direction and three thin directions.

The first two factors give two paths through the same middle
object, at grades $v$ and $v^*$.  Recursively factor every long
factor as in Lemma~\ref{lem:match:thin-products}.  Each subdivision
simultaneously replaces the two occurrences of one factor.  Thus
the two paths have equal length at every stage, their grades at
each time belong to the same coefficient object, and their steps
are designated mates of the same factor.  The original $v,v^*$
remain at a common internal time.  Radical nilpotence terminates
the process in strong short factors.  These factors occur in any
thin basis, since their coefficient spaces have only one thin
direction.  This proves the synchronized assertion independently
of the remaining basis choice.

To make that choice, suppose all three directions of a diagonal
plane were long.  Take the first short factors in their
factorizations.  Their source sets are $\{1,2\}$, $\{1,3\}$,
$\{2,3\}$.  Their target coefficient objects are distinct: a
unique-direction space cannot supply two different source sets.
At a shared source grade their two first targets cannot be
comparable.  If one preceded the other, the latter short
occurrence would skip that grade, and the result just proved
would force its coefficient space to have three directions,
contrary to uniqueness.  Equality would identify the target
objects.  The three shared sources therefore give an
incomparability cycle on the three target objects, with distinct
incidence grades at each.  Lemma~\ref{lem:match:head-markers}
excludes it.  At least one direction of every plane is short.
Omit a short direction and retain the other two; this retains all
long directions.  For a selected short occurrence that skips a
grade, the endpoint plane contains the constructed long
direction, so at most one of its two selected directions is short.
All the other assertions were proved by the preceding actual
products.
\end{proof}

\begin{lemma}[Bounds on paired occurrences]\label{lem:match:pair-budget}
Occurrences with a common source have distinct mate sources.
A double grade has at most one outgoing occurrence, and a triple
grade at most two.  At most two selected short pairs begin in a
triple.  All these assertions hold dually for targets and incoming
occurrences.
\end{lemma}
\begin{proof}
Suppose two selected short pairs used the same source set.  If their
target coefficient objects were equal, that source set would
determine the same thin direction by the local list, so the pairs
would not be distinct.  Let their targets be distinct objects
$B,C$.  Compare their targets at one common source grade.  If the
target in $B$ precedes the target in $C$, use the displayed actual
short double into $B$ as the first factor and a prime or thin basis
map with a nonzero coefficient from that grade of $B$ to the grade
of $C$ as the second. Their product is nonzero at the direct
nonprime output coordinate. A prime second factor or a single
surviving path would produce an available individual unit there.
Thus the second factor is thin and both paths survive.
The product has precisely
the original two source grades.  In the endpoint plane that source
set determines the direct selected direction, making it long, a
contradiction.  The reverse comparison gives the reverse
contradiction.  Equality would identify $B,C$.  Applying this
argument at each of the two source grades gives the forbidden
two-cycle of incomparabilities between $B$ and $C$.  Thus mate
sources are distinct.  There is only one possible other grade in
a double and only two in a triple, proving the degree bounds.

If three selected short pairs began at a triple $A$, their source
sets would be exactly $\{1,2\},\{1,3\},\{2,3\}$.  The following
cases exhaust their target coefficient objects.
\begin{center}
\begin{tabular}{@{}p{.45\linewidth}p{.49\linewidth}@{}}
\toprule
Target pattern&Obstruction proved below\\
\midrule
One pair is an own pair&two different exceptional grades in
 \eqref{eq:match:H4}\\
All three have the same external target&at most two directions
 in a thin basis\\
Exactly two have the same external target&an incomparability
 two-cycle\\
Three external targets, with a shared-source comparison&two
 retained long directions displace a short direction\\
Three external targets, without such a comparison&an
 incomparability three-cycle\\
\bottomrule
\end{tabular}
\end{center}

An own pair must be $a_1\to a_2$, $a_2\to a_3$.  Let $x$ be the
target of $a_1$ in the pair with source set $\{1,3\}$.  If
$a_2<x$, that short arrow skips $a_2$ in its source object; if
$x<a_2$, the own short arrow skips $x$ with equal endpoint
objects.  Both are forbidden by
Lemma~\ref{lem:match:synchronous}.  Hence $x\parallel a_2$.
The target $y$ of $a_2$ in the pair with source set $\{2,3\}$
likewise satisfies $y\parallel a_3$.  Their target objects cannot
be triples, since all triple grades are comparable, or singletons,
since they receive a pair.  They are doubles.
Equation~\eqref{eq:match:H4} excludes the two exceptional grades
$a_2,a_3$, whether these doubles or their grades are repeated.

For a source grade indexed by $i$, write $b_i,c_i,d_i$ for its
corresponding target grades in $B,C,D_0$, respectively.
If all three external targets coincide, the selected basis in that
coefficient space would contain three thin directions, whereas
Lemma~\ref{lem:match:saturation} allows at most two.  Suppose
exactly two targets coincide at $B$. The step head of the
coefficient image from $A$ to $B$ is a three-direction diagonal plane. Name their source sets $\{r,s\}$ and $\{r,t\}$,
where $\{r,s,t\}=\{1,2,3\}$;
the third pair has source set $\{s,t\}$ and targets $d_s,d_t$ in
another object $D_0$. These labels refer to the original grade indices.  If $b_s<d_s$, the short arrow to
$D_0$ skips $b_s$ and its actual product through $B$ forces the
factor space $A\to B$ to have a unique thin direction.  If
$d_s<b_s$, a selected short arrow to $B$ skips $d_s$, and
Lemma~\ref{lem:match:synchronous} allows only one selected short
pair from $A$ to $B$.  Both contradict the displayed two pairs.
Equality is impossible because $B\ne D_0$.  At the other grade,
the alternatives $b_t<d_t$ and $d_t<b_t$ give, respectively, the
same unique-factor contradiction and the same one-short-pair
contradiction.  Thus $b_s\parallel d_s$ and $b_t\parallel d_t$,
a forbidden two-cycle.

Suppose there are three different external targets and a comparison
at some common source.  Name the pairs
$\{r,s\}\to B$, $\{r,t\}\to C$, and
$\{s,t\}\to D_0$, with $b_r<c_r$.  The product through $B$
gives a long direction in $A\to C$ with source set exactly
$\{r,s\}$: both paths of the displayed first factor survive.
The step head of the endpoint image is the three-direction diagonal
plane, while its displayed selected short direction has source set
$\{r,t\}$.  Compare $c_s,d_s$.  If $c_s<d_s$, the product for
the short arrow into $D_0$ through $C$ would make the
three-direction space $A\to C$ a unique-direction factor space.
If $d_s<c_s$, take the displayed double into $D_0$ as first factor.
Its two surviving paths give another long direction in $A\to C$
with source set exactly $\{s,t\}$.  It differs from the already
obtained long direction $\{r,s\}$.  The reduced basis must retain
both, and therefore cannot retain the displayed short direction
$\{r,t\}$.  At grade $t$, $c_t<d_t$ forces uniqueness of the same
factor space, and $d_t<c_t$ produces that same second source set
$\{s,t\}$ and the same reduced-basis contradiction.  Equalities
would identify $C,D_0$.  Thus both corresponding target pairs are
incomparable, a forbidden two-cycle.

Finally, with three distinct external targets and no comparison at
any shared source, the three shared sources give the forbidden
three-cycle directly.  Each target object uses its two distinct
grades in its two incidences.  This proves the outgoing pair
budget.

For the incoming assertions reverse the support order and send
every occurrence $p\to q$ to $q\to p$, reversing the grade order
within each coefficient object. Write $R_\delta(a,b,c)$ for the
scalar case of \eqref{eq:match:rectangular-own}.
If $H$ reverses the three basis positions, then
\[
 H R_\delta(a,b,c)^t H
   =R_{-\delta}(a,b-\delta(a),c).
\]
Thus transposition with reversed basis orders keeps the complete
own-form list, with the derivation replaced by $-\delta$ in a
tied corner. It sends primes to primes and thin doubles to
thin doubles, and exchanges
$J(C,B)J(A,C)$ with the reversed fixed-middle product.  It
preserves strong directions, shortness, the reduced choice, the
nilpotence bound, and the two- and three-cycle prohibitions.
Equation~\eqref{eq:match:H4} is unchanged.  The outgoing proof
just given applies to these reversed combinatorial and product
data and gives the stated incoming bounds.
\end{proof}

The selected occurrences satisfy the following properties:
\begin{description}[leftmargin=2.8em,labelwidth=2.2em]
\item[H0.] All occurrences strictly increase in a finite poset;
the grades of each coefficient object form its ordered chain, and
all triple grades are mutually comparable.
\item[H1.] A pair is $p_1\to q_1$, $p_2\to q_2$ with
$p_1<p_2$, $q_1<q_2$, its sources in one object and its targets in
one object.  The labels and the single designated-mate relation
are retained.
\item[H2.] Each double grade has at most one incoming and one
outgoing occurrence; each triple grade has at most two of each.
At most two pairs begin at a triple and at most two end there.
Common sources have distinct mate sources, and common targets have
distinct mate targets.
\item[H3.] Every selected short occurrence that skips a comparable
grade satisfies the equal-length designated-mate replacement
\eqref{eq:match:H3-paths}.  Its endpoint objects are distinct
triples, its pair is weak, the middle object is different from
both endpoints, and it is their only selected short pair.
\item[H4.] The global restriction \eqref{eq:match:H4} holds across
all doubles together.
\end{description}

\subsection{Integral normalization}

\begin{lemma}[Conserved paired flows over every abelian group]
\label{lem:match:integral-flow}
Let $G_0$ be any abelian group.  Assign a weight in $G_0$ to every
selected short occurrence, give designated mates opposite weights,
and suppose the sum of incoming weights equals the sum of outgoing
weights at every grade.  Then every weight is zero.
\end{lemma}
\begin{proof}
At a double grade a nonzero incoming occurrence forces its
unique outgoing occurrence to exist and have the same weight,
and conversely. A singleton has no paired occurrence. Following
these unique continuations partitions the nonzero occurrences
into elementary paths whose endpoints are triple grades and
whose internal vertices are double grades. They terminate
because every occurrence strictly increases in a finite poset.
Each path has a single nonzero weight, and two paths cannot
share an internal double grade. Write $s(P),t(P),w(P)$ for the
source, target and common weight of an elementary path $P$.

Let $\mathcal T$ be the totally ordered set of all triple
grades. For $v\in\mathcal T$, let $I(v)$ and $O(v)$ be the
sums of the elementary-path weights ending and beginning at
$v$. Conservation gives $I(v)=O(v)$. Sum conservation over
all triple grades strictly earlier than $v$. Paths internal to
this initial segment cancel; the remaining ones either end at
$v$ or strictly cross it. Thus
\begin{equation}\label{eq:match:strict-cut}
 \sum_{P:\ s(P)<v<t(P)}w(P)=-I(v)=-O(v).
\end{equation}
This identity uses only addition and cancellation in $G_0$.

If an elementary path of length at least two strictly crosses
$v$, some internal double grade is incomparable with $v$.
Indeed, otherwise the path has consecutive grades $x<v<y$;
H3 would force $x,y$ to be triples, which is impossible for
an edge on a path whose internal vertices are doubles.
By the full H4, at most one grade in any one triple can be
crossed by any such long path. Consequently, if two grades
of a triple have nonzero outgoing totals, at least one of
them is crossed by a nonzero direct occurrence, by
\eqref{eq:match:strict-cut}.

Assume the flow nonzero. Fix once and for all the earliest
triple grade $c_*$ having a nonzero outgoing occurrence.
The fixed prefix property is
\begin{equation}\label{eq:match:fixed-zero-prefix}
 x\in\mathcal T, x<c_*\quad\Longrightarrow\quad
 \text{every outgoing occurrence at }x\text{ has weight zero}.
\end{equation}
No nonzero elementary path ends at $c_*$, since its source
would be an earlier triple grade. Thus $I(c_*)=0$. Conservation
and H2 force two outgoing weights $n,-n$ with $n\ne0$.
Their mates have different sources in the same triple, and
neither source precedes $c_*$. Hence this triple is
$C=(c_1<c_2<c_3)$ with $c_*=c_1$, and the mate sources are
$c_2,c_3$. The two pairs exhaust its outgoing pair budget.
Each of $c_2,c_3$ has exactly one outgoing occurrence of
nonzero weight.

Some nonzero direct occurrence $\alpha:u\to w$ strictly
crosses $v=c_2$ or $c_3$. Apply the synchronized H3 replacement
\[
 x_0=u\to\cdots\to x_m=w,
 \qquad y_0\to\cdots\to y_m,
 \qquad x_h=v\quad(0<h<m).
\]
The main path at $v$ must use its unique outgoing occurrence.
Its designated mate starts at $c_1$; synchronization gives
$y_h=c_*$. Therefore $y_0<c_*$. The first companion edge
has weight zero by \eqref{eq:match:fixed-zero-prefix}, and
its designated mate, the first main edge, also has weight zero.
The two source grades of the nonzero direct weak pair are
both at least $c_*$. H3 identifies $y_0$ with their remaining
third source grade. We have obtained a triple
$B=(b_1<b_2<b_3)$ with
\begin{equation}\label{eq:match:descending-configuration}
 \begin{gathered}
 b_1<c_*\le b_2<b_3,\\
 \text{a zero strong pair starts at }\{b_1,b_i\},
       \quad i\in\{2,3\},\\
 \text{a nonzero weak pair starts at }\{b_2,b_3\}.
 \end{gathered}
\end{equation}
Call this a witness. Its two pairs are distinct and exhaust
the outgoing pair budget.

Choose a witness whose first grade $b_1$ is earliest in
$\mathcal T$. Let $j$ be the other element of $\{2,3\}$.
Both $b_2,b_3$ have nonzero outgoing totals: each has one
nonzero weak contribution and at most one zero strong
contribution. Thus a nonzero direct occurrence crosses one
of these two grades. It cannot cross $b_j$, whose only
outgoing occurrence is weak, since H3 requires a strong
outgoing edge in its replacement path. It crosses $b_i$.
The replacement there uses the witness's strong occurrence,
whose mate starts at $b_1$. Its synchronized companion
therefore starts at a triple grade $a_*<b_1<c_*$. By the
same fixed prefix \eqref{eq:match:fixed-zero-prefix}, the
first companion edge and its first main mate have weight
zero. The two sources of the new nonzero direct pair are
still at least $c_*$. H3 supplies their third source $a_*$,
so they form another witness with first grade earlier than
$b_1$, a contradiction.

Every weight is therefore zero.
\end{proof}

Let $\mathcal P$ be the finite set of all grades, and let $\mathcal Q$
be the set of selected short pairs.  Define the integer map
\begin{equation}\label{eq:match:integer-map}
 M:\mathbb Z^{\mathcal P}\longrightarrow\mathbb Z^{\mathcal Q},
 \qquad
 M_{j\bullet}=e_{p_1}-e_{q_1}-e_{p_2}+e_{q_2}
\end{equation}
for the pair $j=(p_1\to q_1,p_2\to q_2)$, where $e_p$ is the
standard row vector indexed by grade $p$. In particular an own
short pair has the row $(1,-2,1)$ on its triple.

\begin{corollary}\label{cor:match:integer-right-inverse}
The map $M$ is surjective over $\mathbb Z$.  It has an integer right
inverse $B$, with $MB=I_{\mathcal Q}$.
\end{corollary}
\begin{proof}
Take the abelian group $G_0=\coker M$.  Let $z_j$ be the
image of its $j$th standard generator.  Give the first occurrence
of pair $j$ weight $z_j$ and the second weight $-z_j$.  The equation
that the quotient map kills each column of $M$ is exactly the
conservation law at that grade.  Lemma~\ref{lem:match:integral-flow}
gives $z_j=0$ for every $j$, so the cokernel is zero.  For each
standard basis vector of the free target choose an integral
preimage and make it a column of $B$.
\end{proof}

Write selected short double $j$ as
\[
 E_{q_1p_1}+\lambda_jE_{q_2p_2},\qquad\lambda_j\in D^\times.
\]
Under the active diagonal change of grade coordinates
$T=\operatorname{diag}(x_v)$, followed by normalization of its
first coefficient, its second coefficient becomes
\[
 \lambda'_j=\lambda_j\prod_vx_v^{M_{jv}}.
\]
Choose
\begin{equation}\label{eq:match:Laurent-normalization}
 x_v=\prod_{j\in\mathcal Q}\lambda_j^{-B_{vj}}.
\end{equation}
Then every $\lambda'_j$ is one.  These are Laurent monomials with
integral exponents. Every retained long
thin direction is an actual product of normalized strong short
ones by Lemma~\ref{lem:match:thin-products}. For such a product
with two surviving coordinate paths, its integer row is the sum of the rows of its factors:
every intermediate grade occurs once with each sign and cancels.
Thus long directions add no independent integral constraint.
Each surviving coordinate path is a product of ones, so its two
normalized coefficients are also one.  The omitted third direction of a
plane is a constant linear combination and can have coefficient
$-1$.

An own tied direction $N=E_{21}+E_{32}$ may be long.  Its equality
of adjacent coefficients then follows from its actual short
factorization, without adding its row to $M$.  In every tied
corner the change therefore satisfies
\[
 x_2/x_1=x_3/x_2=r\in D^\times.
\]
It sends \eqref{eq:match:derivative-corner} to the same form with
$\delta'=r\delta$.  This remains a $k$-derivation even when
$\delta(r)\ne0$. Ordinary conjugation of the represented action
replaces the functor, using the diagonal block $T_X$ on $V(X)$, by
\[
 V^T(f)=T_YV(f)T_X^{-1},\qquad u\longmapsto T_Xu.
\]
All original pairs $(s,f)$ and their compositions are unchanged.
This is an equivalence preserving the entire ordinary endomorphism
ring.

After this coordinate change the selected radical basis matrices
and primitive identity matrices have entries in the prime field.
The matrices are linearly independent over $D$, so some coordinate
minor is nonzero in the actual characteristic.  Every product is
again a prime-field matrix.  Solving for its unique basis
coefficients with that minor shows that the multiplication
coefficients also belong to the prime field.

\subsection{The constant matrix category and its common nilpotent ideal}

Let $\mathcal I$ index the tied length-three corners, including
those with $\delta_i=0$.  Enlarge each such own action to
\begin{equation}\label{eq:match:widened-corner}
 \widehat R_i=
 \{aI_3+uE_{21}+vE_{32}+wE_{31}:a,u,v,w\in D\},
\end{equation}
and keep every other own action and every entire cross image.
Denote the resulting matrix algebra by $\widehat\Gamma$.
The added adjacent operations on a cross image move each
coefficient strictly down or left.  Strict saturation therefore
keeps every such product inside the original cross image.
In a tied corner, direct multiplication gives
\begin{align}
 &(aI+uE_{21}+vE_{32}+wE_{31})(bN+cE_{31})
       =abN+(ac+vb)E_{31},\label{eq:match:conductor-left}\\
 &(bN+cE_{31})(aI+uE_{21}+vE_{32}+wE_{31})
       =abN+(ac+bu)E_{31}.\label{eq:match:conductor-right}
\end{align}
Products of cross maps returning to an own corner already belonged
to the original radical. These facts show that $\widehat\Gamma$
is a subalgebra of the matrix algebra and that $J$ is its
two-sided ideal.
Its multiplication and exponent $q_J$ are unchanged.

For $i\in\mathcal I$, define the global map, zero on all other
primitive blocks, by
\begin{equation}\label{eq:match:dual-number-map}
 q_i:\widehat\Gamma\longrightarrow D[\varepsilon]/(\varepsilon^2),
 \qquad
 q_i(aI+uE_{21}+vE_{32}+wE_{31})=a+(v-u)\varepsilon.
\end{equation}
It is a unital algebra map. For factors with coordinates
$(a,u,v,w)$ and $(x,u',v',w')$, the difference coefficient of
their product is $(v-u)x+a(v'-u')$; cross return
products have tied adjacent coefficients and map to zero.
Replacing the coordinates by multiplicity matrices
$A,U,V,X,U',V'$ gives, with the order of factors retained,
\[
 (V-U)X+A(V'-U').
\]
Write $q_i=\pi_i+\beta_i\varepsilon$.  Thus $\pi_i$ is the
primitive residue map and $\beta_i$ is a derivation into the
one-dimensional bimodule on which both actions are $\pi_i$.

Together with the residue maps at the unchanged corners, these
maps give
\begin{equation}\label{eq:match:common-ideal}
 \widehat\Gamma/J\cong
 \prod_{i\in\mathcal I}D[\varepsilon]/(\varepsilon^2)
 \times\prod_{i\notin\mathcal I}D.
\end{equation}
The second product runs over the other live corners.
In particular $(J(\widehat\Gamma))^2\subseteq J$ and
$J(\widehat\Gamma)^{2q_J}=0$.  The old radical $J$ is a common
nilpotent ideal; it is generally smaller than
$J(\widehat\Gamma)$. The original effective algebra is
the simultaneous pullback
\begin{equation}\label{eq:match:pullback}
 \Gamma=
 \{f\in\widehat\Gamma:
   \beta_i(f)+\delta_i(\pi_i(f))=0
                      \text{ for all }i\in\mathcal I\}.
\end{equation}
This follows from $v-u=-\delta_i(a)$ in each tied own corner.
It holds entry by entry in every amplified rectangular Hom,
and imposes no relation between distinct cross images.

Choose an algebraic closure $k_0$ of the prime field inside
$k$.  It exists because $k$ is separably closed.  The
normalized radical matrices, the primitive identities, and the
new $E_{32}$ matrices have prime-field entries.  Their
multiplication, proved above to remain inside their span, has
prime-field coefficients by the nonzero-minor argument.
They therefore define a finite-dimensional split basic
$k_0$-algebra $\widehat\Gamma_0$ whose scalar extension to $D$ is
$\widehat\Gamma$.  The grade space and its actual matrix action
give a finite left $\widehat\Gamma_0$-module $F_0$ with
$F_0\otimes_{k_0}D=V(G)$ after the coordinate change.  The maps
$\pi_i,\beta_i,q_i$ have the same $k_0$-models.  For example the
original tied radical has the constant basis $N,E_{31}$ and the
widening adds $E_{32}$. All $\delta_i$ vanish on
$k$, and in particular on $k_0$.

\begin{proposition}[Equivalence with the complete connection category]
\label{prop:match:connections}
There are finite constant data $B_0,M_0,\beta$ over the
algebraically closed field $k_0$, central bimodule elements
$\omega_i\in M_0$, and $k$-derivations $\delta_i$ of $D$
such that the entire effective raw-frame category is equivalent
to the twisted connection category for
\begin{equation}\label{eq:match:twisted-derivation}
 \theta=\beta_D+\sum_{i\in\mathcal I}\omega_i\delta_i.
\end{equation}
The equivalence preserves every rectangular Hom and each whole
ordinary endomorphism ring.
\end{proposition}
\begin{proof}
Set
\[
 B_0=\widehat\Gamma_0\times k_0,
 \qquad M_0=F_0\oplus\bigoplus_{i\in\mathcal I}k_0\omega_i.
\]
The last factor of $B_0$ is the source vertex. Extend $\pi_i$ and
$\beta_i$ to $B_0$ by zero on this factor. On $F_0$ the target
algebra acts on the left and the source field on the right; the
other two actions vanish.  On $k_0\omega_i$ both actions are via
$\pi_i$, and the source vertex acts by zero.  Consequently
$b\omega_i=\omega_i b=\pi_i(b)\omega_i$ for every $b\in B_0$:
these are central elements of the bimodule.  Define the constant
derivation by
\[
 \beta(b)=\sum_i\beta_i(b)\omega_i.
\]
The Leibniz identity follows from the dual-number maps.  Extend
these data to $D$.  Coefficientwise $\delta_i$ in the constant
basis is a derivation; multiplication by $\omega_i$ extracts
$\pi_i$, so its contribution is
$\delta_i(\pi_i(b))\omega_i$.  This proves that
\eqref{eq:match:twisted-derivation} is a derivation.

Use finite right projectives as in Section~\ref{sec:connections}.
Each primitive idempotent of $B_0$ is killed by $\theta$.  A
standard underlying projective therefore has precisely source
dimension $c$ and target multiplicities $n_i$.
Put $F=F_0\otimes_{k_0}D$ and
$P_{\rm tar}=\bigoplus_i(e_i\widehat\Gamma)^{n_i}$, where $e_i$
is the primitive idempotent corresponding to $X_i$. Define
\[
 \mathcal V(P_{\rm tar})
   =P_{\rm tar}\otimes_{\widehat\Gamma}F,\qquad
 \mathcal V(f)=f\otimes1_F.
\]
The total projective is $P_{\rm tar}\oplus D^c$ over
$\widehat\Gamma\times D$. Tensor evaluation identifies
$\mathcal V(P_{\rm tar})$ with the sum of its target grade spaces.
Its arbitrary
connection matrix has exactly the variables
\[
 u:D^c\longrightarrow\mathcal V(P_{\rm tar}),
 \qquad T_i\in\Mat_{n_i}(D)\quad(i\in\mathcal I).
\]
Indeed the $F_0$ component is supported from the source vertex to
the target value, and each $\omega_i$ component is supported at
the residue of its one target vertex.  There are no other
components of $M_0$.  The complete underlying rectangular map is
a pair $(f,s)$ with $f$ any map over $\widehat\Gamma$ and $s$ any
source matrix. Its horizontal equations, obtained from
\eqref{conn:horizontal}, are
\begin{align}
 \mathcal V(f)u&=u's,\label{eq:match:connection-fibre}\\
 \beta_i(f)+\delta_i(\pi_i(f))
   +\pi_i(f)T_i-T'_i\pi_i(f)&=0
            \qquad(i\in\mathcal I).\label{eq:match:connection-head}
\end{align}
Thus the zero slice $T_i=0$ has precisely the original full Hom
condition \eqref{eq:match:pullback} and the original frame square.

It remains to put every object and every rectangular map on this
slice.  In tied corner $i$ put $a_i=E_{32}$.  These actual elements
of $\widehat\Gamma$ satisfy $a_ia_j=0$ for all $i,j$, and
$q_j(a_i)=\delta_{ij}\varepsilon$, where $\delta_{ij}$ is the
Kronecker delta. For $T=(T_i)_{i\in\mathcal I}$, regard $T_i a_i$
as the corresponding diagonal multiplicity block and set
\[
 n(T)=\sum_iT_i a_i,\qquad g_T=1-n(T),\qquad
 g_T^{-1}=1+n(T).
\]
The equality $n(T)^2=0$ holds for arbitrary multiplicity matrices $T_i$.
One has
\[
 \pi_i(g_T)=I_{n_i},
 \qquad \beta_i(g_T)=-T_i,
 \qquad \delta_i(\pi_i(g_T))=0.
\]
Equations \eqref{eq:match:connection-fibre} and
\eqref{eq:match:connection-head} therefore make $(g_T,1)$ an
actual connection isomorphism
\begin{equation}\label{eq:match:zero-slice-gauge}
 (u,T)\longrightarrow(\mathcal V(g_T)u,0).
\end{equation}

For any rectangular horizontal $f:(u,T)\to(u',T')$ put
$f_0=g_{T'}fg_T^{-1}$. Writing $n=n(T)$, $n'=n(T')$ gives
\begin{equation}\label{eq:match:full-gauge-rectangle}
 f_0=(1-n')f(1+n)=f+fn-n'f-n'fn.
\end{equation}
The last term is retained for arbitrary rectangles; $n^2=(n')^2=0$
does not make $n'fn$ zero. Applying the algebra map $q_i$
entrywise gives
\begin{align*}
 q_i(f_0)
 &=\pi_i(f)+
   [\beta_i(f)+\pi_i(f)T_i-T'_i\pi_i(f)]\varepsilon\\
 &=\pi_i(f)-\delta_i(\pi_i(f))\varepsilon.
\end{align*}
Thus $f_0$ is exactly an original pullback morphism.  The fibre
equation becomes
\[
 \mathcal V(f_0)\mathcal V(g_T)u=\mathcal V(g_{T'})u's.
\]
Conversely conjugation by $g_{T'}^{-1}$ and $g_T$ carries every
original rectangular morphism to a unique horizontal one, by the
same displayed equality in reverse.  The source matrix is
unchanged.  In a composition the middle $g$ and $g^{-1}$ cancel,
so these bijections respect the ordinary multiplication of
endomorphisms.

Finally each primitive corner of $\widehat\Gamma$ is local by
\eqref{eq:match:common-ideal}, and its primitive idempotents,
together with the source idempotent, form a complete set.  Every
finite right projective is isomorphic to a sum of these standard
ones.  Their idempotents are $\theta$-constant.  The connection
category and the original frame category both contain the actual
splittings of all horizontal idempotents.  The equivalence on
standard projective shapes just proved therefore includes all
finite projectives and all their connection summands.  In
particular it is full and essentially surjective on the entire
categories, and
\[
 \End_{\rm conn}(u,T)\cong
 \End_{\rm frame}(\mathcal V(g_T)u)
\]
as endomorphism rings.

Perform the same construction over $k_0$, with coefficient
derivations absent. The constant zero-loop algebra is
\[
 \Gamma_0=\{b\in\widehat\Gamma_0:
                 \beta_i(b)=0\text{ for every }i\}.
\]
It has the same complete primitive identities and the constant
radical basis already constructed. The source-free coefficient
category is $\proj\Gamma_0$, with fibre functor
$P\mapsto P\otimes_{\Gamma_0}F_0$. Its entire raw-map category
is the zero-loop slice, and the same gauges $1-\sum_iT_ia_i$
identify it with $\Conn(B_0,M_0,\beta)$. Each source dimension
and each lower primitive multiplicity is unchanged. Thus this
specific constant category satisfies the first-family property
of Lemma~\ref{conn:raw-first-family}.
\end{proof}

\begin{theorem}[The matched case]\label{thm:matched}
Assume the hypotheses of Theorem~\ref{thm:subspaces}, and suppose
that every live indecomposable $X\in\mathcal C$ has
\[
 \End_{\mathcal C}(X)/J(\End_{\mathcal C}(X))\cong_k D.
\]
Then both $\mathcal S(\mathcal C,V)$ and
$\mathcal F(\mathcal C,V)$ have finite representation type.  Every indecomposable raw
frame other than an old zero-fibre pure target has residue field
exactly $D$ as a $k$-field.  The zero-fibre pure targets retain
their original residue fields.  In particular, if every original
lower indecomposable, including every zero-fibre one, has residue
$D$, then every indecomposable in the entire resulting category
has residue $D$.
\end{theorem}
\begin{proof}
The hypothesis $\NF$ supplies all capacity arguments above.
If every fibre is zero, every object is a direct sum of old pure
targets and pure sources, and the assertion follows. Otherwise
split the zero-fibre pure targets and take the complete faithful
action quotient. Its full nilpotent comparison preserves $\NF$,
all ordinary isomorphism classes, and all primitive residues.
The own forms, the full cross images, the support restrictions,
and the integer normalization construct the constant data of
Proposition~\ref{prop:match:connections}.

The equivalence in that proposition preserves projective shapes,
so the complete twisted connection category satisfies $\NF$.
Its constant zero-loop category is the raw-map category of the
finite coefficient category described at the end of that proof.
Lemma~\ref{conn:raw-first-family} supplies its fixed-shape
first-family property. The hypotheses of
Theorem~\ref{thm:twisted-connections} are therefore all satisfied:
the constant field is algebraically closed, the constant data
are finite dimensional, the coefficient derivations are
$k$-linear on the finite purely inseparable extension $D$,
and all projectives and all horizontal maps are retained.
That theorem proves finite type and residue field exactly $D$
for every indecomposable in the effective live raw category.

The full nilpotent comparison returns the same isomorphism
classes and primitive residues to the original live category.
The pure source $(D,0,0)$ has endomorphism ring $D$. The
finitely many old zero-fibre pure targets retain their complete
original endomorphism rings and their original residues.
Adding those objects gives every raw frame by the actual
splittings above. Restricting to monic frames proves the
subspace assertion and the last statement on residue fields.
\end{proof}

\section{The mixed cases}\label{sec:mixed}

We retain the notation of Section~\ref{sec:subspaces} and assume
$\NF$: there are finitely many ordinary raw-frame isomorphism classes
at every source dimension and lower multiplicity vector.  All
intermediate finiteness assertions below concern these actual shapes.
Initially separate the zero-fibre coefficient objects and take the
whole action quotient.  Its kernel lies in the radical of the fixed
finite coefficient category, so a single power kills all its
rectangular multiplicity matrices.  The comparison on raw frames is
full, and units and idempotents lift by
Lemma~\ref{lem:nilpotent-comparison}.  We restore these kernels and
pure objects when returning to the original category.

A live coefficient object is \emph{matched} if its division residue is
$D$.  Let $\mathcal B$ be their full additive category.  Initially every
primitive of $\mathcal B$ has residue exactly $D$ as a $k$-field.  We use
the own actions of Lemma~\ref{lem:match:own}; in particular, a matched
fibre has at most three $D$-grades, with a common residue scalar on the
diagonal and an actual regular nilpotent radical operator.

\subsection{A terminal result for division own actions}

The first terminal case concerns entire division own actions.

\begin{proposition}[The Schurian terminal case]
\label{prop:mix:schurian}
Let $\mathcal E$ be a finite $O$-linear coefficient category, let
$S/k$ be a finite field extension, and let
$W:\mathcal E\to\modu S$ be $O$-linear, with the central action
factoring through $k$.  Suppose there are finitely many
isomorphism classes of subspaces at each fixed shape.  After splitting
the zero-fibre types, suppose every primitive corner of the whole
effective action algebra is a division ring.  Then
$\mathcal S(\mathcal E,W)$ and $\mathcal F(\mathcal E,W)$ are finite.
\end{proposition}
\begin{proof}
Choose a basic generator $G=\bigoplus_{i=1}^tG_i$ of the active
category and put
\[
 E_0=\End_{\mathcal E}(G),\qquad
 I=\ker(E_0\longrightarrow\End_S W(G)),\qquad
 \Lambda=E_0/I,\qquad V=W(G).
\]
In each active local corner the kernel is proper, and therefore
radical.  All off-diagonal entries between different primitive types
are radical as well.  Thus $I\subseteq J(E_0)$, and $I^r=0$ for a
fixed $r$.  This same exponent kills its rectangular multiplicity
matrices.  The quotient on raw frames is full, since the frame square
depends only on the action on $W$.  Its whole endomorphism kernel is
nilpotent; units and idempotents lift, and different primitive types
do not become isomorphic.  We may work with $\Lambda$, recomputing
all dimensions in this effective algebra.  By assumption its entire
primitive corners are division rings.

Set
\begin{equation}\label{eq:mix:peak-ring}
 A=\Lambda^{\op},\qquad N=\Hom_S(V,S),\qquad
 \Gamma=\begin{pmatrix}A&N\\0&S\end{pmatrix},
 \qquad a^{\op}\phi=\phi\circ a.
\end{equation}
The left $A$-module $N$ is faithful.  Indeed, for $a\ne0$ choose
$v$ with $av\ne0$, and then an $S$-functional $\phi$ with
$\phi(av)\ne0$.  Each primitive component $e_iN$ is nonzero.
Let $e_*$ denote the last idempotent of $\Gamma$.  If a nonzero
element of a right ideal has nonzero $A$-component $a$, multiplication
by a suitable off-diagonal element produces a nonzero element of
$\Gamma e_*$.  An element with zero $A$-component already belongs
to $\Gamma e_*$.  Hence this last column is an essential right
ideal.  As a right module it is a finite direct sum of copies of the
simple projective $e_*\Gamma=S$.  Consequently
\[
 \soc(\Gamma_\Gamma)=\Gamma e_*.
\]
Thus $\Gamma$ is right peak.  Its primitive own corners are division
rings, so it is Schurian; its semisimple quotient has one division
factor for each primitive type, so it is basic.  It is Artinian and
PI because it is finite-dimensional over the central field
$k$.  These verifications apply over the possibly imperfect
field $k$.

For lower multiplicities $n=(n_i)$ and source dimension $m$, the
raw-frame space is the affine $k$-space
\[
 \mathcal X(n,m)=
 \Hom_S\left(S^m,W\left(\bigoplus_iG_i^{n_i}\right)\right).
\]
Source-kernel splitting shows that the fixed-shape hypothesis gives
finitely many rational orbits in this space.  The acting group is the
entire effective automorphism group times $\operatorname{GL}_m(S)$.
It is open in the corresponding endomorphism spaces.  Simultaneous
$k^\times$-scalars act trivially.  Lemma~\ref{lem:orbit-dimension} therefore gives, for every
nonzero nonnegative integral shape,
\begin{equation}\label{eq:mix:dimension-form}
 \dim_k\End_{\mathrm{eff}}\left(\bigoplus_iG_i^{n_i}\right)
 +m^2\dim_k S
 -m\sum_i n_i\dim_k W(G_i)\geq1.
\end{equation}
Equivalently, finitely many orbit
closures cover the dense affine $k$-points, so one orbit map is
dominant; its fibres contain the common scalar group.

Write
\[
 F_i=e_iAe_i,\quad f_i=\dim_k F_i,\quad
 f_*=\dim_k S,\quad
 d_{ij}=\dim_{F_j}(e_iAe_j),\quad
 d_{i*}=\dim_S(e_iN).
\]
The dimensions are right dimensions, so
$d_{ij}f_j=\dim_k(e_iAe_j)$ and
$d_{i*}f_*=\dim_k W(G_i)$.  If $d'_{ij}$ and
$d'_{i*}$ denote the corresponding left $F_i$-dimensions,
then the required symmetrizing equalities are
\[
 d_{ij}f_j=f_i d'_{ij},\qquad d_{i*}f_*=f_i d'_{i*}.
\]
The sum of all ordered block dimensions is unchanged by
passing to $A=\Lambda^{\op}$.  Thus the form in
\eqref{eq:mix:dimension-form} is exactly
\begin{equation}\label{eq:mix:KS-form}
 q(n,m)=\sum_i f_i n_i^2+f_*m^2
       +\sum_{i\ne j}d_{ij}f_j n_i n_j
       -\sum_i d_{i*}f_*n_i m.
\end{equation}
The positive cross sum is over \emph{all ordered pairs} $i\ne j$.
Formula~\eqref{eq:mix:dimension-form}
says that \eqref{eq:mix:KS-form} is weakly positive.  The implication
$(e)\Rightarrow(a)$ of Klemp--Simson's Theorem~A
\cite{KlempSimson1990}, for basic Artinian Schurian right-peak
PI-rings, gives finite socle-projective type for $\Gamma$.  Its
hypotheses are the ring properties verified above.

We give the full return to the frame category.  For an effective
coefficient object $X$, put
\[
 P_X=\Hom(X,G),\qquad p\cdot a^{\op}=a\circ p.
\]
This is a finite right projective $A$-module, and evaluation gives
the natural isomorphism
\begin{equation}\label{eq:mix:dual-evaluation}
 P_X\otimes_A N\xrightarrow{\ \sim\ }\Hom_S(W(X),S),
 \qquad p\otimes\phi\longmapsto\phi\circ W(p).
\end{equation}
It is an isomorphism on $G$, hence on finite sums and actual
summands.  A raw frame $u:U\to W(X)$ dualizes to the right
$\Gamma$-module
\[
 (P_X,U^*,u^*:P_X\otimes_A N\longrightarrow U^*).
\]
These are exactly the prinjective modules, meaning those whose
$A$-component is projective.  Every ordinary square is dualized to
the complete module square.  Thus this is an anti-equivalence, and
the ordinary endomorphism ring is replaced only by its opposite.

Let $(P,Y,g)$ be any prinjective module, and form the adjoint and
its image
\[
 \overline g:P\longrightarrow\Hom_S(N,Y),\qquad
 Z=\im\overline g.
\]
The module $(Z,Y,\mathrm{ev})$ is socle-projective: its adjoint is
injective, so a nonzero submodule with zero peak component cannot
exist.  Let $c:Q\twoheadrightarrow Z$ be a projective cover.
The epimorphism $P\twoheadrightarrow Z$ lifts to $l:P\to Q$.
Since $\im l+\ker c=Q$ and $\ker c$ is superfluous, $l$ is
surjective.  Projectivity of $Q$ splits it, and gives the actual
decomposition
\begin{equation}\label{eq:mix:prinjective-splitting}
 (P,Y,g)\cong
 (Q,Y,\mathrm{ev}\circ(c\otimes1))\oplus(P_0,0,0).
\end{equation}
The first summand is determined, up to isomorphism, by
$(Z,Y,\mathrm{ev})$, because projective covers are unique and
respect direct sums.  A finite socle-projective generator therefore
gives a finite prinjective generator after adjoining the finitely
many pure top projectives $(P_0,0,0)$.

The adjustment to the image is full on all rectangular morphisms.
Indeed a map of the image triples lifts through $P'\twoheadrightarrow
Z'$ by projectivity of $P$, and its peak component is unchanged.
Its kernel consists exactly of maps $(a,0)$ satisfying
$\overline g'a=0$.  Such a map factors through $(P,0,0)$ by
$(1_P,0)$ followed by $(a,0)$; the converse follows from the
triple equation.  On the subcategory without pure top summands this
finite pure-object ideal is uniformly nilpotent by
Lemma~\ref{lem:finite-object-ideal}.  Equivalently, on minimal covers
$a(P)\subseteq P'J(A)$, and any product of $q$ such maps is zero when
$J(A)^q=0$.  Thus the comparison lifts actual decompositions and
retains the ordinary morphisms in its kernel.  The pure peak
$(0,S,0)$ corresponds instead to the pure source of raw frames.
Lifting through the original whole action quotient and restoring the
finite zero-fibre pure targets proves both assertions.
\end{proof}

\subsection{Unmatched fields and independent mixed rectangles}

\begin{lemma}\label{lem:mix:unmatched}
For each unmatched live coefficient object its entire effective
own ring is a field $L$, its fibre is $F=LD$, and precisely one of
the following occurs:
\[
 \begin{array}{c|c|c|c}
 &\text{characteristic}&\text{field relation}&\text{fibre and own ring}\\
 \hline
 \mathrm{UP}&p=2\text{ or }3&D\subset F, [F:D]=p&F_D, F\\
 \mathrm{DOWN}&p=2\text{ or }3&L\subset D, [D:L]=p&D_D, L.
 \end{array}
\]
In every characteristic other than $2$ and $3$ all live objects
are matched.
\end{lemma}
\begin{proof}
With the notation of Lemma~\ref{lem:match:capacity}, put
$v=[F:L][F:D]$.  Since $L\ne D$, $v\geq2$.  The repeated-grade
inequality $tv<4$ forces $t=1$.  The own radical kills the unique
simple bimodule, and faithfulness makes that radical zero.  Thus
the whole own ring is $L$ and the fibre is $F$.  The integer $v$
is a power of the characteristic and satisfies $1<v<4$, so it is
$2$ or $3$.  The two degrees $[F:L]$ and $[F:D]$ are powers of the same
positive characteristic $p$ of the original residue field $k$.
Their prime product therefore makes one of them one.  Accordingly
$F=L$ or $F=D$, giving the displayed alternatives.  In characteristic
zero finite purely inseparable extensions are trivial.  In particular
quadratic and cubic unmatched objects cannot occur together in this
one problem; the characteristic is common to every primitive.
\end{proof}

\begin{lemma}[All mixed rectangles]\label{lem:mix:rectangles}
Let $U$ be unmatched and $B$ matched, with fibre $D^r$ in its
ordered radical basis, $1\leq r\leq3$.  The whole image of
$\Hom(U,B)$ is a terminal sequence of rows, each of which is the
entire $D$-linear space from $V(U)$ to $D$, independently of all
other rows.  The whole image of $\Hom(B,U)$ is an initial sequence
of columns, each the entire space from $D$ to $V(U)$,
independently of all other columns.  Empty sequences are allowed.
The assertions hold as full rectangles at all multiplicities.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:match:own}, the actual own action of $B$
contains $N_r=\sum E_{i+1,i}$ and has actual lifts of every
$a\in D$ whose only additional entries are strictly lower
triangular.  This includes the derivation form
\eqref{eq:match:derivative-corner}.

In the UP case choose a nonzero $D$-functional $\tau:F\to D$.
The pairing $(x,y)\mapsto\tau(xy)$ is nondegenerate: for
$x\ne0$, choose $z$ with $\tau(z)\ne0$ and take $y=x^{-1}z$.
Thus $\Hom_D(F,D)$ is a one-dimensional right $F$-space.
The cross image into $B$ is consequently an $F$-subspace of
$F^r$ invariant under $N_r$.  This cyclic $F[t]$-module is
$F[t]/(t^r)$, whose submodules are the ideals $(t^j)$.
These are exactly the terminal coordinate spaces.  In particular
every retained row can be prescribed independently as any
$D$-functional.  On the reverse image left $F$-multiplication
and right multiplication by $N_r$ give, in the same way, all
independent initial columns.

In the DOWN case the image into $B$ is initially only an
$L$-subspace $H\subseteq D^r$.  Choose its first possible
nonzero position $k$ and a vector with coefficient $\lambda\ne0$
there.  Applying $N_r^{r-k}$ gives $\lambda e_r$.  Actual
residue lifts fill $De_r$.  Suppose that all positions after $j$
have already been filled independently.  The vector
$N_r^{j-k}h$ has leading term $\lambda e_j$; subtract its later
coordinates to obtain that term alone.  An actual lift of $a$
then gives $a\lambda e_j$ plus later terms, which can again be
subtracted.  This fills $De_j$.  Descending induction gives the
entire terminal space.  For the reverse image the row-vector
calculation with right multiplication by $N_r$ moves the leading
position to the left.  Starting at the leftmost position and
subtracting the already filled earlier terms gives the entire
initial space.  The possible derivation term is among those
removable strict terms.  Putting these actual maps independently
in each multiplicity entry proves every asserted rectangle.
\end{proof}

We record a useful nonvanishing argument.  If $H_{ji}$ is a
nonzero complete image between unmatched objects, then
\begin{equation}\label{eq:mix:span-kernel}
 \sum_{h\in H_{ji}}\im h=V(U_j),\qquad
 \bigcap_{h\in H_{ji}}\ker h=0.
\end{equation}
The sum and intersection are respectively nonzero and proper
subbimodules of the simple endpoint bimodules.  Therefore two
composable nonzero images have a nonzero product space.  The
argument applies successively to those product spaces, which
retain the endpoint field actions.

For later use, the nonzero unmatched banks form a total order in
either of the two possible characteristics.  Their pairwise valuation
sum is $4$ or $6$, so Lemma~\ref{lem:match:zero-cross} supplies at least
one direction.  Successive use of \eqref{eq:mix:span-kernel} shows
that every composable sequence of nonzero banks has nonzero product
space.  A cycle would give a nonzero radical product in an unmatched
own division corner.  Thus there is exactly one direction between
each pair, and nonzero products make this relation transitive.

\begin{proposition}[The cubic case]\label{prop:mix:cubic}
Theorem~\ref{thm:subspaces} holds in characteristic $3$.
\end{proposition}
\begin{proof}
Write the unmatched objects in the order just obtained as
$U_1,\ldots,U_s$.  Fix a matched grade $q$.  Its valuation is $1$,
whereas an unmatched fibre has valuation $3$.  If both mixed
coefficient directions vanished, put arbitrary frames into this
grade and the unmatched fibre and zero into the other matched rows.
Every ordinary isomorphism would satisfy the two-head equations of
Lemma~\ref{lem:match:zero-cross}; the omitted output rows can only
add equations.  The valuation sum $4$ excludes this possibility.

Both directions cannot be nonzero either.  The independent
rectangles of Lemma~\ref{lem:mix:rectangles} would then contain
$x\mapsto e_q\phi(x)$ and $e_q\mapsto v$, zero on all other matched
grades, with $\phi\ne0$ and $v\ne0$.  Their product is the nonzero
map $x\mapsto v\phi(x)$ in the unmatched own corner, although it
factors through the different matched primitive and is radical.
This contradicts the division own ring.

The incoming unmatched sites form an initial segment: if $U_j\to q$
and $i<j$, choose a nonzero map $U_i\to U_j$ and a functional in the
full bank $U_j\to q$ nonzero on its image.  Their composite is a
nonzero coefficient $U_i\to q$.  Similarly, choosing a vector
outside the kernel of a nonzero $U_i\to U_j$ shows that the outgoing
sites form a final segment.  Hence a unique threshold $t(q)$ satisfies
\[
 U_i\longrightarrow q\quad(i\leq t(q)),\qquad
 q\longrightarrow U_i\quad(i>t(q)).
\]
Order the rows by placing the grades of threshold zero first, then
$U_1$, then the grades of threshold one, then $U_2$, and so on.  Each
unmatched row is its whole amplified fibre; each matched row is its
whole grade multiplicity space.  The order within a set of equal
threshold is arbitrary.  Every forward pair from different groups
has the full independent $D$-rectangle.  This construction imposes
no order on maps between matched carriers or on maps within either
group.

Split the source kernel of a raw frame.  For the resulting monic
frame, write its rows as $f_i:U\to V_i$, and choose
\[
 K_0=U,\qquad K_i=\bigcap_{h\leq i}\ker f_h,
 \qquad K_{i-1}=L_i\oplus K_i.
\]
Then $U=\bigoplus_iL_i$, $f_i|_{L_i}$ is injective, and
$f_i(L_h)=0$ for $h>i$.  Put all matched whole carriers in one group
and all unmatched whole carriers in the other.

Process target rows $j$ increasingly.  In row $j$, process earlier
rows $i$ from the other group in decreasing order.  Extend the
current map $f_j|_{L_i}$ along the injection $f_i|_{L_i}$ to a
$D$-map $A_{ji}:V_i\to V_j$ and use the actual mixed rectangle to
replace
\begin{equation}\label{eq:mix:cubic-row}
 f_j\longmapsto f_j-A_{ji}f_i.
\end{equation}
The lift is supported on the chosen grade and whole unmatched
fibre.  With their whole-summand projections and inclusions it is
$h=e_{\rm target}he_{\rm source}$, where the two idempotents are
orthogonal.  Thus $h^2=0$ in the actual coefficient algebra and
$(1-h)^{-1}=1+h$.

A processed row $i$ is zero on source summands of the other group
and on every later $L_h$; its restriction to $L_i$ stays injective
because earlier rows vanish there.  In the decreasing pass for
$j$, subtracting row $i$ affects only $L_h$ with $h\leq i$ in the
group of $i$.  It changes neither the source summands of the group
of $j$ nor a previously cleared $L_h$ with $h>i$.  Any affected
smaller index is processed later in that pass.  These two invariants
prove that the final frame is an actual direct sum of a matched
frame and an unmatched frame.  The target projections are sums of
whole coefficient-object identities, so no grade projection is
needed as a morphism.

The matched part is finite by Theorem~\ref{thm:matched}.  In the
unmatched part all whole effective own corners are division rings,
and its $\NF$ is inherited by taking zero multiplicities for the
matched types.  Proposition~\ref{prop:mix:schurian} makes this part
finite.  These two finite lists exhaust all objects by the actual
decomposition, with all cross morphisms still present.  There are
finitely many basic rows and ordered row pairs; multiplicities only
change their matrix sizes.  Restoring the source kernel and the
initial whole action kernel completes the proof.
\end{proof}

\subsection{Subfunctors, minimal covers, and changes of variables}

We give the categorical comparisons needed for the quadratic case.
For a finite additive $O$-linear upper category $\mathcal A$ and
an additive $O$-linear family of finite functors $H_X$ on
$\mathcal A$, write $\mathcal S_{\mathcal C}(H)$ for the category
of pairs $(X,Z)$ with $Z\subseteq H_X$ a subfunctor.  Its
morphisms are all actual $f:X\to X'$ with $H(f)Z\subseteq Z'$.
A fixed shape records the lower multiplicities
and, when necessary, the finitely many evaluation dimensions.
At fixed lower multiplicities those dimensions are bounded.

\begin{lemma}[Image transposition]\label{lem:mix:image}
Let $\mathcal A,\mathcal B$ be finite additive Karoubian Hom-finite
$O$-linear categories and let
$R:\mathcal A\times\mathcal B\to\modu O$ be additive and covariant
in both variables.  The two image presentations of an element of
$R(a,b)$ give full comparisons with the ordinary subfunctor
categories, one of them with reversed arrows.  Their exact kernels
are the two respective finite pure-object ideals.  After removal of
the corresponding pure summands each kernel is uniformly nilpotent,
independently of multiplicities.  The comparisons transport $\NF$ and
finite representation type in both directions and return actual
objects with all their ordinary morphisms.
\end{lemma}
\begin{proof}
Use the common element category $\mathcal E(R)$.  Its objects are
$(a,b,r)$, $r\in R(a,b)$, and its complete morphism equation is
\begin{equation}\label{eq:mix:element-square}
 (f,g):(a,b,r)\longrightarrow(a',b',r'),\quad
 f:a\to a',\quad g:b'\to b,\qquad
 R(f,1)r=R(1,g)r'.
\end{equation}
Composition is $(f'f,gg')$.  Splitting an idempotent pair on $a,b$
splits $r$ into its two diagonal blocks by this equation.  Hence
$\mathcal E(R)$ is Karoubian and Hom-finite, and therefore
Krull--Schmidt.

Yoneda gives the presentations
\[
 \alpha_r^{\mathcal B}:\mathcal B(b,-)\longrightarrow R(a,-),
 \qquad
 \alpha_r^{\mathcal A}:\mathcal A(a,-)\longrightarrow R(-,b).
\]
Let $\mathcal I_{\mathcal B}(R)$ have objects $(a,Q)$ with
$Q\subseteq R(a,-)$, and morphisms all ambient $f:a\to a'$ preserving
$Q$.  Define $\mathcal I_{\mathcal A}(R)$ in the other variable in
the same way.  Taking images gives
\[
 I_{\mathcal B}:\mathcal E(R)\longrightarrow\mathcal I_{\mathcal B}(R),
 \qquad
 I_{\mathcal A}:\mathcal E(R)\longrightarrow
                          \mathcal I_{\mathcal A}(R)^{\op},
\]
retaining respectively $f$ and the reversed $g$.
These image categories use ambient endpoint maps, so their
morphisms are not arbitrary abstract maps of subfunctors.

Every finite subfunctor has a finite representable presentation:
evaluate at a finite additive generator, choose generators there,
and apply Yoneda.  Thus both comparisons are dense.  Given a map
$f$ of first images, compose the source representable with its
induced image map and lift through the epimorphism from the target
representable.  Projectivity supplies the lift, and Yoneda
identifies it with $g:b'\to b$ satisfying
\eqref{eq:mix:element-square}.  The other presentation gives the
same argument with the variables interchanged.  Both comparisons
are therefore full on all rectangular Hom sets.

The first kernel is exactly the ideal generated by the
$\mathcal B$-pure objects $(0,b,0)$.  If $f=0$, then
$R(1,g)r'=0$, and the map factors literally as
\[
 (a,b,r)\xrightarrow{(0,1_b)}(0,b,0)
                 \xrightarrow{(0,g)}(a',b',r').
\]
Conversely every such factorization has $f=0$.  The second kernel
is generated by the $\mathcal A$-pure objects $(a,0,0)$: if $g=0$,
then $R(f,1)r=0$ and the factorization is
\[
 (a,b,r)\xrightarrow{(f,0)}(a',0,0)
                 \xrightarrow{(1_{a'},0)}(a',b',r').
\]
In particular the two kernels have different pure endpoints.

For either finite pure list, let $C$ be the sum of its primitive
representatives and choose $q$ with $J(\End C)^q=0$.  On the full
subcategory with no $\add C$ summand, a composite of $q+1$ maps
factoring through $\add C$ has $q$ internal matrices with entries
$C_i\to X\to C_j$.  Off-type entries are radical.  A same-type
entry outside the radical would be a unit in $\End C_i$, splitting
$C_i$ off $X$.  This is impossible in that subcategory.  All internal
matrices are thus radical matrices, and their product is zero.
Consequently the exponent $q+1$ works at every multiplicity.
The pure identities themselves are retained separately.  Fullness
and Lemma~\ref{lem:nilpotent-comparison} now lift units,
isomorphisms and complete orthogonal idempotent systems, and
identify the original central structures on division residues.

Removing the $\mathcal B$-pure summands and then the
$\mathcal A$-pure summands gives one common full core.  To see this
also on the image side, lift the projector of a zero-subfunctor
summand through the first pure-free comparison.  Its lift has the
same image as an actual $\mathcal A$-pure object, so is isomorphic
to it by isomorphism reflection.  The argument with the variables
interchanged is identical.  Thus either image category is recovered
from the common core by adjoining its own finite pure list.  Cross
Hom spaces with these lists remain the original ones.

Here is the fixed-shape assertion.  For a fixed $b$, choose a finite
generator $A_0$ of $\mathcal A$ and put
\begin{equation}\label{eq:mix:cover-shape}
 N=\ell_O R(A_0,b),\qquad a=A_0^N.
\end{equation}
Any $Q\subseteq R(-,b)$ has at most $N$ generators at $A_0$ over
$O$, hence also over its evaluation algebra.  Yoneda and zero
padding give a presentation
\begin{equation}\label{eq:mix:transpose-shape}
 \mathcal A(A_0^N,-)\twoheadrightarrow Q
\end{equation}
with this same $a$ for every $Q$.  Suppose the first image category
is finite at this fixed $a$.  After deleting $\mathcal B$-pure
summands, each image isotype determines a unique common object
isotype by the full nilpotent comparison.  The deleted pure part
is a summand of the fixed $b$, so its multiplicities have only
finitely many possibilities.  There are therefore finitely many
common objects and second images at the fixed $b$.  Interchanging
the variables proves the converse.  The bounded evaluation
dimensions at a fixed lower object contribute only finitely many
possible dimension tuples.

An arbitrary projective presentation is its
minimal projective cover plus a zero map.  If $P\twoheadrightarrow Q$
and $P_{\min}\twoheadrightarrow Q$ is the cover, projectivity lifts
the first map to $P\to P_{\min}$.  Its image plus the superfluous
cover kernel is $P_{\min}$, so it is surjective and splits.  The
complement maps to zero.  This gives actual representatives for the
pure-free comparisons.
A finite indecomposable list in either image category consequently
lifts to a finite list in the common core, and adjoining the two
finite pure lists gives the other category.  All returned
endomorphism rings are the original rings given by
\eqref{eq:mix:element-square}.
\end{proof}

\begin{lemma}[The exact restriction interval]
\label{lem:mix:restriction}
Suppose first that $H_X$ is covariant on $\mathcal A$, and fix
a full additive subcategory $\mathcal A_0$.  For a subfunctor
$L\subseteq H_X|_{\mathcal A_0}$ define
\begin{align}
 T_L(a)&=\sum_{b\in\mathcal A_0,\,\alpha:b\to a}
                       H_X(\alpha)L(b),\label{eq:mix:trace}\\
 Q_L(a)&=\bigcap_{b\in\mathcal A_0,\,\beta:a\to b}
                       H_X(\beta)^{-1}L(b).
                       \label{eq:mix:cotrace}
\end{align}
The sums and intersections may be taken on a finite generator.
Then $T_L\subseteq Q_L$, both restrict to $L$, and all
subfunctors with restriction $L$ are exactly the inverse images
of arbitrary subfunctors of $Q_L/T_L$.
This is an equivalence of the complete subfunctor categories,
with literally the same lower maps and ordinary endomorphism
rings.  The restriction category embeds fully by $L\mapsto T_L$.
For contravariant functors the assertion holds with every upper
arrow reversed.  The residual functor kills all maps factoring
through $\mathcal A_0$.
\end{lemma}
\begin{proof}
Composition proves that $T_L,Q_L$ are subfunctors.  If
$\alpha:b\to a$ and $\beta:a\to c$ with $b,c\in\mathcal A_0$,
then $H_X(\beta\alpha)L(b)\subseteq L(c)$; hence $T_L\subseteq Q_L$.
The identities at objects of $\mathcal A_0$ give both
restriction equalities.  Any subfunctor $Z$ restricting to $L$
satisfies $T_L\subseteq Z\subseteq Q_L$, and the inverse-image
construction gives the converse.

Every actual lower map preserving $L$ preserves both sums and
intersections by naturality.  Its quotient map preserves
$Z/T_L$ if and only if it preserves $Z$: any ambiguity is in
the target $T_{L'}$, which is already contained in $Z'$.
This proves the equality of all morphism equations and their
compositions.  A lower map preserves $T_L$ if and only if its
restriction preserves $L$, proving fullness of the trace
embedding.  Evaluation of the residual at $\mathcal A_0$ is
zero, so every map factoring through that subcategory acts by
zero.  Reversing arrows proves the contravariant version.
The trace embedding preserves the fixed lower object, so it
transports $\NF$ to the restriction problem.  Once a finite
restriction generator has been chosen, a fixed new lower
multiplicity vector fixes an actual previous lower carrier with
its restriction marks.  The inverse-image construction then
transports $\NF$ to the residual problem: all previous evaluation
dimensions are bounded on that carrier and have only finitely
many possibilities.  The restriction category is required to be
finite only when it is used as the next coefficient category.
\end{proof}

\subsection{The ordered quadratic restriction and its complete flags}

For the remainder of the section suppose that the characteristic is
$2$ and that at least one unmatched object occurs.  Write $d=[D:k]$.
All capacity arguments use the inherited $\NF$ and the full ordinary morphisms.

\begin{lemma}\label{lem:mix:quadratic-order}
The unmatched objects admit an order $1,\ldots,m$ such that for
each $i<j$ exactly the direction $i\to j$ has nonzero image.
Every nonzero image is either a full $D$-linear rectangle or a
weak image of one of the following forms: the multiplication
copy of $F$ between two UP objects with the same field $F$, or
$\lambda L\subseteq D$, $\lambda\ne0$, between two DOWN
objects with the same field $L$.  A nonzero image between
different fields or different types is full.
\end{lemma}
\begin{proof}
For a fixed UP field $F=D(u)$, $u^2=c$, the bimodule
$\End_D(F)$ is a two-dimensional left $F$-space.  On it the
difference between right and left multiplication by $u$ is a
nonzero $F$-linear operator with square zero.  Indeed its square
is right multiplication by $c$ plus left multiplication by $c$,
and it is nonzero because not every $D$-linear map commutes with
$u$.  Its kernel is the one-dimensional multiplication copy of
$F$.  A bimodule subspace is invariant under this operator, so
its only nonzero proper possibility is this kernel.  This
proves the same-field assertion.

For different UP fields $F_1,F_2$, their quadratic polynomials
remain irreducible over each other: a root in the other field
would identify the two subfields in the purely inseparable
closure.  Thus $F_2\otimes_DF_1$ is their degree-four
compositum, a field.  Its action on $\Hom_D(F_1,F_2)$ makes
that space a one-dimensional module over the compositum.  A
nonzero subbimodule is therefore the whole rectangle.

For DOWN fields the image is a subspace of
$\Hom_D(D,D)=D$.  For the same $L$ it is an $L$-subspace of
the two-dimensional $L$-space $D$, hence either $\lambda L$
or all of $D$.  Distinct index-two subfields $L_1,L_2$ generate
$D$: the field $L_1L_2$ properly contains $L_1$, and
$[D:L_1]=2$.  Stability under the two field actions consequently
makes a nonzero image all of $D$.  In a mixed UP--DOWN image,
the UP-side action makes the full rectangle a one-dimensional
$F$-space, so again a nonzero image is full.

Both unmatched capacity values are $2$.
Lemma~\ref{lem:match:zero-cross} therefore excludes zero
images in both directions.  Equation~\eqref{eq:mix:span-kernel}
shows that a composable chain of nonzero images has nonzero
product space, and a return would be a nonzero radical product
in an own division corner.  Thus the relation is total, antisymmetric, and
transitive, giving the asserted order.
\end{proof}

Consider a finite $D$-space $U$.  At an UP point with field $F_i$
the marking is an $F_i$-subspace
$M_i\subseteq F_i\otimes_DU$.  Define its $D$-core and
$D$-support by
\[
 C_i=\max\{C\subseteq U:F_i\otimes_D C\subseteq M_i\},
 \qquad
 S_i=\min\{S\subseteq U:M_i\subseteq F_i\otimes_D S\}.
\]
At a DOWN point with field $L_i$ the marking is an
$L_i$-subspace $M_i\subseteq U$; set
\[
 C_i=\max\{C\subseteq M_i:C\text{ is a }D\text{-subspace}\},
 \qquad S_i=DM_i.
\]
The extrema exist by sums and intersections; in the UP case
$S_i$ is the span of the $D$-coefficients of vectors in $M_i$.
A full cross $i\to j$ imposes exactly
\begin{equation}\label{eq:mix:strong-condition}
 S_i\subseteq C_j.
\end{equation}
For UP--UP all $D$-functionals on the source first factor and
all vectors in the target first factor are available; their
rank-one products generate $F_j\otimes_DS_i$.  For UP--DOWN
the functionals generate $S_i$, which, being $D$-stable, must
lie in $C_j$.  For DOWN--UP multiplication and $D$-span
generate $F_j\otimes_DS_i$.  For DOWN--DOWN they generate
$S_i$.  These four calculations prove both implications in
\eqref{eq:mix:strong-condition}.  A weak image imposes ordinary
inclusion after its nonzero scalar has been normalized.

We next prove the two elementary flag decompositions used twice
in the quadratic argument.

\begin{lemma}[Quadratic flag projectors]\label{lem:mix:projectors}
The following are classifications by actual simultaneous
flag-preserving idempotents.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $F=D(u)$, $u^2=c\in D$, $[F:D]=2$, and let $E$
be an $F$-space with a finite $D$-flag.  It is a direct sum
of $F$-lines, each having flag values zero, possibly a single
proper $D$-line, and the whole $F$-line.  The entire own
endomorphism field of a line is $F$ for a direct full jump
and $D$ when a proper $D$-line occurs.
\item Let $D=L(u)$, $u^2=c\in L$, $[D:L]=2$, and let $E$
be an $L$-space with a $D$-flag in $D\otimes_LE$.  It is a
direct sum of $L$-rank-one objects, with a single full
$D$-line jump, and $L$-rank-two objects, with a generic
$D$-line followed at a strictly later stage by the full
$D$-plane.  The entire own fields are respectively $L$ and
$D$.
\end{enumerate}
\end{lemma}
\begin{proof}
Append zero and the full ambient space as end stages, allowing
repetitions.  For (i), write the flag as $Z_t$, choose
$v\ne0$ in its first nonzero stage $Z_i$, and let $j$ be the
first stage containing $uv$.  The vectors $v,uv$ are
$D$-independent.  Choose a $D$-functional $\psi$ such that
\begin{equation}\label{eq:mix:psi}
 \psi(Z_{j-1})=0,\qquad \psi(uv)=1,\qquad\psi(v)=0.
\end{equation}
If $j>i$, the last condition follows from the first.  If
$j=i$, then $Z_{j-1}=0$, so the two independent vectors can
be prescribed separately.  Thus the three conditions are
consistent in both cases.  Put
\[
 \phi(x)=\psi(ux)+u\psi(x),\qquad p(x)=v\phi(x).
\]
The identities $u^2=c$ and $2=0$ give
$\phi(ux)=u\phi(x)$, and \eqref{eq:mix:psi} gives
$\phi(v)=1$.  Therefore $p$ is an $F$-linear idempotent onto
$Fv$.  Before stage $i$ the flag is zero.  For $i\leq t<j$,
$\psi(Z_t)=0$, so $p(Z_t)\subseteq Dv\subseteq Z_t$.
For $t\geq j$, the stage contains $Fv$.  Thus every stage
splits into its intersection with $Fv$ and its intersection
with $\ker p$.  Induct on $\dim_F E$.  A proper nonzero
intersection with $Fv$ is a single $D$-line; two independent
$D$-vectors would span $Fv$.  Multiplication by an $F$-scalar
normalizes that line.  Its full stabilizer in $F$ is $D$;
with no proper line the stabilizer is all of $F$.

For (ii), write the flag as $Q_t$ and choose its first nonzero
stage $Q_i$.  If it contains a nonzero $L$-vector $v\in E$,
an $L$-linear projection $E\to Lv$ has $D$-extension
preserving every stage: its image $Dv$ lies in $Q_i$ and all
later stages.  This splits a rank-one object.
Otherwise choose $q=x+uy\ne0$ in $Q_i$, with $x,y\in E$.
They are $L$-independent, since a dependence would make $Dq$
contain an $L$-vector.  Put $P=D\{x,y\}$ and let $j$ be
the first stage containing $P$.  Since $Q_i\cap E=0$,
$j>i$.  For every $i\leq t<j$ the intersection $Q_t\cap P$
is precisely $Dq$, being a nonzero proper subspace of a
$D$-plane.  Choose a $D$-functional $\ell$ on $D\otimes_LE$
with
\[
 \ell(Q_{j-1})=0,\qquad\ell(x)=u,\qquad\ell(y)=1.
\]
The prescriptions agree on $Q_{j-1}\cap P=Dq$, since
$\ell(q)=u+u=0$.  Write $\ell|_E=a+ub$ with $L$-linear
$a,b:E\to L$, and define
\[
 p(v)=b(v)x+a(v)y.
\]
It fixes $x,y$ and is an $L$-idempotent onto $Lx\oplus Ly$.
For $z\in Q_{j-1}$ its extended coefficient maps satisfy
$a_D(z)=u b_D(z)$, so
$p_D(z)=b_D(z)(x+uy)\in Dq$.  Later stages contain the
image plane and earlier stages are zero.  This again splits
the whole flag and permits induction on $\dim_LE$.
In the rank-two basis the proper line is $D(1,u)$, and its
entire $L$-linear stabilizer is
\begin{equation}\label{eq:mix:regular-quadratic}
 \left\{\begin{pmatrix}r&s\\cs&r\end{pmatrix}:r,s\in L\right\}
 \cong D,
 \qquad
 M(r,s)M(t,w)=M(rt+csw,rw+st).
\end{equation}
The two entry stages are strictly different by the construction.
The list is finite for any fixed number of flag stages, and
the projectors prove exhaustion of all objects.
\end{proof}

\begin{lemma}[The full quadratic flag category]
\label{lem:mix:flag-category}
Let $\mathcal G$ be the category of all systems of markings on
the ordered unmatched points, with the cross conditions just
described and all preserving $D$-linear maps.  It is finite.
Its indecomposables are the following actual objects:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $1\leq t\leq m+1$, the cut $Y_t$, with underlying
space $D$, zero marks before $t$, and full marks from $t$
onwards.  Its whole endomorphism ring is $D$.
\item In a homogeneous UP segment with field $F=D(u)$, the
objects $Z_{ab}$, $1\leq a<b\leq m+1$, with underlying
space $D^2$ and marks zero before $a$, $F(1,u)$ for
$a\leq i<b$, and full afterwards.  Their whole own field
is $F$.
\item In a homogeneous DOWN segment with field $L$, the
objects $Z_{ab}$ with underlying space $D$ and marks zero
before $a$, $L$ for $a\leq i<b$, and full afterwards.
Their whole own field is $L$.
\end{enumerate}
The generic interval $[a,b)$ must lie in one homogeneous
segment and must not contain both endpoints of any full skip.
This admissibility condition removes precisely the forbidden
objects and changes none of the Hom spaces between surviving
ones.

In either case let $r_{ab}$
be its underlying $D$-dimension, equal to $2$ in UP and $1$ in
DOWN.  The whole Hom table is
\begin{equation}\label{eq:mix:flag-hom}
\begin{array}{c|c|c}
\text{source and target}&\text{condition}&\text{whole Hom}\\\hline
Y_t\to Y_s&t\geq s&D\\
Y_t\to Z_{ab}&t\geq b&D^{r_{ab}}\text{ (all columns)}\\
Z_{ab}\to Y_t&a\geq t&(D^{r_{ab}})^*\text{ (all rows)}\\
Z_{ab}\to Z_{ce}&c\leq a<e\leq b&
                F\text{ in UP, or }L\text{ in DOWN}\\
Z_{ab}\to Z_{ce}&a\geq e&\Mat_{r_{ce}\times r_{ab}}(D).
\end{array}
\end{equation}
In the last row $c<e\leq a<b$ makes the other endpoint
inequalities automatic.  All omitted spaces are zero.  The
overlap row occurs only in the same homogeneous segment.
At arbitrary multiplicities every entry of the displayed
rectangle is independent, and all compositions are ordinary
$D$-matrix products.  A disjoint rectangle factors, as a sum
of rank-one products, through cuts; an overlap field map
does not factor through any cut.
\end{lemma}
\begin{proof}
Cores and supports are increasing along weak inclusions and
full crosses.  At a full adjacent cross $i\to i+1$, choose
\[
 U=S_i\oplus E\oplus T,\qquad S_i\oplus E=C_{i+1}.
\]
Every earlier mark is supported on $S_i$, and every later
mark contains the full scalar extension, or the full
$D$-space, $C_{i+1}$.  Therefore the restriction is the direct
sum of its left part on $S_i$, a cut on $E$, and its right
part on $T$.  This is a decomposition of the present
restriction; the exterior matched values are retained.
Repeating at all full adjacent crosses leaves segments of
one type and one field.  In a DOWN segment normalize adjacent
weak lines $\lambda_iL$ successively by nonzero $D$-scalar
coordinate changes.  A weak skip then contains the composed
$L$-line and equals it.  UP weak lines already are the
multiplication field.  Full skips remain full.

For an all-weak UP segment apply part (ii) of
Lemma~\ref{lem:mix:projectors} with smaller field $D$ and
larger field $F$.  It gives exactly the $D$-cuts and the
$D$-rank-two generic objects in the statement.  For an
all-weak DOWN segment apply part (i) with smaller field $L$
and larger field $D$.  Each $D$-line has marks zero,
optionally $L$, and then $D$, giving the cut and generic
objects listed above.  Both are simultaneous ordinary
decompositions.  A generic proper mark has $D$-core zero
and full $D$-support.  Hence a full skip violates
\eqref{eq:mix:strong-condition} exactly when both endpoints
lie in its generic interval.  Every cut obeys the condition.
Since it is closed under direct summands, it selects precisely
the admissible generic atoms.  Morphisms between them are
still all preserving $D$-maps.

To prove \eqref{eq:mix:flag-hom}, test such a map at every
zero, generic, and full stage.  A nonzero map from a generic
source to a generic target requires $a\geq c$: otherwise
it must kill a mark of full $D$-support.  It also requires
$b\geq e$: otherwise a full source value maps into a target
with zero $D$-core.  Under these inequalities an overlap
requires preservation of the common generic marking. In UP write
$F=D(u)$ with $u^2=\gamma\in D$. The equation
\[
 M\binom{I}{uI}=\binom{I}{uI}Z
\]
with $D$-blocks gives
$M=\left(\begin{smallmatrix}P&Q\\\gamma Q&P\end{smallmatrix}\right)$
and $Z=P+uQ$, the entire regular $F$-rectangle.  In DOWN
it says exactly that all entries lie in $L$.  In the disjoint
case every nonzero source stage lands in a full target
stage, so every $D$-matrix is allowed.  A $D$-column in
$F(1,u)$ is zero, and a $D$-row annihilating $F(1,u)$ is
zero; the corresponding DOWN assertions say that a nonzero
$D$-line cannot lie in $L$ and that $L$ spans $D$.  These
facts give all cut-to-generic and generic-to-cut zeros and
full spaces.  The cut-to-cut test is just $t\geq s$.

These equations are entrywise at all multiplicities.  They
are equations for actual $D$-maps, so compositions are their
actual products.  If $a\geq e$, choose any cut index
$e\leq t\leq a$.  Every rectangle is a sum of a column
times a row through $Y_t$.  Factoring an overlap through a
cut would require these same incompatible inequalities
$e\leq t\leq a<e$.  This proves the last assertion.
The zero marking $Y_{m+1}$ is included: it may have
nonzero exterior values later.
\end{proof}

\subsection{The first transpose, exceptional grades, and actual windows}

For an original raw frame $u:U\to V(X)$, Yoneda gives
\begin{equation}\label{eq:mix:first-transpose}
 \Hom_{\mathcal C}(X,-)\longrightarrow
 H_U(-)=\Hom_D(U,V(-))\cong V(-)\otimes_DU^*.
\end{equation}
If $(s,f)$ is a frame morphism, precomposition gives the
commutative square from the primed representable to the
unprimed representable and from $H_{U'}$ to $H_U$.
Thus taking the image reverses morphisms.  In the new lower
variable $U^*$ the functor is covariant, and in the old
upper category $\mathcal C$ it is covariant.  Lemma~\ref{lem:mix:image} applies to all representables, including
their actual summands.  It gives the full image comparison with its
pure-target kernel and the fixed-shape transport.  Explicitly, at
fixed $U$ every image subfunctor is presented on the single carrier
$C_0^{\ell_OH_U(C_0)}$, where $C_0$ is a finite generator of
$\mathcal C$.  The corresponding pure targets are kept as their
separate finite list.

Restrict this covariant functor to all unmatched objects.
The restriction category is precisely $\mathcal G$ in
Lemma~\ref{lem:mix:flag-category}.  Apply
Lemma~\ref{lem:mix:restriction} to this whole subcategory.
The remaining finite bifunctor is
\begin{equation}\label{eq:mix:R-bifunctor}
 R:\mathcal G\times\mathcal B\longrightarrow\modu D,
 \qquad R_g(b)=(Q_g/T_g)(b),
\end{equation}
covariant in both actual variables.  We retain the actual
category $\mathcal B$, including maps which now act by zero.

Call a matched grade exceptional to an unmatched point when
the two mixed coefficient directions both vanish.

\begin{lemma}\label{lem:mix:exceptional}
Relative to a quadratic unmatched point, a matched coefficient
object has at most one exceptional grade, and a matched triple has
none.
\end{lemma}
\begin{proof}
Let $A$ be the unmatched primitive, with own field $L$, and put
$l=[L:k]$, $f=\dim_kV(A)$ and $d=[D:k]$.  Suppose two grades of a
matched primitive $B$ are exceptional.  On $A^a\oplus B^b$, put
arbitrary raw frames in the unmatched row and these two grades,
with every other row zero.  The two mixed coefficients on the
selected grades vanish in both directions.  Every actual lower
isomorphism consequently acts there through the necessary group
\[
 \GL_a(L)\times
 \left\{\begin{pmatrix}P&0\\Q&P\end{pmatrix}:
                    P\in\GL_b(D),\ Q\in\Mat_b(D)\right\}.
\]
The matched diagonal heads agree; allowing all $Q$ only enlarges
the actual action.  Together with the source group $\GL_c(D)$,
the group dimension minus the parameter dimension is
\[
 la^2+2db^2+dc^2-c(fa+2db).
\]
The common $k^\times$ acts trivially.  In UP, $(l,f)=(2d,2d)$ and
$(a,b,c)=(1,1,2)$ make this expression zero.  In DOWN,
$(l,f)=(d/2,d)$ and $(a,b,c)=(2,1,2)$ do the same.  The output
conditions at omitted rows only restrict isomorphisms further.
Lemma~\ref{lem:orbit-dimension} contradicts $\NF$ in both cases.

Suppose now that any grade $q\in\{1,2,3\}$ of a matched triple is
exceptional.  Choose $a,b$ with $b=fa/d$ even and identify
$W=V(A^a)$ with $D^b$.  For the other two grades $h\ne q$, choose
independently $b/2$-dimensional $D$-subspaces $M_h\subseteq W$.
Use the actual subspace
\[
 U(M)=\{(x;z_1,z_2,z_3)\in W\oplus W^3:
             z_q=x,\ z_h\in M_h\ (h\ne q)\}.
\]
It has constant dimension $2b$ and gives monic frames of a fixed
shape.  In the order of the radical grades a full lower
isomorphism has the necessary form
\begin{equation}\label{eq:mix:exceptional-full-matrix}
 \begin{pmatrix}
 A_0&V_1&V_2&V_3\\
 W_1&P&0&0\\
 W_2&B_{21}&P&0\\
 W_3&B_{31}&B_{32}&P
 \end{pmatrix},\qquad V_q=W_q=0,
\end{equation}
where $A_0\in\GL_a(L)$ in its $D$-realization and
$P\in\GL_b(D)$.  All strict own blocks and all remaining mixed
blocks have been retained.

If this map sends $U(M)$ to $U(M')$, apply it first to the vector
whose unmatched and $q$-coordinates are $x$ and whose other
coordinates are zero.  Its two graph coordinates are $A_0x$ and
$Px$, so the target graph equation forces $P=A_0$.  Next apply it
to a vector with its only nonzero coordinate $m\in M_h$ in a
marker grade $h$.  Its output at that same grade is exactly $Pm$.
The target condition forces $P(M_h)\subseteq M'_h$, hence equality
by dimensions.  This proof works for each of the three choices of
$q$.  Other output equations may restrict $V_h,B_{qh}$, but cannot
change these necessary equations.  Since the frames are monic,
subspace preservation is equivalent to the existence of a completely
arbitrary ordinary source isomorphism; no source mixing has been
excluded.

The product of the two Grassmann big cells has dimension
$db^2/2$.  In UP, $b=2a$, so this equals $2da^2=\dim_k\GL_a(F)$.
In DOWN, $b=a$, so it equals $da^2/2=\dim_k\GL_a(L)$.
The necessary common-head group has precisely this dimension and
its common $k^\times$ acts trivially.  Density of the native points
of the big cells and Lemma~\ref{lem:orbit-dimension} contradict
$\NF$.  No grade of a matched triple is exceptional.
\end{proof}

For a matched grade $q$, the unmatched points mapping to it
form an initial segment, and those receiving a map from it
form a final segment.  Indeed composing an unmatched image
with the independent mixed rectangle and using
\eqref{eq:mix:span-kernel} gives a nonzero coefficient at
the required endpoint.  They are disjoint: if both directions occurred at one site,
the two independent mixed rectangles would compose to a nonzero
radical map in its unmatched own division corner, exactly as in
the cubic threshold argument.  Define
\begin{equation}\label{eq:mix:window-endpoints}
 l_q=\max(\{i:i\to q\}\cup\{0\}),\qquad
 r_q=\min(\{i:q\to i\}\cup\{m+1\}).
\end{equation}
The exceptional indices are exactly $l_q<i<r_q$.

\begin{lemma}[The actual windows]\label{lem:mix:windows}
At a matched grade $q$ the bifunctor \eqref{eq:mix:R-bifunctor}
has values
\begin{align}
 R(Y_t)(q)&=D\quad\Longleftrightarrow\quad l_q<t\leq r_q,
                                  \label{eq:mix:cut-window}\\
 R(Z_{ab})(q)&=D^{r_{ab}}\quad\Longleftrightarrow\quad
                      l_q<a<b\leq r_q,\label{eq:mix:generic-window}
\end{align}
and zero otherwise.  The identifications intertwine every
actual morphism in both variables.  Each generic value has
at most one live grade in any matched coefficient object,
none in a triple, and the whole matched own radical acts
by zero on it.  Every admissible generic interval that is
active anywhere has length at most two.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:mix:rectangles} gives all independent
$D$-functionals and columns at every comparable pair.
Therefore the trace at $q$ is the $D$-support of its
incoming marks and the cotrace is the $D$-core required by
all outgoing marks.  For $Y_t$ the trace is zero precisely
when $l_q<t$, and the cotrace is full precisely when
$t\leq r_q$.  For a generic marking the core is zero and
the support is the entire underlying $D$-space.  Its trace
is zero precisely when $l_q<a$, and its cotrace is full
precisely when $b\leq r_q$.  This proves both formulas
as trace/cotrace equalities.
Every retained coordinate is the original coordinate,
and every map is its induced scalar, row, column, or
matrix action.  Sums, intersections, and quotients are
natural, proving the all-morphism assertion.

An active generic makes $q$ exceptional to every point
of its nonempty interval.  Lemma~\ref{lem:mix:exceptional}
therefore gives at most one active grade per matched
object and excludes triples.  All entries of its own
radical go strictly between different grades.  Since all
but at most one grade have vanished, this entire radical
acts by zero; the remaining own action is scalar $D$.

Suppose an admissible $[a,b)$ with $b-a\geq3$ is active
at $q$.  Its strict subinterval $[a+1,b-1)$ is nonempty,
admissible, and active there by the same window formula.
The complete Hom table gives zero in both directions
between these two generic objects.  Restrict to them
as lower types and evaluate the residual functor on the
matched object containing $q$.  Its entire own action
on these values is scalar $D$, by the preceding paragraph.
Taking the upper trace of an arbitrary $D$-subspace
therefore recovers exactly that subspace at this object.
It embeds the complete two-type subspace category with
the same ordinary endomorphism rings and the same lower
shape.  Both types have capacity value $2$ relative to
$D$, contradicting Lemma~\ref{lem:match:zero-cross}.
Thus the long generic is inactive everywhere.
This argument bounds active admissible generic intervals;
it places no bound on the length of an arbitrary cut
window when a full skip makes the long generic inadmissible.
\end{proof}

\subsection{The second transpose and the full reflected duality}

An arbitrary subfunctor of $R_g$ on $\mathcal B$ has a
minimal projective cover
\[
 \Hom_{\mathcal B}(b,-)\longrightarrow R_g.
\]
Yoneda identifies this transformation with an element
$z\in R(g,b)$.  If $\alpha:g\to g'$ and $\beta:b'\to b$,
the complete element equation is
\begin{equation}\label{eq:mix:second-element-square}
 R(\alpha,1_b)z=R(1_{g'},\beta)z'.
\end{equation}
Transpose on the other variable by taking the image of
\[
 \Hom_{\mathcal G}(g,-)\longrightarrow R(-,b).
\]
Equation~\eqref{eq:mix:second-element-square} reverses its
morphisms: the lower map is now $\beta:b'\to b$.
Lemma~\ref{lem:mix:image} gives the full comparison with
lower category the actual $\mathcal B$ and upper functor
\begin{equation}\label{eq:mix:second-covariance}
 H_b(g)=R(g,b),\qquad H_b\text{ is covariant on }\mathcal G.
\end{equation}
The first comparison kills the $\mathcal B$-pure objects
$(0,b,0)$, and the second kills the $\mathcal G$-pure objects
$(g,0,0)$.  Both lists are kept separately.  In particular the latter
are not added to the matched lower category $\mathcal B$.
Lemma~\ref{lem:mix:image}, with the single padded carrier
\eqref{eq:mix:cover-shape}, transfers $\NF$ through these full
comparisons.  The first transpose and the present transpose each
reverse arrows; their reversals cancel in the final return.

For fixed $b$, put $V_t=H_b(Y_t)$. With the present cut labels,
covariance gives $V_{m+1}\to\cdots\to V_1$.
We now reverse the flag category by duality.

\begin{lemma}[Reflected annihilator duality]
\label{lem:mix:reflection}
Reflect unmatched points by $i\mapsto m+1-i$, carrying their
fields and polarities with them.  If $\mathcal P$ is the set of full
skips, use the reflected data
\[
 \mathcal P_{\rm ref}=
 \{(m+1-j,m+1-i):(i,j)\in\mathcal P\}.
\]
Let $\mathcal G_{\rm ref}$ be the full flag category for these data.
On cuts
and generic intervals set
\begin{equation}\label{eq:mix:reflected-indices}
 t\longmapsto m+2-t,\qquad
 [a,b)\longmapsto[m+2-b,m+2-a).
\end{equation}
Taking the underlying $D$-dual and the annihilators
specified below gives an additive anti-equivalence between
the full original flag category and the full reflected
one.  It includes every weak map, every full rectangle,
all admissibility conditions, and every composition.
Precomposing \eqref{eq:mix:second-covariance} with this
anti-equivalence makes $H$ contravariant on the reflected
category.  It leaves the actual lower category $\mathcal B$
and its residue fields unchanged.
\end{lemma}
\begin{proof}
At an UP point write $F=D(u)$ with $u^2=\gamma\in D$.
Take the annihilator of
$M\subseteq F\otimes_DU$ in $F\otimes_DU^*$ under the
ordinary $F$-bilinear evaluation pairing.  Double
annihilators recover $M$.  For every actual $D$-map $f$,
$f_FM\subseteq M'$ if and only if
$f_F^*(M'^\perp)\subseteq M^\perp$.  The generic line
$F(1,u)$ has annihilator $F(u,1)$; exchanging the two
$D$-coordinates gives its displayed normal form.  For
the preceding stabilizer matrix and the exchange matrix,
\[
 M=\begin{pmatrix}a&b\\\gamma b&a\end{pmatrix},\qquad
 B=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 M^tB=BM.
\]
Thus the entire transposed regular field action is identified
with the original one.

At a DOWN point $D=L(u)$ choose the $L$-functional
$\tau:D\to L$ with $\tau(1)=0$, $\tau(u)=1$.
The pairing $\tau(xy)$ is nondegenerate, since for $x\ne0$
one can take $y=x^{-1}u$.  For $M\subseteq U$ define
\[
 M^\perp=\{\phi\in U^*:\tau(\phi(m))=0
                                  \text{ for every }m\in M\}.
\]
The map $U^*\to\Hom_L(U,L)$, $\phi\mapsto\tau\phi$,
is an isomorphism by nondegeneracy, so this operation has
the double-annihilator property.  Consequently, for every
$D$-linear $f$,
\[
 fM\subseteq M'\quad\Longleftrightarrow\quad
 f^*(M'^\perp)\subseteq M^\perp.
\]
The generic line $L\subset D$ is its own annihilator.
Each different DOWN field may use its own functional
$\tau$; no inseparable field trace is used.

In both cases the exact core/support identities, using
$D$-annihilators, are
\begin{equation}\label{eq:mix:dual-core-support}
 C(M^\perp)=S(M)^{\perp_D},\qquad
 S(M^\perp)=C(M)^{\perp_D}.
\end{equation}
For UP, expansion in a $D$-basis of $F$ gives the first
identity, and double annihilators give the second.  For
DOWN a functional belongs to the $D$-core exactly when
every $D$-multiple of it annihilates $M$.  The equations
$\tau(a\phi(m))=0$ for all $a\in D$ are equivalent to
$\phi(m)=0$, by the nondegenerate pairing.  This is
precisely annihilation of $DM=S(M)$; again double
annihilators give the second identity.

It follows that the full-cross condition
$S_i\subseteq C_j$ becomes $S'_j\subseteq C'_i$.
Reflection makes it the forward full-cross condition
again.  Every full skip is therefore reflected with all
its object constraints.  Weak inclusions become the
reflected weak inclusions; an arbitrary complete rectangle
becomes its complete transpose.  Transpose reverses every
ordinary product, and the displayed equivalences hold
for every preserving map.  We obtain an actual
anti-equivalence
$\mathcal G_{\mathrm{ref}}^{\op}\simeq\mathcal G$.
Precomposition is an equivalence of the corresponding
upper functor categories and preserves every subfunctor
and every lower morphism.  It hence preserves whole
ordinary endomorphism rings.  The old window $(l,r]$
becomes
\begin{equation}\label{eq:mix:reflected-window}
 (m+1-r,m+1-l].
\end{equation}
The lower object is untouched.  In particular its
original residue is still the same $k$-field $D$.
\end{proof}

Write $\mathcal A=\mathcal G_{\rm ref}^{\op}$ and use its reflected
labels throughout the remaining argument.  Thus $H_X$ is covariant
on $\mathcal A$, and
\begin{equation}\label{eq:mix:increasing-cuts}
 V_t=H_X(Y_t),\qquad
 V_1\longrightarrow V_2\longrightarrow\cdots\longrightarrow V_{m+1}
\end{equation}
is the actual cut chain.  Write $p_{st}:V_s\to V_t$ for its maps,
$s\leq t$.  The windows have also been reflected by
\eqref{eq:mix:reflected-window}.  In one homogeneous sector put
\[
 \mathcal T(K)=
 \begin{cases}
 F\otimes_DK,&\text{UP, with sector field }S=F,\\
 \operatorname{Res}_{D/L}K,&\text{DOWN, with sector field }S=L.
 \end{cases}
\]
Both functors are exact.

\begin{lemma}[The natural window quotient]\label{lem:mix:window-natural}
For every admissible generic $Z_{ab}$ there is a natural surjection
\[
 \sigma_{ab}:\mathcal T(V_a)\longrightarrow H_X(Z_{ab}),
 \qquad \ker\sigma_{ab}=\mathcal T(\ker p_{ab}).
\]
It induces the natural isomorphism
\begin{equation}\label{eq:mix:window-image}
 H_X(Z_{ab})\cong\mathcal T(V_a/\ker p_{ab})
                 \cong\mathcal T(\im p_{ab}).
\end{equation}
The construction is natural for every ordinary lower morphism and
remains so after every subsequent cut restriction and actual
idempotent decomposition.
\end{lemma}
\begin{proof}
The complete boundary bank
$\Hom_{\mathcal A}(Y_a,Z_{ab})$, with its left $S$-action and right
$D$-action, is ${}_FF_D$ in UP and ${}_LD_D$ in DOWN.  In the
standard generic carriers of Lemma~\ref{lem:mix:flag-category},
define $\sigma_{ab}$ by the actual evaluation
\[
 h\otimes x\longmapsto H_X(h)x.
\]
Here the tensor is over $D$; in DOWN its identification with
$\operatorname{Res}_{D/L}V_a$ sends $1\otimes x$ to $x$.
Thus $\sigma_{ab}$ is defined by the original upper action, and is
natural in the ordinary lower variable before any choice of window
coordinates.

For one old matched grade with window $(l,r]$, the complete list of
possibilities is
\[
\begin{array}{c|c|c|c}
 \text{condition}&V_a\xrightarrow{p_{ab}}V_b&H_X(Z_{ab})&\sigma_{ab}\\\hline
 a\notin(l,r]&\text{source }0&0&0\to0\\
 a\in(l,r],\ b\notin(l,r]&D\to0&0&\mathcal T(D)\to0\\
 a,b\in(l,r]&D\xrightarrow{1}D&\mathcal T(D)&1_{\mathcal T(D)}
\end{array}
\]
In the second row $b>a$ forces $b>r$.  The generic is active exactly
when $l<a<b\leq r$, by Lemma~\ref{lem:mix:windows}; the boundary
bank is the standard identity evaluation in that case.  This proves
surjectivity and the asserted equality of actual kernel subspaces
on every grade.  The cut representation of an old matched object is
the direct sum of its grade windows.  Additivity proves the equality
on all old objects and their sums, and restriction to the image of
an idempotent proves it on every summand.

For an arbitrary ordinary $f:X\to X'$, denote its cut and generic
components by $f_t$ and $f_Z$.  The two actual naturality squares are
\[
 f_Z\sigma_{ab}^{X}=\sigma_{ab}^{X'}\mathcal T(f_a),\qquad
 f_b p_{ab}^{X}=p_{ab}^{X'}f_a.
\]
The first equation and surjectivity uniquely determine $f_Z$; the
second shows that under \eqref{eq:mix:window-image} this is exactly
$\mathcal T(f_b|_{\im p_{ab}})$.  Hence the displayed identification
is one natural quotient, not a separately chosen identification on
each window.

After any sequence of cut prescriptions, each new lower object is
an actual old matched object $X\in\mathcal B$ with its prescribed
cut marks.  Its morphisms are precisely the old ordinary maps
preserving those marks.  The two naturality equations still hold
for all these maps.  When Theorem~\ref{thm:matched} splits the new
category, lift its idempotents to the actual cut category; the
evaluation and its kernel commute with them and therefore restrict
to the new primitives.  Successive trace/cotrace inverse images
retain exactly these same maps.  Finally full skips affect which
$Z_{ab}$ exist, but every cut and every boundary bank used above
exists for an admissible $Z_{ab}$.  Thus this argument also applies
to every admissible object for an arbitrary reflected skip set.
\end{proof}

\subsection{Deleting the cuts with exact residue fields}

\begin{lemma}\label{lem:mix:cut-deletion}
All upper cuts may be prescribed successively using only
Theorem~\ref{thm:matched}.  The resulting lower category
$\mathcal C'$ is finite and every one of its
indecomposable objects has residue field exactly $D$ as a
$k$-field.  This includes all types whose value at
any particular cut is zero.  Its objects may be represented
by actual pairs $(X,\mathcal L)$, where $X\in\mathcal B$ and
$\mathcal L\subseteq V$ is a subrepresentation of the full chain
\eqref{eq:mix:increasing-cuts}; all ordinary lower maps
preserving this data are retained.
\end{lemma}
\begin{proof}
Initially every indecomposable of the actual lower category
$\mathcal B$ has residue $D$.  Each upper cut has entire
endomorphism ring $D$.  Removing other cuts by the
restriction interval does not change that ring: by
\eqref{eq:mix:flag-hom}, a different cut cannot both
receive a nonzero map from this cut and return one.
Thus the ideal of maps factoring through any already
removed cuts has zero diagonal corner here.

Evaluate the current functor at one cut.  Its values are
$D$-spaces, and its central $O$-action factors through
$k$ by $O$-linearity and the action of the upper
cut.  The trace embedding of
Lemma~\ref{lem:mix:restriction} preserves the underlying lower
object and transports $\NF$ to its whole subspace category.
A raw frame is its monic image frame plus its vector-space source
kernel, so this also gives raw $\NF$ at the cut.  Apply
Theorem~\ref{thm:matched}.  The category at this
evaluation is finite, and every primitive residue remains
the same $k$-field $D$ because \emph{all} old lower
types have that residue.  An old type of zero value is
retained as its pure lower object, with its original
residue $D$; it may be nonzero at a later evaluation.
If the raw-frame description is used, its pure source
also has residue $D$.

Now use the exact restriction interval.  It preserves
every endomorphism ring in the whole residual category,
retains all actual lower maps, and leaves a functor on the
upper quotient.  Its new lower category is finite and
still has residue field $D$ at every indecomposable. This verifies
the same hypotheses at the next cut.  Induction through
the finitely many cuts proves the claim.  At every step
the finite-type input is Theorem~\ref{thm:matched},
which preserves these residue fields.

Prescribing all cut values is exactly prescribing a
subrepresentation $\mathcal L$ of the actual cut chain.  The
successive trace/cotrace equivalences are the full
restriction equivalence for this entire chain, so the
resulting objects and maps have the stated description.
At a fixed new lower multiplicity vector, the finitely
many chosen normalized pairs have a fixed previous
underlying lower object.  Together with the fixed padded carriers
of Lemma~\ref{lem:mix:image}, this also
retains fixed-shape finiteness for the remaining problem.
\end{proof}

\begin{lemma}[The natural interval defect]
\label{lem:mix:defect}
For a pair $(V,\mathcal L)$ in Lemma~\ref{lem:mix:cut-deletion},
define the $D$-space
\begin{equation}\label{eq:mix:K-defect}
 K_{ab}(V,\mathcal L)=
 \frac{\mathcal L_b\cap\im(V_a\longrightarrow V_b)}
      {\im(\mathcal L_a\longrightarrow V_b)}.
\end{equation}
The residual value at every admissible generic interval
$[a,b)$ is naturally $\mathcal T(K_{ab})$.  For
$c\leq a<e\leq b$, the entire overlap field Hom acts
by its scalar times the $D$-map
\begin{equation}\label{eq:mix:K-map}
 K_{ce}\longrightarrow K_{ab}
\end{equation}
induced by $V_e\to V_b$.  Every disjoint full rectangle
acts by zero.  These formulas describe all morphisms and
their compositions, naturally on $\mathcal C'$.
\end{lemma}
\begin{proof}
Put $W_{ab}=\im p_{ab}$.  In the increasing category $\mathcal A$,
every cut-to-generic map has source label $t\leq a$ and factors
through $Y_a$ with a coefficient in its complete boundary bank.
Since $\mathcal L$ is a cut subrepresentation, all cuts therefore give
exactly
\begin{equation}\label{eq:mix:exact-trace}
 T_{\mathcal L}(Z_{ab})=\mathcal T\bigl(p_{ab}(\mathcal L_a)\bigr).
\end{equation}
The boundary $Y_a$ gives the inclusion from right to left; earlier
cuts contribute no larger image because $p_{ta}(\mathcal L_t)\subseteq \mathcal L_a$.

Every generic-to-cut map has target label $t\geq b$ and factors
through $Y_b$.  In UP its boundary bank is the space of all
$D$-linear coefficient functionals $F\to D$.  Choose nonzero
$\tau:F\to D$.  The pairing $\tau(xy)$ is nondegenerate, so
$\tau(\lambda-)$ for $\lambda\in F$ exhausts those functionals.
For $z=1\otimes x+u\otimes y\in F\otimes_D W_{ab}$, all their
values lie in $\mathcal L_b$ exactly when $x,y\in \mathcal L_b$; use the two dual
coefficient functionals for the reverse implication.  Thus the
complete boundary test is $z\in F\otimes_D(\mathcal L_b\cap W_{ab})$.
In DOWN the bank consists of all $D$-multiplications, and because
$\mathcal L_b$ is a $D$-subspace their complete test is simply membership in
$\mathcal L_b\cap W_{ab}$.  The later cut tests follow from
$p_{bt}(\mathcal L_b)\subseteq \mathcal L_t$.  Hence the full cotrace is
\begin{equation}\label{eq:mix:exact-cotrace}
 Q_{\mathcal L}(Z_{ab})=\mathcal T(\mathcal L_b\cap W_{ab}).
\end{equation}
The subrepresentation condition gives
$p_{ab}(\mathcal L_a)\subseteq \mathcal L_b\cap W_{ab}$.  Exactness of $\mathcal T$
now proves \eqref{eq:mix:K-defect} and the residual formula.

Consider an overlap $c\leq a<e\leq b$.  The canonical upper map
acts on the window quotient through $p_{eb}$.  If
$x\in \mathcal L_e\cap\im p_{ce}$, write $x=p_{ce}(z)$.  Then
\[
 p_{eb}(x)=p_{ab}(p_{ca}(z))\in\im p_{ab},\qquad
 p_{eb}(x)\in \mathcal L_b.
\]
If $x=p_{ce}(l)$ with $l\in \mathcal L_c$, then $p_{ca}(l)\in \mathcal L_a$, so
$p_{eb}(x)\in p_{ab}(\mathcal L_a)$.  This proves the numerator and
denominator assertions needed for the well-defined map
\eqref{eq:mix:K-map}.  The complete overlap bank is the sector
field times this canonical map, by \eqref{eq:mix:flag-hom} and
reflected duality.  Every disjoint $D$-rectangle is a sum of
rank-one products through an actual cut.  All cuts still exist,
and have residual value zero, so the entire rectangle acts by zero.
This includes maps between different homogeneous sectors.

Every ordinary lower map commutes with every $p_{st}$ and preserves
$\mathcal L$.  It therefore preserves the two displayed exact subspaces,
and the induced map of their quotient commutes with every overlap
map.  These are quotients of the original maps, so all compositions
are their actual compositions.  This proves the full naturality.
\end{proof}

Only the short intervals
\[
 S_i=Z_{i,i+1},\qquad T_i=Z_{i,i+2}
\]
can have nonzero values, by Lemma~\ref{lem:mix:windows}.  Remove the
cuts and all existing long generics by their object ideals; keep
any zero short value as a zero evaluation.  For one homogeneous
sector, the complete nonzero short Hom possibilities in
$\mathcal A$ are
\[
\begin{array}{c|c|c}
 \text{source}&\text{target condition}&\text{Hom before long factors}\\\hline
 S_i&S_j,\ j=i&S\\
 S_i&T_j,\ j=i&S\\
 T_i&S_j,\ j=i+1&S\\
 T_i&T_j,\ j=i\text{ or }j=i+1&S.
\end{array}
\]
All omitted cross Hom spaces are zero after cut factorizations.
The cross line $T_i\to T_{i+1}$ is the composite through
$S_{i+1}$.  Thus the nonidentity graph is
\begin{equation}\label{eq:mix:alternating-line}
 S_1\longrightarrow T_1\longrightarrow S_2
 \longrightarrow T_2\longrightarrow\cdots\longrightarrow S_m.
\end{equation}
Absent short objects in different segments are omitted.  By
\eqref{eq:mix:K-map}, the composite from $S_i$ through $T_i$ to
$S_{i+1}$ sends a representative from $\mathcal L_{i+1}$ into the denominator
$p_{i+1,i+2}(\mathcal L_{i+1})$.  In the upper category it also factors
through $Y_{i+1}$.  Consequently, if $J$ is the radical ideal of
this upper quotient,
\begin{equation}\label{eq:mix:cube-zero}
 S_i\longrightarrow T_i\longrightarrow S_{i+1}=0,
 \qquad J^3=0.
\end{equation}
Every length-three path contains one of the displayed length-two
paths.  The other length-two path
$T_i\to S_{i+1}\to T_{i+1}$ can be nonzero.

Here is the exhaustive factorization test for deleted long
objects.  Work in $\mathcal G_{\rm ref}$, reversing the arrows
of $\mathcal A$.  A factor $[c,e)$ between
$[i,i+2)\to[i,i+1)$ must have $c=i$ and $e\leq i+2$.
A factor between $[i+1,i+2)\to[i,i+2)$ must have
$e=i+2$ and $c\geq i$.  In either case its length is at most two.
Thus a long object cannot kill a short edge.  A factor between
$[i+1,i+3)\to[i,i+2)$ must satisfy
\[
 c\in\{i,i+1\},\qquad e\in\{i+2,i+3\}.
\]
The unique long possibility is $[i,i+3)$.  If that atom exists,
its value is zero and the factorization adds the relation
$T_i\to S_{i+1}\to T_{i+1}=0$.  If a full skip removes it from
$\mathcal G_{\rm ref}$, this factorization and this added relation
are absent.  An own identity cannot factor through different
primitive atoms: such a factorization would split its primitive
from their sum.  This proves all the short Hom spaces and all
additional long-factor relations, for every full-skip pattern.
Different homogeneous sectors have no remaining cross action,
since every such rectangle factors through cuts.

\subsection{The entire effective category of short intervals}

For each homogeneous sector the zero-one matrices in
\eqref{eq:mix:alternating-line} and
\eqref{eq:mix:cube-zero} define a $D$-representation
$K(X)$ for $X\in\mathcal C'$.  The actual residual
functor is its extension to $F$ in UP or its
restriction to $L$ in DOWN, with the induced action of
every original lower map.

\begin{lemma}\label{lem:mix:thin-intervals}
For every lower indecomposable $x\in\mathcal C'$
and every coordinate, $\dim_DK_i(x)\leq1$.
The whole own radical acts by zero on every
coordinate, and each nonzero coordinate has the
same residue-$D$ action.  An active $x$ has just
one nonzero thin identity interval, in just one
homogeneous sector.  Its length is at most three.

After splitting whole-zero types and taking the
whole joint action, the entire effective lower
category has own field $D$ and the following full
description.  Its interval endpoints are
coordinatewise ordered.  Between distinct
intervals every allowable canonical interval Hom
is present in full, and no other Hom is present.
Distinct types with identical intervals form a
one-way ordered chain of copies.  All products
are the actual interval products.
\end{lemma}
\begin{proof}
At a nonzero coordinate put $r=\dim_DK_i(x)$ and let $E$ be
the whole effective image of $\End(x)$ on this $D$-space.  It is a
finite local $k$-algebra commuting with the external $D$-action.
The kernel is proper in the old local ring and hence radical, so
its residue is exactly $D$ by Lemma~\ref{lem:mix:cut-deletion}.

There is a complete $D$-flag on which every element of $E$ has
its residue scalar on all diagonal positions.  Indeed
$\ann_{K_i(x)}J(E)\ne0$.  On this subspace $E/J(E)=D$ acts by
$D$-linear operators $\rho(z)$.  For finite purely inseparable
generators $z$ of $D/k$, the commuting operators $\rho(z)-zI$ are
nilpotent, since a suitable $p$-power of each $z$ belongs to $k$.
Their common kernel is nonzero: successively restrict to the
kernel of each commuting nilpotent operator.  Any $D$-line there
is stable and carries the standard residue action.  Apply the
same argument to the quotient and induct.  This constructs the
flag without a coefficient-field section of $E$.  Consequently
\[
 \dim_k E\leq d\left(1+\frac{r(r-1)}2\right).
\]

The full trace at this upper vertex embeds its whole evaluation
subspace category in the current residual category.  Its upper
own ring is still $S$: an identity cannot factor through a
different primitive interval or a cut.  Thus its $\NF$ is
inherited.  In UP the balanced Grassmann big cell in $F^r$ has
dimension $2d\lfloor r^2/4\rfloor$.  In DOWN the cell
$\operatorname{Gr}_L(r,D^r)$ has dimension $dr^2/2$.  For every
$r\geq2$ each respective dimension is at least the bound for
$\dim_k E$.  All actual isomorphisms act through $E^\times$,
whose common $k^\times$ acts trivially.  Lemma~\ref{lem:orbit-dimension}
therefore contradicts $\NF$ on the affine big cell.  Hence $r=1$.

The action on a one-dimensional $D$-space kills
the own radical.  Its residue map is a
$k$-embedding $D\to D$, hence the identity
by pure inseparability.  This is the same
diagonal action at every nonzero coordinate.
The $D$-representation $K(x)$ therefore has at
most one dimension at each vertex.  Split it
where a connecting scalar is zero and normalize
every nonzero scalar to one along each resulting
component.  These are thin identity intervals.
The path relation $J^3=0$ makes each interval
have at most three vertices.

Suppose two components occur for the same $x$,
allowing different fields and either type.
On $x^n$, with $n$ even, choose a middle-dimensional
marking constant along the identity arrows of
each selected component, and zero on all others.
These are actual subrepresentations.  At an UP
component the cell
$\operatorname{Gr}_F(n/2,F^n)$ has
$k$-dimension $dn^2/2$.  At a DOWN
component the cell
$\operatorname{Gr}_L(n,\operatorname{Res}_{D/L}D^n)$
has the same dimension.  Every actual lower
isomorphism acts on both components by the
single residue matrix in $\operatorname{GL}_n(D)$.
The product of the two cells has dimension
$dn^2$, equal to that group's dimension, and
the common $k^\times$ fixes both markings.
Fixed-shape finiteness excludes this.

Between two thin intervals the canonical
Hom of line representations has dimension at
most one over $D$.  Its exact test, for
inclusive endpoints, is
\begin{equation}\label{eq:mix:interval-hom}
 \Hom_D(I[a,b],I[c,e])=D
 \quad\Longleftrightarrow\quad c\leq a\leq e\leq b.
\end{equation}
To derive it, the common scalar on the overlap
is forced by the identity arrows.  An incoming
source arrow at the left end of the target
forces that scalar to zero unless $c\leq a$;
an outgoing target arrow beyond the source
forces zero unless $e\leq b$.  A nonempty
overlap is $a\leq e$.  Under these three
conditions the scalar identity on the overlap
and zero elsewhere commutes with every arrow,
proving the converse and the dimension assertion.
The actual image is stable under the full
residue-$D$ actions of both endpoints, so it
is either zero or this whole canonical line.

If two supports overlap and both actual
cross directions are zero, trace at a common
coordinate gives a two-type subspace problem
with own fields $D$ and valuation $2+2$.
Lemma~\ref{lem:match:zero-cross} excludes it.
Strict nesting of both endpoints gives zero
canonical Hom in both directions by
\eqref{eq:mix:interval-hom}; hence it is
impossible.  The endpoints are consequently
coordinatewise ordered.  For different
intervals the unique allowable direction on
an overlap must therefore be present.

For equal intervals two nonzero directions
between different lower primitive types would
compose to a nonzero scalar action.  But a
composition through a different primitive is
in the original own radical, whose action has
just been proved zero.  Thus only one
direction exists.  At least one exists by
the same common-coordinate capacity argument.
Nonzero compositions make these directions
transitive, giving the asserted chain of copies.

Order the different endpoint pairs
coordinatewise and insert each chain of
copies at its pair.  If the outer intervals
overlap, every intervening interval contains
their common coordinates, and the canonical
maps compose to the canonical nonzero map.
If the outer intervals are disjoint, their
composite is zero.  Thus the description
determines the complete effective Hom and
composition, including maps factoring
through intervening types.

Finally, the joint action kernel on active
types is contained in the finite categorical
radical, and one fixed power kills it on
every multiplicity matrix.  It has no
primitive identity in its kernel.  The
whole-zero types must first be separated
as actual pure objects; they are finite.
The full nilpotent comparison then gives
the stated effective category.  Since each
active primitive belongs to one sector,
projections onto the sectors preserve every
residual subrepresentation.  They give
actual objectwise decompositions even
before taking the quotient; all invisible
cross maps remain in the original category.
\end{proof}

\begin{lemma}[Capacity for ordered copies]
\label{lem:mix:clones}
An interval with two vertices has at most two ordered primitive
copies, and an interval with three vertices has only one, in the
effective category of Lemma~\ref{lem:mix:thin-intervals}.
These bounds concern primitive types; each type has arbitrary
multiplicity.
\end{lemma}
\begin{proof}
Suppose an interval with $\ell$ vertices
has $q$ ordered primitive copies.  On
multiplicities $a_1,\ldots,a_q$, with
$N=\sum_i a_i$, their complete lower
group is the $D$-parabolic preserving
the copy flag.  Its dimension is
\[
 \frac d2\left(N^2+\sum_i a_i^2\right).
\]
The markings along the interval form an
$\ell$-stage flag, since all arrows are
identities.  Choose $N$ divisible by
$q(\ell+1)$ and $a_i=N/q$.
For UP choose the $\ell+1$ successive
$F$-dimensions all equal to $N/(\ell+1)$.
The flag cell has dimension
\[
 \frac{[F:k]}2
 \left(N^2-(\ell+1)\left(\frac N{\ell+1}\right)^2\right)
 =dN^2\left(1-\frac1{\ell+1}\right).
\]
For DOWN the total $L$-dimension is $2N$;
choose successive dimensions $2N/(\ell+1)$.
Since $[L:k]=d/2$, the flag cell
has exactly the same dimension.  The
group dimension minus the cell dimension
is therefore
\begin{equation}\label{eq:mix:clone-capacity}
 \frac{dN^2}{2}
       \left(\frac1q+\frac2{\ell+1}-1\right).
\end{equation}
Common $k^\times$-scalars fix the
flags.  Fixed-shape finiteness forces
the parenthesis to be strictly positive.
For $\ell=3$ this gives $q=1$.
For $\ell=2$ it gives $q\leq2$.
Unused coefficient types have
multiplicity zero and give no additional
automorphism parameters; their
factor-through maps are already in
the complete canonical Hom spaces.
\end{proof}

\subsection{Odd normalization and its complete two-boundary maps}

Work in one homogeneous sector after the joint action quotient
of Lemma~\ref{lem:mix:thin-intervals}.
In UP write $F=D(u)$ with $u^2=\gamma\in D$;
in DOWN write $D=L(u)$. Relabel
$O_i=S_i$ and $E_i=T_{i-1}$, adjoining zero even end
vertices if necessary.  The line and relations are
\begin{equation}\label{eq:mix:even-odd-line}
 E_1\longrightarrow O_1\longrightarrow E_2
 \longrightarrow O_2\longrightarrow\cdots
 \longrightarrow E_{m+1},\qquad
 O_i\longrightarrow E_{i+1}\longrightarrow O_{i+1}=0.
\end{equation}
Every lower primitive is a thin interval with at most three
vertices.  A three-vertex interval is necessarily
$[E_i,O_i,E_{i+1}]$, and it has one primitive copy by
Lemma~\ref{lem:mix:clones}.  The whole Hom category is
the actual ordered interval category just proved.
We classify all $S$-subrepresentations of
$\mathcal T(K(X))$, retaining its complete lower morphisms.

Every old interval meets at most one odd vertex.
At a fixed odd vertex, all intervals containing it
have nonzero canonical maps exactly in their endpoint
order, including the one-way copy orders.  Their
values at this vertex determine those maps uniquely.
Thus their full additive category is the category of
$D$-spaces with a flag
\begin{equation}\label{eq:mix:odd-flag}
 0=F_0V\subseteq F_1V\subseteq\cdots
                         \subseteq F_NV=V,
\end{equation}
where a map from grade $p$ to grade $q$ is arbitrary
when $q\leq p$ and is zero when $q>p$.
These are the entire rectangular Hom spaces.

Let $H$ be the image from the left even vertex
and $K$ the kernel of the map to the right even
vertex.  If the through type is present, its
unique flag grade is $t$ and
\begin{equation}\label{eq:mix:HK-through}
 H=F_tV,\qquad K=F_{t-1}V.
\end{equation}
Indeed the left halves precede the through type
and the right halves follow it.  An odd stalk
cannot coexist with the through interval because
its endpoints would be strictly nested.  If the
through type is absent, the actual stages instead
satisfy $H\subseteq K$.

For an odd marking $U\subseteq\mathcal T(V)$
the two residual values are exactly
\begin{equation}\label{eq:mix:odd-residuals}
 W_{\mathrm{left}}=U\cap\mathcal T(H),\qquad
 W_{\mathrm{right}}=
       \mathcal T(V)/(U+\mathcal T(K)).
\end{equation}
These are functors on all actual flag-preserving
maps which preserve $U$.

To check that these are the full remaining
equations, write $b_{j-1}:O_{j-1}\to E_j$
and $a_j:E_j\to O_j$ for the representation
maps.  Once all odd markings are fixed, set
\begin{equation}\label{eq:mix:even-trace-cotrace}
 T_j=b_{j-1}(U_{O_{j-1}}),\qquad
 Q_j=a_j^{-1}(U_{O_j}).
\end{equation}
The zero relation $a_jb_{j-1}=0$ gives
$T_j\subseteq Q_j$.  Every possible even
marking is uniquely the inverse image of an
arbitrary $S$-subspace of $Q_j/T_j$.
On the group at $O_{j-1}$ the quotient is
its right value in \eqref{eq:mix:odd-residuals};
on the group at $O_j$ it is its left value;
even stalks contribute their whole value.
Consequently
\begin{equation}\label{eq:mix:even-residual-sum}
 Q_j/T_j=
 W_{\mathrm{right}}(O_{j-1})\oplus
 \mathcal T(\text{even stalks at }E_j)\oplus
 W_{\mathrm{left}}(O_j).
\end{equation}
Every lower map preserving the odd markings
preserves \eqref{eq:mix:even-trace-cotrace}.
It preserves the original even marking if
and only if its induced quotient map
preserves the selected subspace of
\eqref{eq:mix:even-residual-sum}.  This
includes maps invisible in the quotient.
Every cross map between distinct even vertices factors through an
already fixed odd marking, so its preservation condition follows.
The own scalar action $S\cdot 1_{E_j}$ at each even vertex is
retained: every selected $S$-subspace is automatically preserved by
this action.

\begin{lemma}[All odd atoms and the unique bridge]
\label{lem:mix:odd-atoms}
The category obtained by prescribing all odd
markings is finite.  In its effective full
ordinary category every primitive own ring
is $D$ or the sector field $S$.
Each primitive has either zero even residual
support, one even residual support, or the
following unique type with two neighbouring
residual supports:
\[
 \begin{array}{c|c|c|c}
 &\text{number of through copies}&\text{odd marking}
                          &\text{whole own ring}\\\hline
 \mathrm{UP}&2&F(1,u)&F=S\\
 \mathrm{DOWN}&1&L&L=S.
 \end{array}
\]
The copies are of the old through coefficient type at this odd vertex.
Both residuals of
this object are $S$-lines with the same
entire $S$-matrix action at all
multiplicities.  We call this object the
bridge at the vertex.
\end{lemma}
\begin{proof}
Projections onto the old odd groups and
the even stalk groups preserve all odd
markings, because only the one odd group
has a value at its vertex.  They give
actual object decompositions; cross maps
between groups are still retained.
It suffices first to normalize one odd
marking together with its flag
\eqref{eq:mix:odd-flag}.

The marking has the following intrinsic data.  In UP identify
$F\otimes_DV$ with $V\oplus uV$ and set
\[
 C_U=U\cap V,\qquad S_U=\operatorname{pr}_uU.
\]
Both coefficients of a vector $x+uy\in U$ belong to $S_U$, since
$u(x+uy)=\gamma y+ux\in U$.  Modulo $C_U$, the rule
$T_U(\bar y)=\bar x$ is well-defined and $D$-linear.  Multiplying
by $u$ gives $T_U^2=\gamma I$, so it makes $S_U/C_U$ an
$F$-space.  Conversely the exact reconstruction is
\[
 U=\{x+uy:x,y\in S_U,\quad \bar x=T_U\bar y\}.
\]
Indeed a lift with a prescribed $y$ exists by the definition of
$S_U$, and its ambiguity is exactly $C_U$.  A $D$-map preserves
$U$ if and only if it preserves $C_U\subseteq S_U$ and its
induced map on $S_U/C_U$ is $F$-linear.

In DOWN write $D=L(u)$ and put
\[
 C_U=U\cap uU,\qquad S_U=U+uU.
\]
These are $D$-spaces.  The image $U/C_U$ is an $L$-form in
$S_U/C_U$: multiplication gives the isomorphism
\[
 D\otimes_L(U/C_U)\xrightarrow{\sim}S_U/C_U.
\]
For injectivity, if $x+uy\in C_U$ with $x,y\in U$, then
$uy\in U$ and hence $y\in U\cap uU=C_U$; subsequently $x\in C_U$.
Surjectivity is the definition of $S_U$.  A $D$-map preserves $U$
exactly when it preserves $C_U,S_U$ and their middle $L$-form.

Choose complements with $V=A\oplus B\oplus C_U$ and
$S_U=B\oplus C_U$.  In DOWN one may take $B$ to be the $D$-span
of lifts in $U$ of an $L$-basis of $U/C_U$; in UP the displayed
reconstruction gives the induced middle marking on any such
complement.  The $A$-mark is zero, the $C_U$-mark is full, and
the middle is a sum of the standard field or form blocks.  Thus
the complete unflagged one-point types are
\begin{equation}\label{eq:mix:ABC}
\begin{array}{c|ccc}
 &A&B&C\\\hline
\mathrm{UP}&(D,0)&(D^2,F(1,u))&(D,F)\\
\mathrm{DOWN}&(D,0)&(D,L)&(D,D).
\end{array}
\end{equation}
These include the zero and full markings.
For UP, at a $B$-multiplicity $b$, put
\begin{equation}\label{eq:mix:iota-q}
 \iota_b=\binom{I_b}{uI_b},\qquad
 q_b=(uI_b,I_b),\qquad
 R(P,Q)=\begin{pmatrix}P&Q\\\gamma Q&P\end{pmatrix}.
\end{equation}
At arbitrary rectangular multiplicities,
$M\iota_b=\iota_{b'}Z$ is equivalent to
$M=R(P,Q)$ and $Z=P+uQ$: comparing the
coefficients of $1,u$ gives
$M_{21}=\gamma M_{12}$ and $M_{22}=M_{11}$.
Thus the whole $B$-to-$B$ Hom is the
regular $F$-rectangle.  In DOWN it is
the entire $L$-rectangle, since a
$D$-matrix preserves the form $L^b$
exactly when every entry lies in $L$.
In both types all forward Hom spaces
$A\to B$, $A\to C$, $B\to C$ are
full $D$-rectangles, and all reverse
spaces are zero.  The reverse zeros
follow respectively from the full
$D$-support and zero $D$-core of the
proper generic mark.  In UP the whole
preserving matrix is therefore
\[
 \begin{pmatrix}
 D_{AA}&0&0\\D_{BA}&R(P,Q)&0\\D_{CA}&D_{CB}&D_{CC}
 \end{pmatrix},
\]
and in DOWN its middle diagonal block
is an arbitrary $L$-matrix.  Every
other displayed block is unrestricted
over $D$.

Normalize the marking by the actual
projectors of Lemma~\ref{lem:mix:projectors}
and transport the flag.  All forward
rectangles just computed allow the
transported flag to be split
simultaneously across $A,B,C$.
Here is the needed simultaneous
construction.  For a flag $Z_s$ in
$V_1\oplus V_2$, choose a basis adapted
to the flag $\operatorname{pr}_1Z_s$.
Lift each basis vector to $Z_s$ at
its first entry stage.  These lifts
give one $D$-map $h:V_1\to V_2$,
after extension outside the last
projection, such that for every $s$
\[
 Z_s=\operatorname{graph}
       (h|_{\operatorname{pr}_1Z_s})
                \oplus(Z_s\cap V_2).
\]
The unit $(v,w)\mapsto(v,w-hv)$
splits every stage.  Use it first
from $A$ to $B\oplus C$ and then
from $B$ to $C$.  These are all
allowed full rectangles, hence
ordinary units preserving the
normalized marking.  We are working
in the equivalent category with
the transported arbitrary flag;
the final projectors transport
back to actual projectors of the
original flagged object.

On $A$ and $C$, split the resulting
$D$-flag into one-dimensional
grades.  On the UP $B$-part its
ordinary maps are $F$-linear, so
part (i) of
Lemma~\ref{lem:mix:projectors}
applies to the $D$-flag in this
$F$-space.  Its atoms are an
unrefined $F$-line whose underlying
$D$-plane enters at one grade,
with whole own field $F$, or an
$F$-line whose $D$-plane enters
at two distinct grades through
an intermediate $D$-line, with
whole own field $D$.  On the DOWN
$B$-part apply part (ii): its
atoms are an $L$-rank-one form
with one entry grade and own
field $L$, or an $L$-rank-two
form with a generic $D$-line
followed at a distinct grade by
the full $D$-plane and own field
$D$.  Together with the $A,C$
grades, this is a finite list
and exhausts all objects.

For UP the generic line satisfies,
for every proper $D$-line
$P\subset D^2$,
\[
 F(1,u)\cap(F\otimes_DP)=0,
 \qquad F(1,u)+(F\otimes_DP)=F^2.
\]
The first follows because a
$D$-defined nonzero line cannot
contain $(1,u)$ up to an
$F$-scalar; the second follows
by dimension.  Thus a $B$-atom
has nonzero left residual only
if its whole underlying plane
is in $H$, and nonzero right
residual only if $K$ is zero
on it.  For the DOWN rank-two
atom, with $Q=D(1,u)$, one has
\[
 L^2\cap Q=0,\qquad L^2+Q=D^2.
\]
These give the same conditions
on its two residuals.  A
rank-one DOWN $B$-atom obeys
them as well.

Both residuals can therefore
be nonzero only when every
entry grade of the atom lies
in $H/K$.  This is impossible
when $H\subseteq K$.  When a
through type is present,
\eqref{eq:mix:HK-through}
gives just one flag grade in
$H/K$.  A refined UP atom and
a rank-two DOWN atom have
two strictly different entry
grades and cannot fit there.
The sole possibilities are
the unrefined UP $B$-atom
and the rank-one DOWN
$B$-atom in the statement.
$A$ has no left residual
and $C$ has no right
residual.  All remaining
atoms thus have at most
one residual support; those
with no support are retained.

Finally the complete UP
rectangle satisfies
\begin{equation}\label{eq:mix:bridge-action}
 q_b\iota_b=0,\qquad
 R(P,Q)\iota_b=\iota_{b'}(P+uQ),\qquad
 q_{b'}R(P,Q)=(P+uQ)q_b.
\end{equation}
For the regular operator
$T_b=\left(\begin{smallmatrix}0&I_b\\\gamma I_b&0\end{smallmatrix}\right)$,
one also has
\[
 N_b=\iota_bq_b=uI-T_b,\qquad
 \im N_b=\ker N_b=\im\iota_b.
\]
Thus $N_b$ identifies the quotient port with the subspace port;
the identity $N_{b'}R(P,Q)=R(P,Q)N_b$ makes this identification
natural at every rectangular multiplicity.  These equations
identify both bridge ports with the same entire $F$-matrix action.
In DOWN
the coefficient functional
$\tau(1)=0$, $\tau(u)=1$
identifies $D/L$ with $L$;
every $L$-matrix acts the
same way on the marked
$L$-form and this quotient.
Evaluation at the odd vertex
was faithful on its whole
group, so the own fields
computed here are the entire
effective ordinary own rings.
The original own rings map onto these fields through the
previously established nilpotent action comparisons.
\end{proof}

\begin{lemma}[Every required rectangular lift]
\label{lem:mix:bridge-rectangles}
At an even vertex $E_j$, let $R_j$ be any
multiplicity of the bridge at $O_j$, let
$L_j$ be any multiplicity of the bridge
at $O_{j-1}$, and let $P_j$ be any sum
of all odd atoms and even stalks whose
sole residual support is $E_j$.  Write
$W_j$ for the residual functor at $E_j$.
Absent groups are omitted.  The whole
ordinary maps induce surjections
\begin{align}
 \Hom(R_j,P_j)&\twoheadrightarrow
       \Hom_S(W_jR_j,W_jP_j),\label{eq:mix:RP}\\
 \Hom(P_j,L_j)&\twoheadrightarrow
       \Hom_S(W_jP_j,W_jL_j),\label{eq:mix:PL}\\
 \Hom(R_j,L_j)&\twoheadrightarrow
       \Hom_S(W_jR_j,W_jL_j).\label{eq:mix:RL}
\end{align}
These assertions include every rectangular
size and every local atom in
Lemma~\ref{lem:mix:odd-atoms}, including
the DOWN rank-two atoms.  Every lift
in any of these Hom spaces has zero
induced action on $W_k$ for $k\ne j$.
\end{lemma}
\begin{proof}
The coefficient isomorphisms underlying the lifts are, for every
$D$-space $W$,
\[
\begin{aligned}
 \Hom_D(D^2,W)&\xrightarrow{\sim}
       \Hom_F(F\iota,F\otimes_DW),&f&\longmapsto f_F|_{F\iota},\\
 \Hom_D(W,D^2)&\xrightarrow{\sim}
       \Hom_F(F\otimes_DW,F),&f&\longmapsto qf_F
\end{aligned}
\]
in UP, and
\[
 \Hom_D(D,W)\xrightarrow{\sim}\Hom_L(L,W),\quad f\longmapsto f|_L,
 \qquad
 \Hom_D(W,D)\xrightarrow{\sim}\Hom_L(W,L),\quad f\longmapsto\tau f
\]
in DOWN.  The UP identities are the unique expansion of each
coefficient as $a+ub$.  In DOWN the first is determined on the
standard basis, and the second follows from the nondegenerate
pairing $\tau(xy)$; its coefficient matrix in the basis $1,u$ is
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
All these identities apply entrywise to arbitrary rectangular
multiplicities.  We now verify that the required maps satisfy all
remaining flag and odd-mark equations.

First consider maps in the same odd
group, and let $t$ be its unique
through grade.  A left-active local
$B$-atom has all its entry grades
at or before $t$, as does a
left-active $C$-atom.  Thus every
unflagged map from the bridge at
grade $t$ to it preserves the flag.
Likewise all entry grades of a
right-active $A$- or $B$-atom are
at or after $t$, so its entire
unflagged Hom to the bridge
preserves the flag.  The following
calculations consequently concern
the complete allowed rectangles.

In UP, from a bridge to a
left-active $B$-atom, the action
on the marking is $P+uQ$ in
\eqref{eq:mix:bridge-action},
giving every $F$-matrix.  From
a bridge to a $C$-atom an
arbitrary row block gives
\begin{equation}\label{eq:mix:up-row-column}
 (A,B)\iota_b=A+uB.
\end{equation}
Every coefficient of $F$ has a
unique such expression.  In the
reverse boundary direction,
from a right-active $B$-atom to
the bridge, the quotient action
is again every $P+uQ$.  From an
$A$-atom an arbitrary column
block gives
\[
 q_b\binom AB=uA+B,
\]
again every $F$-rectangle.  All
sizes of $A,B,P,Q$ are the
required source-to-target sizes;
no equality of multiplicities
is imposed.

In DOWN, $B$-to-$B$ maps are
all $L$-matrices, including
those to or from a rank-two
atom.  They give every
$L$-linear rectangle on the
marked forms and on the
coordinatewise quotients
$(D/L)^r$.  A bridge-to-$C$
map is an arbitrary $D$-matrix.
Its values on the standard
$L$-basis of the bridge form
can be prescribed arbitrarily
in the whole $D$-valued target,
so it gives every $L$-linear
rectangle, including targets
of $L$-dimension two per
underlying $D$-coordinate.
For an $A$-to-bridge map,
write the arbitrary $D$-matrix
as $A+uB$ with $L$-entries.
For an input $x_0+ux_1$,
\begin{equation}\label{eq:mix:down-coefficients}
 \tau\bigl((A+uB)(x_0+ux_1)\bigr)
       =Bx_0+Ax_1.
\end{equation}
The independent matrices
$A,B$ give every $L$-linear
map from this ambient
$D$-space to the bridge
quotient.  This proves all
same-odd assertions.

Now take two different odd
groups sharing $E_j$.  An
interval from the right
group starts at $E_j$ and
an interval from the left
group ends there.  By
\eqref{eq:mix:interval-hom}
their whole cross image is
an arbitrary $D$-matrix
supported only at $E_j$.
It is zero at both odd
vertices, and therefore
automatically preserves
their markings.  The same
calculation gives all maps
from a right group to an
even stalk and from that
stalk to a left group.

For UP, if the target is
a bridge, any such ambient
$D$-matrix $C$ gives
\begin{equation}\label{eq:mix:cross-up-target}
 q_bC=uC_{\mathrm{top}}+C_{\mathrm{bottom}}.
\end{equation}
This is every $F$-linear map
on the scalar extension of
the source ambient even
space.  A prescribed map
on the source residual
subspace extends to that
ambient $F$-space; its
coefficients in $1,u$ then
give the required actual
$D$-matrix.  If the source
is a bridge, write
$C=(C_{\mathrm{left}},C_{\mathrm{right}})$.
Then
\begin{equation}\label{eq:mix:cross-up-source}
 C\iota_a=C_{\mathrm{left}}+uC_{\mathrm{right}}.
\end{equation}
A desired map to the target
residual quotient has an
$F$-linear lift to its
ambient even space, and
this formula realizes that
lift.  In particular, for
two bridges an arbitrary
$\Xi=A+uB\in\Mat_{b\times a}(F)$
is realized by
\begin{equation}\label{eq:mix:cross-up-bridges}
 C=\begin{pmatrix}0&0\\A&B\end{pmatrix},
 \qquad q_bC\iota_a=\Xi.
\end{equation}

For DOWN, when the target
is a bridge, formula
\eqref{eq:mix:down-coefficients}
realizes every $L$-linear
map from the ambient
$D$-space to its quotient.
Extend a desired map from
the source residual
subspace $L$-linearly to
the ambient space, and
read off its independent
coefficient matrices
$A,B$.  When the source
is a bridge, prescribe
the images of its
standard $L$-basis to be
representatives of the
desired target quotient
classes.  These images
extend uniquely to a
$D$-linear map on its
ambient $D$-basis.  For
two bridges an arbitrary
$L$-matrix $\Xi$ is
realized simply by
\begin{equation}\label{eq:mix:cross-down-bridges}
 C=u\Xi,\qquad \tau(C|_{L^a})=\Xi.
\end{equation}
These calculations include
rectangles with different
source and target sizes.

For all local summands
together, choose these
blocks independently and
assemble them with the
actual biproduct
inclusions and projections.
Flag and odd-marking
preservation are blockwise,
so this proves the three
whole-group surjections
\eqref{eq:mix:RP}--\eqref{eq:mix:RL}.

Finally the residual
supports of the source
and target of each such
map intersect only at
$E_j$.  For $k\ne j$,
one of their $W_k$-values
is zero.  Hence
\begin{equation}\label{eq:mix:other-residual-zero}
 W_k(f)=0\qquad(k\ne j)
\end{equation}
for every lift $f$ in
the indicated ordinary
Hom. A
same-odd map can still
be nonzero at another
old even coordinate.
For example an UP
bridge-to-$C$ row may
act there, but the
target right residual
is zero because its
marking is full.
\end{proof}

\subsection{Simultaneous even decompositions and the return}

\begin{proposition}[The quadratic terminal]
\label{prop:mix:quadratic-terminal}
The complete subrepresentation category on
the effective short-interval data of
Lemma~\ref{lem:mix:thin-intervals} is finite.
Every one of its objects is an actual
direct sum of objects supported on a
single local even group, a single bridge,
or a zero-residual odd atom.
\end{proposition}
\begin{proof}
Normalize all odd markings using
Lemma~\ref{lem:mix:odd-atoms}.  Retain
all morphisms of this finite ordinary
category.  Decompose the fixed odd
object into the bridge groups, the
groups $P_j$ of atoms with sole
residual support $E_j$, and the
joint-zero group $Z$.  These are actual biproduct summands, even when two different
atoms use copies of the same earlier coefficient object.  Whenever
an earlier nilpotent action comparison is present, first lift this
complete orthogonal idempotent system.  Fullness then lifts every
required map between the chosen corners, so the following
calculations hold in the actual ordinary coefficient algebra.

At row $j$ the remaining datum
is an arbitrary $S$-subspace
\[
 U_j\subseteq W_jR_j\oplus W_jP_j\oplus W_jL_j.
\]
Use graph splitting first for
$W_jR_j$ against
$W_jP_j\oplus W_jL_j$.
Explicitly choose a linear
section of the projection of
$U_j$ to $W_jR_j$, extend its
other component to that whole
space, and subtract this map.
By \eqref{eq:mix:RP} and
\eqref{eq:mix:RL} the required
map lifts to an actual
ordinary morphism
$f:R_j\to P_j\oplus L_j$.
Inside the fixed odd object
put
\begin{equation}\label{eq:mix:true-corner}
 h=i_{P_j\oplus L_j}\,f\,p_{R_j}.
\end{equation}
The summands are disjoint,
so
\begin{equation}\label{eq:mix:true-square-zero}
 p_{R_j}i_{P_j\oplus L_j}=0,
 \qquad h^2=0,\qquad (1-h)^{-1}=1+h.
\end{equation}
Thus the desired graph
operation is an actual
ordinary unit. It splits
$U_j$ into its first
component and a subspace
of $W_jP_j\oplus W_jL_j$.
Use \eqref{eq:mix:PL}
and a second disjoint
summand corner to split
this remaining subspace.
These two operations
make $U_j$ a direct
sum across its three
groups, without requiring
any extra internal
automorphism of $P_j$.

By \eqref{eq:mix:other-residual-zero},
each unit acts as the
identity at all other
residual rows.  Process
every $j$.  A later
operation cannot change
an earlier splitting.

After these operations,
the fixed projections
onto each whole bridge,
each $P_j$, and $Z$
preserve every even
residual subspace.
They already preserve
all odd markings.
Equations
\eqref{eq:mix:even-trace-cotrace}--\eqref{eq:mix:even-residual-sum}
show that the original
even markings are
their full inverse
images, so these
projections preserve
the entire original
subrepresentation.
If $g$ is the product
of the row units, the
projections on the
initial object are
\[
 g^{-1}e_Gg.
\]
They are ordinary
idempotents, mutually
orthogonal, and sum
to the identity.
They give the claimed
actual decomposition.
All cross Hom spaces
between the summands
are retained.

On a single bridge
of multiplicity $n$,
the entire odd
endomorphism ring is
$\Mat_n(S)$ with
identical action on
its two ports by
\eqref{eq:mix:bridge-action}
and its DOWN version.
The remaining data
are two $S$-subspaces
$A,B\subseteq S^n$.
Choose complements of
$A\cap B$ in $A$
and $B$, and a
complement of $A+B$
in the whole space.
They give the four
line types belonging
to neither subspace,
only the first,
only the second,
or both.  The
$S$-linear projectors
are actual bridge
endomorphisms.  Thus
there are four
indecomposable bridge
types.

For a local group
$P_j$, every primitive
has whole own field
$D$ or $S$ by
Lemma~\ref{lem:mix:odd-atoms},
and has nonzero
$W_j$-value.  That
field acts faithfully.
Take the entire
$W_j$-action only
at this terminal
stage.  Its kernel
has zero primitive
diagonal corners and
lies in the finite
categorical radical,
with a multiplicity-
independent nilpotence
exponent.  All its
effective primitive
own corners remain
division rings.

The fixed-shape
hypothesis needed
for Proposition
\ref{prop:mix:schurian}
also holds here.
A fixed sum of the
finitely many odd
atoms has a fixed
earlier lower shape.
Inverse-image
reconstruction of
the even markings
retains that shape
and the fixed odd
markings.  Every
isomorphism between
two such reconstructed
objects preserves
those odd markings,
so it already is
an isomorphism in
the whole normalized
odd category.
The inherited
fixed-shape finiteness
therefore gives
fixed-shape finiteness
for the actual local
one-evaluation category.
Proposition
\ref{prop:mix:schurian}
makes that category
finite, with its
full nilpotent
return included.

There are finitely
many local groups,
bridges, and
zero-residual odd
types.  The actual
decomposition just
proved shows that
their finite lists
generate every
terminal object.
This proves the
proposition.
\end{proof}

To lift the final decomposition through an earlier full nilpotent
action quotient, lift its complete orthogonal family of idempotents.
Equivalently, lift the summands and then lift $f$ between the chosen
corners by fullness. The disjoint-summand identities in
\eqref{eq:mix:true-corner}--\eqref{eq:mix:true-square-zero}
then hold in the original ring. Distinct biproduct positions give
disjoint corners even when their atoms use the same coefficient
object. The original endomorphism rings retain the kernels of the
nilpotent action comparisons.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:subspaces}]
Start with $\NF$ for the original raw-frame category.  Separate
zero-fibre pure coefficient objects and use the full initial action
comparison, whose kernel is uniformly nilpotent on the fixed active
palette.  The native own-layer theorem gives the matched and
unmatched alternatives of Lemma~\ref{lem:mix:unmatched}.  If all
live objects are matched, Theorem~\ref{thm:matched} applies.  The
common characteristic otherwise selects exactly the quadratic or
the cubic case.  Proposition~\ref{prop:mix:cubic} treats the latter
by the threshold order and actual two-group splitting.

In characteristic two, Lemma~\ref{lem:mix:quadratic-order} orders
all unmatched objects, including all fields and both polarities.
The complete flag projectors and full adjacent-bank splittings give
the finite restriction category of Lemma~\ref{lem:mix:flag-category},
with every cut and every admissible generic atom.  The first image
transpose and exact restriction interval give lower category
$\mathcal G$ and the actual matched upper palette $\mathcal B$.  The mixed rectangles and
Lemma~\ref{lem:mix:exceptional} give the actual grade windows and
exclude active long generics by Lemma~\ref{lem:mix:windows}.
The second image transpose, with equation
\eqref{eq:mix:second-element-square}, makes $\mathcal B$ the actual
lower category and $\mathcal G$ the upper category. The reflected
annihilator anti-equivalence then carries the upper category to the
increasing cut category $\mathcal G_{\rm ref}^{\op}$.  Both finite pure lists are recorded
separately.  Lemma~\ref{lem:mix:image} transports $\NF$ at fixed
shapes using one padded carrier at a time.

At each cut, Lemma~\ref{lem:mix:cut-deletion} uses the already
proved matched theorem and returns a finite actual lower generator.
Every primitive, including a zero evaluation, retains the original
residue $D$.  The natural quotient of
Lemma~\ref{lem:mix:window-natural} remains valid on these generators
and all their ordinary maps.  Full trace and cotrace give precisely
the defects of Lemma~\ref{lem:mix:defect}, with all the overlap maps,
short Hom spaces and long-factor relations described above.
Lemmas~\ref{lem:mix:thin-intervals} and \ref{lem:mix:clones}
then give the whole effective interval category: each primitive
belongs to a single interval in a single field sector, its whole
active own action is $D$, and the through type at each odd vertex
is unique with unrestricted multiplicity.

Normalize the odd markings by their actual projectors.  The full
port lifts of Lemma~\ref{lem:mix:bridge-rectangles} and the
orthogonal-corner shears of Proposition~\ref{prop:mix:quadratic-terminal}
split every object into local even groups, bridges and zero-residual
groups.  Bridge groups have the four two-subspace line types.  The
local groups have whole division own corners, so
Proposition~\ref{prop:mix:schurian}, including its full prinjective
return, gives a finite list for each.  All sectors and all joint-zero
types therefore supply one finite terminal list.

This process terminates on fixed finite upper data.  The initial
unmatched flag category has finitely many atoms.  Each cut step
removes one of its finitely many $D$-cuts; the returned lower list
may grow but creates no new upper label.  Every existing inactive
long value stays zero under restrictions, quotients and summands.
Each odd group is normalized once and each even row is processed
once.  The local terminal classification is a use of
Proposition~\ref{prop:mix:schurian}, with no further subspace
recursion.  These finite counts complete the quadratic branch.

Return through each trace/cotrace interval by its full inverse
image, undo the reflected indexing, and lift through the two full
image comparisons and every whole action comparison.  On the
corresponding pure-free subcategories their uniformly nilpotent
kernels lift the decompositions and reflect isomorphisms.  Adjoining
the separately recorded finite pure lists gives finite generators
of the whole preceding categories.  The two arrow reversals cancel.
For each returned generator its ordinary endomorphism algebra is
the entire algebra of the original commuting-square equations,
including all cross Hom spaces and all maps in the comparison
kernels.  Later bifunctors, in particular $\Ext$, use these actual
generators and their whole endomorphism algebras.

Finally restore the original zero-fibre pure targets.  Any raw
frame $u:U\to V(X)$ splits, by a vector-space complement to
$\ker u$, as its monic image frame and the pure source
$(\ker u,0,0)$.  The latter has the single indecomposable type
$(D,0,0)$.  This proves finite representation type for every raw
frame, with nonmonic maps and pure objects included, and hence for
the full subspace category as asserted.
\end{proof}

\section{The global argument}\label{sec:global}

Throughout this section $O$ is a commutative local Artin ring with maximal ideal $\mathfrak m$ and separably closed residue field $k=O/\mathfrak m$, and $A$ is a finite $O$-algebra satisfying $\Nprop$. A brick is a nonzero module whose endomorphism ring is a division ring. A torsion class in $\modu A$ is a full subcategory closed under quotients, extensions and finite direct sums. For a class $\mathcal U$, write
\begin{align*}
 \mathcal U^\perp&=\{Y:\Hom_A(U,Y)=0\text{ for every }U\in\mathcal U\},\\
 {}^\perp\mathcal U&=\{X:\Hom_A(X,U)=0\text{ for every }U\in\mathcal U\}.
\end{align*}
A full subcategory is wide if it is closed under extensions and under the kernels and cokernels of its morphisms. For a class $\mathcal S$, $\Filt(\mathcal S)$ consists of the modules admitting a finite filtration with factors in $\mathcal S$.

\subsection{A minimal infinite quotient has finitely many bricks}

\begin{lemma}\label{lem:glob:rational-cone}
Let $K\subseteq\mathbb R^n$ be a closed rational polyhedral cone and $q$ a quadratic form with rational coefficients. If $q(v)>0$ for every nonzero $v\in K\cap\mathbb Z^n$, then there is $\epsilon>0$ such that
\[
 q(x)\geq\epsilon\|x\|^2\qquad(x\in K).
\]
\end{lemma}
\begin{proof}
If $K=\{0\}$, take $\epsilon=1$. Suppose $K\ne\{0\}$. Homogeneity gives positivity at every nonzero rational point of $K$, and rational approximation gives nonnegativity on $K$. Suppose $q(x)=0$ for some nonzero $x\in K$. Let $F$ be the smallest face of $K$ containing $x$ and $V$ its linear span. The point $x$ is in the relative interior of $F$. For each $y\in V$, both $x+ty$ and $x-ty$ belong to $F$ for all sufficiently small positive $t$. Writing $b$ for the symmetric polar form of $q$, nonnegativity of
\[
 q(x+ty)=2t b(x,y)+t^2q(y)
\]
for both signs of $t$ gives $b(x,y)=0$. The subspace
\[
 W=\{z\in V:b(z,V)=0\}
\]
is rational, because $V$ and $b$ are rational. Its rational points are dense. A nonzero rational point $z\in W$ sufficiently close to $x$ lies in the relative interior of $F$, and $q(z)=b(z,z)=0$. Clearing denominators contradicts the hypothesis. Thus $q$ is positive on $K\setminus\{0\}$. Its minimum on the compact set $K\cap\{\|x\|=1\}$ is positive, which proves the assertion.
\end{proof}

\begin{proposition}\label{prop:glob:bricks}
Suppose $A$ is representation-infinite and every proper quotient of $A$ is representation-finite. Then $A$ has only finitely many bricks up to isomorphism.
\end{proposition}
\begin{proof}
For a brick $M$, every element of $\mathfrak m$ acts as a nilpotent element of the division ring $\End_A M$, and hence acts as zero. If $\mathfrak mA\ne0$, all bricks are modules over the representation-finite proper quotient $A/\mathfrak mA$, proving the proposition in this case.

Suppose $\mathfrak mA=0$. Then $A$ is a finite-dimensional $k$-algebra. Its radical $J=J(A)$ is nonzero. Choose $s\geq1$ with $J^s\ne0$ and $J^{s+1}=0$, and set $I=J^s$, $B=A/I$. The algebra $B$ is representation-finite. Let $X_1,\ldots,X_t$ represent its indecomposables, and let $S_1,\ldots,S_r$ represent its simple modules. Set $D_i=\End_B S_i$.

For a module $M$, the exact sequence
\begin{equation}\label{eq:glob:canonical-I}
 0\longrightarrow IM\longrightarrow M\longrightarrow M/IM\longrightarrow0
\end{equation}
has a semisimple lower term and a $B$-module upper term. Write these terms as
\[
 X=\bigoplus_{j=1}^t X_j^{u_j},\qquad
 Y=\bigoplus_{i=1}^r S_i^{v_i}.
\]
For an extension $\xi:0\to Y\to M\to X\to0$, multiplication induces
\[
 \rho(\xi):I\otimes_B X\longrightarrow Y,
 \qquad a\otimes x\longmapsto a\widetilde x,
\]
where $\widetilde x$ is a lift of $x$. This is independent of the lift since $IY=0$. It is $B$-linear, and it depends linearly on $\xi$: pushouts, pullbacks and the fiber-product description of the Baer sum give addition and scalar multiplication of the displayed map. Its image is $IM$. Thus the extension has the canonical form \eqref{eq:glob:canonical-I} exactly when $\rho(\xi)$ is surjective.

Put
\[
 V_{ij}=\im\bigl[\Ext_A^1(X_j,S_i)
       \xrightarrow{\rho}\Hom_B(I\otimes_B X_j,S_i)\bigr],
 \qquad c_{ij}=\dim_{D_i}V_{ij}.
\]
These are left $D_i$-spaces by postcomposition. Since $JI=0$, the source $I\otimes_B X$ is semisimple. The $i$th row space of $\rho(\xi)$ is a direct sum of the spaces $V_{ij}^{u_j}$. A map to $S_i^{v_i}$ is onto exactly when its $v_i$ component rows are $D_i$-linearly independent. Each of these rows can be chosen independently and lifted to the corresponding extension class. Consequently the locus of canonical extensions is nonempty exactly when
\begin{equation}\label{eq:glob:feasible-cone}
 u_j,v_i\geq0,
 \qquad v_i\leq\sum_j c_{ij}u_j\quad(1\leq i\leq r).
\end{equation}
When nonempty, it is an open subset of the whole $k$-space $\Ext_A^1(X,Y)$, since surjectivity is a rank condition.

The middle terms for fixed $(u,v)$ have one fixed $k$-dimension. By $\Nprop$ they have finitely many isomorphism classes. Every isomorphism between these middle terms preserves $IM$, and therefore induces isomorphisms of both endpoints. Conversely, endpoint isomorphisms identifying extension classes lift to an isomorphism of the middle terms. Thus the canonical extension locus has finitely many orbits under $\Aut_B(X)\times\Aut_B(Y)$. The common central $k^\times$ stabilizes every class. Lemma~\ref{lem:orbit-dimension} gives
\begin{equation}\label{eq:glob:q}
 q(u,v)=\dim_k\End_B(X)+\dim_k\End_B(Y)
                  -\dim_k\Ext_A^1(X,Y)\geq1
\end{equation}
at every nonzero integral shape satisfying \eqref{eq:glob:feasible-cone}. Additivity of $\Hom$ and $\Ext^1$ makes $q$ an integral quadratic form. The inequalities \eqref{eq:glob:feasible-cone} define a rational polyhedral cone $K$. Lemma~\ref{lem:glob:rational-cone} yields $q(u,v)\geq\epsilon\|(u,v)\|^2$ on $K$.

For a canonical extension $\xi$, the kernel of
\[
 \End_B(X)\oplus\End_B(Y)\longrightarrow\Ext_A^1(X,Y),
 \qquad (a,b)\longmapsto b_*\xi-a^*\xi,
\]
is the space of endpoint pairs which lift to middle endomorphisms. This follows directly from the pullback-pushout description of equality of extension classes. Its dimension is at least $q(u,v)$, and $\End_A(M)$ maps onto it. Therefore
\[
 \epsilon\|(u,v)\|^2\leq q(u,v)\leq\dim_k\End_A(M).
\]
If $M$ is a brick and $0\ne m\in M$, evaluation $f\mapsto f(m)$ embeds $\End_A(M)$ into $M$: a nonzero $f$ is invertible and cannot kill $m$. The fixed finite endpoint lists give a constant $C$ with $\dim_k M\leq C\|(u,v)\|$. It follows that $\|(u,v)\|\leq C/\epsilon$ for every brick. Their dimensions are bounded, so $\Nprop$ gives finitely many bricks.
\end{proof}

\subsection{The wide category of a torsion cover}

For a torsion class $\mathcal U$ and a finite module $M$, its torsion submodule $t_{\mathcal U}M$ is the sum of the submodules of $M$ which belong to $\mathcal U$. This sum is finite and belongs to $\mathcal U$: sums are quotients of finite direct sums. Its quotient belongs to $\mathcal U^\perp$. Indeed, the inverse image of a nonzero image of a map $U\to M/t_{\mathcal U}M$ would be an extension of two objects of $\mathcal U$, contradicting maximality. Every module map preserves these torsion submodules.

\begin{lemma}\label{lem:glob:brick-filtration}
If $S$ is a brick, then $\Filt(S)$ is a full wide subcategory of $\modu A$.
\end{lemma}
\begin{proof}
First consider a nonzero map $a:S\to Z$ with $Z$ filtered by $S$. Choose a last step $0\to Z'\to Z\xrightarrow{p}S\to0$. If $pa\ne0$, it is invertible, so $a$ is a split monomorphism with cokernel isomorphic to $Z'$. If $pa=0$, apply induction to $S\to Z'$; it is monic and its cokernel is filtered. The cokernel of $a$ is then an extension of $S$ by that filtered cokernel. This proves that every such $a$ is monic with filtered cokernel.

Dually, a nonzero map $b:Z\to S$ is epic with filtered kernel. Explicitly, restrict it to the first $S$ in a filtration of $Z$. A nonzero restriction is invertible and splits off that factor. A zero restriction makes $b$ factor through the quotient; induction then expresses its kernel as an extension of the first $S$ by a filtered module.

Now let $f:X\to Y$ be a morphism between filtered modules, and choose a first factor $S\subseteq X$. If $f|_S=0$, pass to $X/S$. Induction gives filtered image and cokernel, and the kernel of $f$ is an extension of the kernel of the induced map by $S$. If $f|_S\ne0$, the first paragraph identifies $S$ with a submodule $f(S)$ whose quotient in $Y$ is filtered. Apply induction to $X/S\to Y/f(S)$. The snake lemma identifies its kernel and cokernel with those of $f$; the image of $f$ is an extension of the image of the induced map by $f(S)$. This proves closure under kernels, images and cokernels. Closure under extensions follows by concatenating filtrations.
\end{proof}

\begin{lemma}\label{lem:glob:torsion-cover}
If $A$ has finitely many bricks, its lattice of torsion classes is finite. For every cover $\mathcal U\lessdot\mathcal V$ in the lattice of torsion classes of $\modu A$, one has
\[
 \mathcal W=\mathcal V\cap\mathcal U^\perp=\Filt(S)
\]
for a brick $S$, and $\mathcal W$ is a full wide category with one simple object.
\end{lemma}
\begin{proof}
A torsion class is generated under extensions by the bricks it contains. To prove this, induct on module length. Decomposable objects reduce to their summands, which are quotients. If an indecomposable $M$ is not a brick, choose a nonzero nonunit $f\in\End M$. Its image and cokernel are nonzero proper quotients of $M$, and
\[
 0\longrightarrow\im f\longrightarrow M\longrightarrow\coker f\longrightarrow0
\]
completes the induction. A finite set of bricks has only finitely many subsets, so there are finitely many torsion classes.

For a cover, $\mathcal W$ contains a nonzero module: take the nonzero quotient $M/t_{\mathcal U}M$ of $M\in\mathcal V\setminus\mathcal U$. Choose $S\in\mathcal W$ of smallest positive ordinary length. An image of an endomorphism of $S$ is both a quotient of $S$, hence in $\mathcal V$, and a submodule of $S$, hence in $\mathcal U^\perp$. Minimality makes every nonzero endomorphism invertible. Thus $S$ is a brick. Every proper quotient of $S$ belongs to $\mathcal U$, since its nonzero $\mathcal U$-torsion-free quotient would contradict the choice of $S$.

The class $\mathcal V\cap{}^\perp S$ is a torsion class containing $\mathcal U$ and excluding $S$. The cover property makes it equal to $\mathcal U$. It follows that every nonzero object of $\mathcal W$ has a nonzero map to $S$. Also $\Filt(\mathcal U\cup\{S\})$ is quotient-closed: the image filtration of a quotient has factors which are quotients of objects of $\mathcal U$ or of $S$, and each such factor belongs to $\mathcal U\cup\{S\}$. This torsion class properly contains $\mathcal U$ and is contained in $\mathcal V$. Therefore
\begin{equation}\label{eq:glob:cover-filtration}
 \mathcal V=\Filt(\mathcal U\cup\{S\}).
\end{equation}

We prove $\mathcal W\subseteq\Filt(S)$ by induction on ordinary length. In a last step $0\to N\to M\to C\to0$ of \eqref{eq:glob:cover-filtration}, with $M\in\mathcal W$, the module $N$ belongs to $\mathcal W$ and is filtered by $S$ by induction. If $C=S$, the assertion follows. Suppose $C\in\mathcal U$. Choose a nonzero $a:M\to S$. Its restriction to $N$ is nonzero, since otherwise $a$ would factor through $C$ and $\Hom_A(C,S)=0$. Lemma~\ref{lem:glob:brick-filtration} makes $a|_N$ epic with filtered kernel $K$. Put $H=\ker a$. The snake lemma gives $0\to K\to H\to C\to0$, so $H\in\mathcal V$; as a submodule of $M$, it belongs to $\mathcal U^\perp$. Its shorter length gives $H\in\Filt(S)$ by induction, and $0\to H\to M\to S\to0$ finishes the proof. The reverse inclusion follows from extension closure. Lemma~\ref{lem:glob:brick-filtration} proves wideness, and an $S$-filtration shows that $S$ is its unique simple object.
\end{proof}

\subsection{A finite injective cogenerator}

\begin{lemma}\label{lem:glob:finite-cogenerator}
Let $\mathcal U\lessdot\mathcal V$ be a torsion cover with $\mathcal U$ finite, and put $\mathcal W=\mathcal V\cap\mathcal U^\perp$. Then $\mathcal W$ has a finite injective cogenerator and is equivalent, as an $O$-linear abelian category, to $\modu R$ for a local Artin $O$-algebra $R$.
\end{lemma}
\begin{proof}
Write $\mathcal U=\add M_0$. A finite list of $O$-generators of $\Hom_A(A,M_0)$ gives a left $\mathcal U$-approximation $A\to M_0^n$: every map from $A$ to an object of $\mathcal U$ factors through it. Choose a left-minimal such approximation $f:A\to P$. To obtain minimality, if $ef=f$ for a noninvertible endomorphism $e$ of the target, use its Fitting decomposition. The nilpotent summand of $e$ has zero component of $f$ and can be deleted. Length decreases at each deletion.

The module $P$ is Ext-projective in $\mathcal U$. For an extension $0\to T\to E\xrightarrow{v}P\to0$ with $T\in\mathcal U$, projectivity of $A$ lifts $f$ to $a:A\to E$. Since $E\in\mathcal U$, write $a=bf$ for $b:P\to E$. Then $vb f=f$, so $vb$ is invertible by left minimality and $b(vb)^{-1}$ splits $v$.

Take a minimal projective presentation
\[
 P_1\xrightarrow{d}P_0\xrightarrow{p}P\longrightarrow0,
 \qquad K=\ker d\subseteq J(A)P_1.
\]
For $T\in\mathcal U$ and $a:P_1\to T$, put $L=a(K)$. The induced map $P_1\to T/L$ kills $K$ and hence factors through $\im d$. Since $T/L\in\mathcal U$ and $\Ext_A^1(P,T/L)=0$, it extends to $P_0$. Lift this extension through $T\twoheadrightarrow T/L$ using projectivity of $P_0$, obtaining $h:P_0\to T$. For $b=a-hd$ one has
\[
 b(P_1)=L=b(K)\subseteq J(A)b(P_1)=J(A)L.
\]
Nakayama's lemma gives $L=0$ and $a=hd$. Thus $\Hom_A(P_0,T)\to\Hom_A(P_1,T)$ is onto for every $T\in\mathcal U$.

Choose $g:A\to P_0$ with $pg=f$. The map
\[
 \Hom_A(P_0,T)\longrightarrow
 \Hom_A(P_1,T)\oplus\Hom_A(A,T),
 \qquad h\longmapsto(hd,hg)
\]
is onto. Indeed, solve its first component by the preceding paragraph; the remaining map $A\to T$ factors through $f$, and adding a map $tp:P_0\to T$ corrects the second component without changing the first. Apply the duality \eqref{eq:nakayama-duality} and define
\begin{equation}\label{eq:glob:Q}
 Q=\ker\bigl[(\nu d,\nu g):\nu P_1\oplus\nu A\longrightarrow\nu P_0\bigr],
 \qquad q:Q\longrightarrow\nu A.
\end{equation}
Here $q$ is the restriction of the second projection. The surjectivity just proved makes
\[
 \Hom_A(T,\nu P_1\oplus\nu A)\longrightarrow\Hom_A(T,\nu P_0)
\]
injective. Therefore $Q\in\mathcal G:=\mathcal U^\perp$.

For $Y\in\mathcal G$, $\Hom_A(P,Y)=0$ implies that $\Hom_A(P_0,Y)\to\Hom_A(P_1,Y)$ is injective. Its dual is the surjection $\Hom_A(Y,\nu P_1)\to\Hom_A(Y,\nu P_0)$. Given $a:Y\to\nu A$, choose $b:Y\to\nu P_1$ with $(\nu d)b=-(\nu g)a$. The pair $(b,a)$ factors through $Q$ and lifts $a$ along $q$. Thus $q$ is a finite right $\mathcal G$-approximation of $\nu A$.

Delete Fitting summands on which $q$ vanishes to obtain a right-minimal approximation $q_0:Q_0\to\nu A$. The class $\mathcal G$ is closed under submodules and extensions. For $0\to Q_0\xrightarrow{i}E\to Y\to0$ with $Y\in\mathcal G$, injectivity of $\nu A$ extends $q_0$ to $a:E\to\nu A$. Write $a=q_0b$ by approximation. Then $q_0bi=q_0$, so $bi$ is invertible and the extension splits. Consequently $\Ext_A^1(\mathcal G,Q_0)=0$. Every $Y\in\mathcal G$ embeds into a finite sum of copies of $\nu A$. Factor its component maps through $q_0$; the resulting map $Y\to Q_0^n$ is still injective. Thus $Q_0$ is a finite relative injective cogenerator of $\mathcal G$.

Put $J_0=t_{\mathcal V}Q_0$. This is an object of $\mathcal W$, and $Q_0/J_0\in\mathcal V^\perp$. For $Y\in\mathcal W$, the exact sequence
\[
 \Hom_A(Y,Q_0/J_0)\longrightarrow\Ext_A^1(Y,J_0)
                         \longrightarrow\Ext_A^1(Y,Q_0)
\]
has both outer terms zero. Hence $J_0$ is injective in $\mathcal W$. Each component of an embedding $Y\hookrightarrow Q_0^n$ has image a quotient of $Y\in\mathcal V$, so it lands in $J_0$. This gives $Y\hookrightarrow J_0^n$; its cokernel lies in the wide category $\mathcal W$. Therefore $J_0$ is a finite injective cogenerator of $\mathcal W$.

The dual category $D_O\mathcal W$ has the finite projective generator $P_*=D_OJ_0$. Every object has a presentation by finite sums of $P_*$, since the kernels remain in this wide category. The functor $\Hom(P_*,-)$ is exact and faithful. A homomorphism of its values lifts on the finite free presentations and descends through the cokernels, proving fullness. Conversely, a finite presentation over $\End(P_*)^{\op}$ is realized by the cokernel of the corresponding map between sums of $P_*$. This proves essential surjectivity. Dualizing once more realizes $\mathcal W$ as the finite-module category of an Artin $O$-algebra. It has one simple object by Lemma~\ref{lem:glob:torsion-cover}; passing to its basic algebra makes that algebra local.
\end{proof}

\begin{lemma}\label{lem:glob:chain-ring}
Under the hypotheses of Lemma~\ref{lem:glob:finite-cogenerator}, the category $\mathcal W$ is finite.
\end{lemma}
\begin{proof}
Let $S$ be its simple object, $D=\End_A S$, and $E=\Ext_A^1(S,S)$. Since $\mathcal W$ is full and extension-closed, this is also its intrinsic extension space. Central elements of $\mathfrak m$ act as nilpotents in the division ring $D$ and hence kill $S$. Their endpoint action on $E$ is consequently zero. Thus $D$ and $E$ are finite $k$-spaces. Write $d=\dim_kD$ and $e=\dim_kE$.

A nonsplit $S$-by-$S$ extension has a unique simple subobject in $\mathcal W$. Two distinct simple subobjects would have zero intersection and their sum would be the whole object, splitting the extension. It follows that its middle term is indecomposable and every ordinary isomorphism of middle terms preserves this subobject. The nonzero classes in $E$, modulo $D^\times\times D^\times$, are therefore precisely the ordinary isomorphism classes of such middle terms. They all have $O$-length $2\ell_O(S)$, so $\Nprop$ gives finitely many orbits. The central subgroup $k^\times$ stabilizes each class. If $E\ne0$, Lemma~\ref{lem:orbit-dimension} gives
\[
 e\leq 2d-1.
\]
The dimensions of $E$ on either division-ring side are integers and $e$ is $d$ times either dimension. Hence each is at most one; this also holds if $E=0$.

Use the local Artin algebra $R$ of Lemma~\ref{lem:glob:finite-cogenerator}, and write $\mathfrak r=J(R)$, $\Delta=R/\mathfrak r$. Applying $\Hom_R(-,\Delta)$ to the projective cover $R\twoheadrightarrow\Delta$ gives
\[
 \Ext_R^1(\Delta,\Delta)
       \simeq\Hom_\Delta(\mathfrak r/\mathfrak r^2,\Delta).
\]
The restriction map from $\Hom_R(R,\Delta)$ is zero because $\mathfrak r$ kills $\Delta$. It follows that $\mathfrak r/\mathfrak r^2$ has left $\Delta$-dimension at most one. Its right dimension is the same, by taking dimensions over the common central field $k$. If it is zero, Nakayama gives $\mathfrak r=0$. Otherwise choose $x\in\mathfrak r\setminus\mathfrak r^2$. Nakayama on the two sides gives
\[
 \mathfrak r=Rx=xR,
 \qquad \mathfrak r^i=Rx^i=x^iR\quad(i\geq0).
\]
If $z\in\mathfrak r^i\setminus\mathfrak r^{i+1}$, write $z=ax^i=x^ib$. Both $a$ and $b$ are units, because a nonunit would put $z$ in $\mathfrak r^{i+1}$. Thus every element of valuation at least $i$ is a left and a right multiple of $z$. Choosing an element of least valuation in a nonzero one-sided ideal proves that the ideal equals $\mathfrak r^i$.

Every finite $R$-module has a finite presentation. Its matrix can be diagonalized by invertible row and column operations: choose a nonzero entry of least valuation, move it to the first diagonal position, clear its column by left divisibility, and clear its row by right divisibility. The second operation preserves the cleared column. Repeat on the remaining matrix. The cokernel is a direct sum of modules $R/\mathfrak r^i$, with the free module included by taking $i$ equal to the nilpotence index of $\mathfrak r$. These modules are uniserial because their submodules form a chain, and there are only finitely many of them. This proves that $\modu R$, and therefore $\mathcal W$, is finite.
\end{proof}

\subsection{Extension images for a torsion cover}

Let $\mathcal C$ and $\mathcal B$ be finite additive $O$-linear categories. Here finite means that there are only finitely many isomorphism classes of indecomposable objects, and all morphism modules have finite $O$-length. Let
\[
 H:\mathcal C\times\mathcal B^{\op}\longrightarrow\modu O
\]
be an additive $O$-balanced bifunctor. Write $H_X=H(X,-)$. Define $\mathcal S_{\mathcal C}(H)$ to have objects $(X,Z)$, where $X\in\mathcal C$ and $Z$ is an additive subfunctor of $H_X$. A morphism $(X,Z)\to(X',Z')$ is a morphism $f:X\to X'$ such that $H(f,-)Z\subseteq Z'$. These are all the morphisms. The category is Hom-finite and idempotent complete: an idempotent on $X$ decomposes both $H_X$ and its invariant subfunctor $Z$ into its image and kernel.

\begin{lemma}\label{lem:glob:cover-image}
Let $\mathcal U\lessdot\mathcal V$ be a torsion cover in $\modu A$, and suppose that $\mathcal U$ and $\mathcal W=\mathcal V\cap\mathcal U^\perp$ are finite. Put $H(X,Y)=\Ext_A^1(Y,X)$ for $X\in\mathcal U$ and $Y\in\mathcal W$. There is a full dense functor
\[
 F:\mathcal V\longrightarrow\mathcal S_{\mathcal U}(H)
\]
whose kernel is the ideal of maps factoring through $\mathcal W$. If $A$ satisfies $\Nprop$, then $\mathcal S_{\mathcal U}(H)$ has only finitely many isomorphism classes over each fixed lower object $X$. If $\mathcal S_{\mathcal U}(H)$ is finite, then $\mathcal V$ is finite.
\end{lemma}
\begin{proof}
For $M\in\mathcal V$, its torsion sequence is
\begin{equation}\label{eq:glob:torsion-sequence}
 0\longrightarrow X=t_{\mathcal U}M\longrightarrow M
   \longrightarrow Y\longrightarrow0,
 \qquad X\in\mathcal U,\quad Y\in\mathcal W.
\end{equation}
Every morphism of middle terms preserves the submodules $t_{\mathcal U}M$ and hence induces maps on both endpoints. If $\xi\in\Ext_A^1(Y,X)$ is the class of this sequence, Yoneda gives a natural transformation
\[
 p_\xi:\mathcal W(-,Y)\longrightarrow H_X,
 \qquad a\longmapsto a^*\xi.
\]
Set $F(M)=(X,\im p_\xi)$ and let $F$ retain the induced lower map. The equality $f_*\xi=g^*\xi'$ for a morphism of extensions proves that this defines a functor.

Choose an additive generator $G$ of $\mathcal W$. Evaluation at $G$ identifies additive contravariant functors on $\mathcal W=\add G$ with modules over the finite ring $\End_A(G)$, with the side determined by precomposition. In particular, representable functors are projective and every finite functor is an epimorphic image of $\mathcal W(-,G^b)$ for some integer $b$. Suppose that $f:X\to X'$ carries $\im p_\xi$ into $\im p_{\xi'}$. The composite
\[
 \mathcal W(-,Y)\xrightarrow{p_\xi}\im p_\xi
  \xrightarrow{H(f,-)}\im p_{\xi'}
\]
lifts through the epimorphism $\mathcal W(-,Y')\to\im p_{\xi'}$. Yoneda identifies the lift with a map $g:Y\to Y'$. It says exactly that $f_*\xi=g^*\xi'$, so an ordinary morphism of the two short exact sequences exists. Thus $F$ is full. Conversely, for a finite subfunctor $Z\subseteq H_X$, choose an epimorphism $\mathcal W(-,Y)\to Z$. Its composite into $H_X$ is $p_\xi$ for some $\xi\in\Ext_A^1(Y,X)$. Its middle term belongs to $\mathcal V$, and its torsion submodule is exactly $X$: any map from an object of $\mathcal U$ into that middle term has zero composite into $Y$. This proves density.

If $F(h)=0$, then $h:M\to M'$ vanishes on $X$, so it factors through the actual quotient $Y\in\mathcal W$ in \eqref{eq:glob:torsion-sequence}. Conversely, a map factoring through $\mathcal W$ vanishes on $X$ because $\Hom_A(\mathcal U,\mathcal W)=0$. Hence $\ker F=[\mathcal W]$. Removing the direct summands in $\mathcal W$ does not change the image object. On the full subcategory of modules with no such summand, Lemma~\ref{lem:finite-object-ideal} makes this kernel nilpotent. Lemma~\ref{lem:nilpotent-comparison} then reflects isomorphisms and indecomposability. Since $\mathcal W$ itself is finite, finiteness of the target implies finiteness of $\mathcal V$.

For the assertion over a fixed $X$, let $b_X=\ell_O H_X(G)$. Every submodule $Z(G)\subseteq H_X(G)$ is generated by at most $b_X$ elements as an $O$-module, hence also as an $\End_A(G)$-module. Pad a generating list by zero elements to length $b_X$. It gives an epimorphism from the single representable functor $\mathcal W(-,G^{b_X})$ onto $Z$. Thus every image object over $X$ is represented by an ordinary extension whose middle term has the fixed length
\begin{equation}\label{eq:glob:padded-length}
             \ell_O X+b_X\ell_O G.
\end{equation}
Property $\Nprop$ implies that only finitely many modules have this length: an indecomposable summand has bounded length, and there are only finitely many multiplicity vectors with bounded total length. Isomorphic middle terms have isomorphic canonical torsion sequences and hence isomorphic image objects. This proves the assertion.
\end{proof}

\subsection{Successive upper cuts}

\begin{proposition}\label{prop:glob:outer-finiteness}
Let $\mathcal B$ be a finite wide subcategory of $\modu A$, let $\mathcal C$ be a finite additive $O$-linear category, and let $H:\mathcal C\times\mathcal B^{\op}\to\modu O$ be a finite $O$-balanced bifunctor. Suppose that $\mathcal S_{\mathcal C}(H)$ has only finitely many isomorphism classes over each fixed object of $\mathcal C$. Then $\mathcal S_{\mathcal C}(H)$ is finite.
\end{proposition}
\begin{proof}
List the indecomposable objects of $\mathcal B$ as $B_1,\ldots,B_t$ in nondecreasing order of their ordinary $A$-length. At step $r$, use the quotient
\[
 \mathcal B^{(r)}=\mathcal B/[B_1,\ldots,B_{r-1}]
\]
and remove the objects already killed. The ideal on the retained objects is contained in the categorical radical. Indeed, its diagonal entry could be a unit only if a retained indecomposable were a summand of a sum of previously removed indecomposables; this contradicts Krull--Schmidt. Every off-diagonal entry between distinct indecomposables is radical. This ideal is nilpotent, so the retained primitive idempotents and indecomposable labels are unchanged.

A nonunit endomorphism of $B_r$ factors through its proper image. Since $\mathcal B$ is wide, this image belongs to $\mathcal B$, and every indecomposable summand of the image has smaller length than $B_r$. It has therefore been removed. Consequently the entire endomorphism ring of $B_r$ in $\mathcal B^{(r)}$ is
\begin{equation}\label{eq:glob:division-upper}
 D_r=\End_A(B_r)/J(\End_A(B_r)).
\end{equation}
By Lemma~\ref{lem:division-fields}, $D_r$ is a finite purely inseparable field extension of $k=O/\mathfrak m$.

We construct finite lower categories $\mathcal C_r$ and finite bifunctors
\[
 H_r:\mathcal C_r\times(\mathcal B^{(r)})^{\op}
        \longrightarrow\modu O,
 \qquad (\mathcal C_1,H_1)=(\mathcal C,H),
\]
and equivalences between their subfunctor categories. Assume the construction has reached step $r$ and retains the asserted finiteness over each fixed lower object. Put $U=B_r$ and $V_r(X)=H_r(X,U)$. The right action of $D_r$ from the second variable makes $V_r(X)$ a finite-dimensional $D_r$-space; the central $O$-action factors through $k$, and every lower map acts $D_r$-linearly.

For a $D_r$-subspace $L\subseteq H_r(X,U)$ define
\begin{align}
 T_L(Y)&=\sum_{a:Y\to U}H_r(X,a)L,\label{eq:glob:trace}\\
 Q_L(Y)&=\bigcap_{b:U\to Y}H_r(X,b)^{-1}L.
       \label{eq:glob:cotrace}
\end{align}
The sums and intersections are taken inside the finite-length module $H_r(X,Y)$, so they define finite subfunctors. For $a:Y\to U$ and $b:U\to Y$, the composite of the two induced maps on $H_r(X,U)$ is the action of $ab\in D_r$. Since this action preserves $L$, one has $T_L\subseteq Q_L$. Evaluation at $U$, including the identity map, gives
\[
                  T_L(U)=L=Q_L(U).
\]

Let $\mathcal C_{r+1}$ be the category of all pairs $(X,L)$ with these $D_r$-subspaces, with every lower morphism preserving the subspace. The trace assignment $(X,L)\mapsto(X,T_L)$ is a full embedding into $\mathcal S_{\mathcal C_r}(H_r)$: preservation of $L$ preserves every summand in \eqref{eq:glob:trace}, and evaluation at $U$ proves the converse. Hence it has finitely many isomorphism classes over each fixed $X$. The corresponding raw map category also has finitely many classes for each fixed source dimension and lower object. To see this, split a map $D_r^n\to V_r(X)$ as its zero source kernel and a monomorphism onto its image. The kernel dimension has only $n+1$ possible values, and the nonzero part is classified by the subspace object. The finite subspace theorem, Theorem~\ref{thm:subspaces}, now shows that $\mathcal C_{r+1}$ is finite. The monomorphism category is closed under direct summands; idempotents split by taking their images on $X$ and on $L$.

Define
\[
 H_{r+1}((X,L),Y)=Q_L(Y)/T_L(Y).
\]
It remains to check both the equivalence and the orbit condition for this new problem. If $Z\subseteq H_r(X,-)$ and $L=Z(U)$, subfunctoriality gives $T_L\subseteq Z\subseteq Q_L$. Conversely, the inverse image of any subfunctor of $Q_L/T_L$ has value exactly $L$ at $U$. Quotient and inverse image are inverse constructions on objects:
\[
 (X,Z)\longleftrightarrow
           \bigl((X,L),Z/T_L\bigr),\qquad L=Z(U).
\]
They also preserve every morphism. If $f$ preserves $Z$, evaluation at $U$ shows that it preserves $L$, and it induces a map preserving $Z/T_L$. Conversely, suppose that $f$ preserves $L$ and the residual subfunctor. The first condition sends $T_L$ into $T_{L'}$ and $Q_L$ into $Q_{L'}$. The second says that the image of $Z$ is contained in $Z'+T_{L'}=Z'$. Thus the same actual lower map is a morphism in the old problem. The compositions in the two categories are identical.

For a fixed new lower object $(X,L)$, an old isomorphism between two corresponding subfunctors already carries $L$ onto $L$, by evaluation at $U$. Therefore restriction to $(X,L)$ does not split any old isomorphism class, and finiteness over each fixed new lower object follows. Finally $H_{r+1}((X,L),U)=0$. Every map factoring through $U$ acts as zero, so $H_{r+1}$ descends to $\mathcal B^{(r+1)}$. It remains finite and $O$-balanced. This completes the induction step.

There are exactly $t$ upper cuts. At the end the upper category is zero, so its subfunctor category is the finite lower category $\mathcal C_{t+1}$. The successive equivalences prove the proposition.
\end{proof}

\subsection{Proofs of the main theorems}

\begin{proof}[Proof of Theorem~\ref{thm:N-finite}]
Suppose that an algebra satisfying $\Nprop$ is representation-infinite. Among its representation-infinite quotients choose $B$ of least $O$-length. Inflation preserves all module homomorphisms, indecomposability and $O$-length, so $B$ satisfies $\Nprop$. Every proper quotient of $B$ is representation-finite. Proposition~\ref{prop:glob:bricks} shows that $B$ has finitely many bricks. Lemma~\ref{lem:glob:torsion-cover} then gives a finite torsion lattice. Choose a saturated chain from zero to $\modu B$ and let $\mathcal V$ be its first representation-infinite member. Its predecessor $\mathcal U$ is finite, and $\mathcal U\lessdot\mathcal V$. The category $\mathcal W=\mathcal V\cap\mathcal U^\perp$ is finite by Lemmas~\ref{lem:glob:finite-cogenerator} and~\ref{lem:glob:chain-ring}. Lemma~\ref{lem:glob:cover-image} gives finiteness over every fixed lower object for the extension-image problem associated with this cover. Proposition~\ref{prop:glob:outer-finiteness} makes that problem finite, and the last assertion of Lemma~\ref{lem:glob:cover-image} makes $\mathcal V$ finite. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove that finitely many connected components imply finite representation type. Decompose $A$ into its finitely many central blocks. An indecomposable module belongs to one block, and there are no homomorphisms between modules belonging to distinct blocks. Thus the ordinary Auslander--Reiten quiver is the disjoint union of the block quivers, and it suffices to consider a single block. Its centre $O$ is a commutative local Artinian ring and $A$ is finite over $O$.

Let $O^{\mathrm{sh}}$ be a strict henselization of $O$ and put $A^{\mathrm{sh}}=O^{\mathrm{sh}}\otimes_O A$. Proposition~\ref{prop:separable-reduction} shows that $A^{\mathrm{sh}}$ still has only finitely many ordinary Auslander--Reiten components. Its residue field is separably closed. Theorem~\ref{thm:generic-components} therefore excludes a generic $A^{\mathrm{sh}}$-module, and Lemma~\ref{lem:cb-length} gives $\Nprop$ over $O^{\mathrm{sh}}$. Theorem~\ref{thm:N-finite} makes $A^{\mathrm{sh}}$ representation-finite. Finite representation type descends by Proposition~\ref{prop:separable-reduction}. Hence the original block, and therefore $A$, is representation-finite.
\end{proof}


\begin{flushleft}
\small
\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\\
\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}
\end{flushleft}


\begin{thebibliography}{99}

\bibitem{AnscombeJahnke2022}
S.~Anscombe and F.~Jahnke,
The model theory of Cohen rings,
\textit{Confluentes Math.} \textbf{14} (2022), no.~2, 1--28.
\href{https://doi.org/10.5802/cml.84}{doi:10.5802/cml.84}.

\bibitem{AuslanderReiten1975}
M.~Auslander and I.~Reiten,
Representation theory of Artin algebras III. Almost split sequences,
\textit{Comm. Algebra} \textbf{3} (1975), 239--294.
\href{https://doi.org/10.1080/00927877508822046}{doi:10.1080/00927877508822046}.

\bibitem{ARS1995}
M.~Auslander, I.~Reiten and S.~O.~Smal\o,
\textit{Representation Theory of Artin Algebras},
Cambridge Studies in Advanced Mathematics \textbf{36}, Cambridge University Press, Cambridge, 1995.
\href{https://doi.org/10.1017/CBO9780511623608}{doi:10.1017/CBO9780511623608}.

\bibitem{Bautista1985}
R.~Bautista,
On algebras of strongly unbounded representation type,
\textit{Comment. Math. Helv.} \textbf{60} (1985), 392--399.
\href{https://doi.org/10.1007/BF02567422}{doi:10.1007/BF02567422}.

\bibitem{BPS2011}
R.~Bautista, E.~P\'erez and L.~Salmer\'on,
On restrictions of indecomposables of tame algebras,
\textit{Colloq. Math.} \textbf{124} (2011), 35--60.
\href{https://doi.org/10.4064/cm124-1-4}{doi:10.4064/cm124-1-4}.

\bibitem{BPS2025}
R.~Bautista, E.~P\'erez and L.~Salmer\'on,
A representation embedding for algebras of infinite type,
\textit{J. Pure Appl. Algebra} \textbf{229} (2025), no.~6, 107955.
\href{https://doi.org/10.1016/j.jpaa.2025.107955}{doi:10.1016/j.jpaa.2025.107955}.

\bibitem{Bongartz1985}
K.~Bongartz,
Indecomposables are standard,
\textit{Comment. Math. Helv.} \textbf{60} (1985), 400--410.
\href{https://doi.org/10.1007/BF02567423}{doi:10.1007/BF02567423}.

\bibitem{CDP2014}
A.~F.~Can Cabrera, J.~P.~De-Vicente Moo and J.~E.~P\'erez Terrazas,
Differential tensor algebras and endolength vectors,
\textit{Colloq. Math.} \textbf{136} (2014), 75--98.
\href{https://doi.org/10.4064/cm136-1-8}{doi:10.4064/cm136-1-8}.

\bibitem{ChangTang2026}
W.~Chang and Q.~Tang,
Infinitely many components in Auslander--Reiten quivers of representation-infinite algebras over perfect fields,
arXiv:2607.24466v2 [math.RT], 2026.
\url{https://arxiv.org/abs/2607.24466v2}.

\bibitem{CrawleyBoevey1988}
W.~W.~Crawley-Boevey,
On tame algebras and bocses,
\textit{Proc. London Math. Soc.} (3) \textbf{56} (1988), 451--483.
\href{https://doi.org/10.1112/plms/s3-56.3.451}{doi:10.1112/plms/s3-56.3.451}.

\bibitem{CrawleyBoevey1991}
W.~W.~Crawley-Boevey,
Tame algebras and generic modules,
\textit{Proc. London Math. Soc.} (3) \textbf{63} (1991), 241--265.

\bibitem{CrawleyBoevey1992}
W.~W.~Crawley-Boevey,
Modules of finite length over their endomorphism rings,
in \textit{Representations of Algebras and Related Topics},
London Mathematical Society Lecture Note Series \textbf{168}, Cambridge University Press, Cambridge, 1992, 127--184.
\href{https://doi.org/10.1017/CBO9780511661853.005}{doi:10.1017/CBO9780511661853.005}.

\bibitem{CrawleyBoevey1993}
W.~W.~Crawley-Boevey,
Matrix reductions for Artinian rings, and an application to rings of finite representation type,
\textit{J. Algebra} \textbf{157} (1993), 1--25.

\bibitem{DlabRingel1978}
V.~Dlab and C.~M.~Ringel,
The representations of tame hereditary algebras,
in \textit{Representation Theory of Algebras}, R.~Gordon (ed.),
Lecture Notes in Pure and Applied Mathematics \textbf{37}, Marcel Dekker, New York, 1978, 329--353.

\bibitem{Farnsteiner2000}
R.~Farnsteiner,
On the Auslander--Reiten quiver of an infinitesimal group,
\textit{Nagoya Math. J.} \textbf{160} (2000), 103--121.
\href{https://doi.org/10.1017/S0027763000007704}{doi:10.1017/S0027763000007704}.

\bibitem{KlempSimson1990}
B.~Klemp and D.~Simson,
Schurian sp-representation-finite right peak PI-rings and their indecomposable socle projective modules,
\textit{J. Algebra} \textbf{134} (1990), 390--468.
\href{https://doi.org/10.1016/0021-8693(90)90061-R}{doi:10.1016/0021-8693(90)90061-R}.

\bibitem{Krause1997}
H.~Krause,
Stable equivalence preserves representation type,
\textit{Comment. Math. Helv.} \textbf{72} (1997), 266--284.
\href{https://doi.org/10.1007/s000140050016}{doi:10.1007/s000140050016}.

\bibitem{Ringel1978}
C.~M.~Ringel,
Finite-dimensional hereditary algebras of wild representation type,
\textit{Math. Z.} \textbf{161} (1978), 235--255.

\bibitem{Roiter1968}
A.~V.~Roiter,
Unbounded dimensionality of indecomposable representations of an algebra with an infinite number of indecomposable representations,
\textit{Math. USSR-Izv.} \textbf{2} (1968), 1223--1230.
\href{https://doi.org/10.1070/IM1968v002n06ABEH000727}{doi:10.1070/IM1968v002n06ABEH000727}.

\bibitem{RoiterSergeichuk1994}
A.~V.~Roiter and V.~V.~Sergeichuk,
Existence of a multiplicative basis for a finitely spaced module over an aggregate,
\textit{Ukrainian Math. J.} \textbf{46} (1994), 604--617.
\href{https://doi.org/10.1007/BF01058522}{doi:10.1007/BF01058522}.

\bibitem{Smalo1980}
S.~O.~Smal\o,
The inductive step of the second Brauer--Thrall conjecture,
\textit{Canad. J. Math.} \textbf{32} (1980), 342--349.
\href{https://doi.org/10.4153/CJM-1980-026-0}{doi:10.4153/CJM-1980-026-0}.

\bibitem{StacksProject}
The Stacks Project Authors,
\textit{The Stacks Project}, 2026.
\url{https://stacks.math.columbia.edu}.

\bibitem{Tang2026}
Q.~Tang,
Endomorphism rings and finite representation type,
Hexagon preprint 2612.00224v1, December 2, 2026.
\url{https://hexagonmath.org/2612.00224v1}.

\end{thebibliography}
\end{document}